\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,fancyhdr}
\definecolor{ink}{RGB}{19,65,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={CGI 72 — Enlarging the Nonlinear Stability Radius from \textdollar\textbackslash nu\textasciicircum\{7/4\}\textdollar{} to \textdollar\textbackslash nu\textasciicircum\{3/2\}\textdollar{} for 3D Plane Poiseuille Flow in a Periodic No-Slip Channel},pdfsubject={Complex Geometry of Integers},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
% ---- intro.tex ----
\thispagestyle{empty}
\noindent{\color{ink}\large\bfseries Rui Hao\hfill\small\normalfont\color{ink}This is the seventy-second paper in the series \emph{Complex Geometry of Integers}.}
\par\medskip\hrule\medskip
\begin{center}
{\fontsize{13}{16}\selectfont\bfseries\boldmath CGI 72 --- Enlarging the Nonlinear Stability Radius from $\nu^{7/4}$ to $\nu^{3/2}$\\[4pt]
for 3D Plane Poiseuille Flow in a Periodic No-Slip Channel\par}
\end{center}
\begin{abstract}
We study the basin of attraction of $(1-y^2)e_1$ at fixed pressure gradient
in a channel of horizontal periods $2\pi$ with no-slip walls.
We give an argument for global stability of every solenoidal perturbation
in $H^4\cap H^1_0$ of norm at most $c_*\nu^{3/2}$. The streamwise mean
is unrestricted within that ball. The estimates retain the decay rates and all
the viscosity weights of Chen, Ding, Lin and Zhang at radius $c_0\nu^{7/4}$.
The main difficulty is the feedback of the streak generated by the
cross-stream mean. We keep the same transport in the Orr--Sommerfeld and
Squire equations, project the vorticity onto the component entering the
pressure term, and cancel its leading contribution away from the center
of the channel. A weighted resolvent estimate handles the remaining region.
The result concerns a sufficient radius. Sharpness remains open.
\end{abstract}
\section{The stability estimate}\label{sec:intro}
Let $\mathbb T=\mathbb R/(2\pi\mathbb Z)$ and
$\Omega=\mathbb T_x\times(-1,1)_y\times\mathbb T_z$. The total velocity
and pressure are $Ue_1+u$ and $-2\nu x+p$, with $U=1-y^2$.
The pressure perturbation is periodic and is determined up to a function
of time. The viscosity $\nu$ is the inverse Reynolds number. The underlying profile satisfies
\begin{equation}\label{eq:base}
 -\nu U''e_1+\nabla(-2\nu x)=0,\qquad U(\pm1)=0.
\end{equation}
The perturbation equations are
\begin{equation}\label{eq:ns}
\begin{gathered}
 \partial_t u-\nu\Delta u+U\partial_xu-2y u_2e_1+u\cdot\nabla u+\nabla p=0,
 \qquad \nabla\cdot u=0,\\
 u|_{y=\pm1}=0,\qquad u(0)=u_i .
\end{gathered}
\end{equation}
Let $P_0$ denote averaging in $x$, $P_{\ne}=1-P_0$, and write
\[
 P_0 u=(S,v_2,v_3),\qquad v=(v_2,v_3),\qquad
 w=P_{\ne}u,\qquad \phi=w_2,\qquad w_\parallel=(w_1,w_3).
\]
Put $\Lambda^2=-\partial_x^2-\partial_z^2$, $a=|\partial_x|$ and
$W(t)=\exp(c\sqrt{\nu}\,t)$. Intersection norms are sums. Time norms
in the theorem are over $\mathbb R_+$.
\begin{theorem}\label{th:main}
There exist $\nu_0,c_*,c>0$ such that for $0<\nu\le\nu_0$ and
\begin{equation}\label{eq:data}
 u_i\in H^4(\Omega)\cap H^1_0(\Omega),\qquad \nabla\cdot u_i=0,\qquad
 \delta=\|u_i\|_{H^4}\le c_*\nu^{3/2},
\end{equation}
equation \eqref{eq:ns} has a unique global strong solution in the class
of Lemma~\ref{lem:local}. For $t\ge0$ and each fixed $s>0$ we have
\begin{align}
 \nu e^{\nu t}\|S(t)\|_{H^2\cap L^\infty}&\le C\delta,\label{eq:streak}\\
 e^{\nu t}\big(\|v_2(t)\|_{H^2}+\|v_3(t)\|_{H^1}+\|v(t)\|_\infty\big)
 &\le C\delta,\label{eq:roll}\\
 W(t)\Big\{\nu^{1/4}\big(\|a\Lambda w\|_2+\|\Lambda^2w_3\|_2+
 \|\Lambda\nabla\phi\|_2\big)+\nu^{7/24}\|\phi\|_{H^2}&\notag\\
 {}+\nu^s\|\phi\|_\infty+\nu^{3/8}\|w_\parallel\|_{H^1\cap L^\infty}\Big\}(t)
 &\le C_s\delta,\label{eq:wave}\\
 \nu^{1/8}\big(\|w\|_{L^\infty_t L^2}+
 \nu^{3/4}\|t w_\parallel\|_{L^2_t L^2}\big)
 +\|\nabla\phi\|_{L^\infty_t L^2}+\|\nabla\phi\|_{L^2_t L^2}
 &\le C\delta.\label{eq:space}
\end{align}
The constants are independent of $\nu$ and time. Only the estimate
of $\|\phi\|_\infty$ requires dependence on $s$.
\end{theorem}

\subsection{Scope and relation to earlier results}
The comparison is with Theorem~1.1 of Chen, Ding, Lin and Zhang
\cite{CDLZ}, using the numbering of the second arXiv version.
Their smallness condition is $\delta\le c_0\nu^{7/4}$.
Equations \eqref{eq:streak}--\eqref{eq:space} correspond respectively to
(1.4)--(1.7) there. In particular $7/24=1/4+1/24$ and
$\|a\Lambda w\|_2=\|(\partial_x,\partial_z)\partial_xw\|_2$.
The first remark after their theorem suggests $3/2$ and identifies the
interaction with the streak as a central difficulty.
Theorem~\ref{th:main} addresses the stability implication at this exponent.
The radius increases by a factor of order $\nu^{-1/4}$. The theorem gives
neither a trajectory leaving a fixed neighborhood nor an upper bound for
the largest stable radius. The streamwise period stays fixed throughout.

For plane Couette flow in this geometry, Chen, Wei and Zhang \cite{CWZ}
treat a streak in a monotone background. Poiseuille flow has a stationary
point at $y=0$. Uniform estimates must persist as the two critical levels
merge. The use of a Navier-slip auxiliary inverse, boundary correctors,
weighted space-time norms and a mean/oscillation decomposition follows
the approach of \cite{CDLZ}. The two-dimensional results in
\cite{XC,LZZ} concern, respectively, a slip channel and a strip unbounded
in $y$. The pipe results in \cite{CMWZ,BGIY} treat a circular cross-section
and different departure or persistence criteria. They do not furnish a
converse to Theorem~\ref{th:main}.

\subsection{The estimate that changes the radius}
Let $B$ solve the Dirichlet heat equation with source $2yv_2$ and zero
initial value. Write $S=B+R$. At the scale \eqref{eq:data}, the bounds
for $B$ in $W^{2,\infty}$ and $R$ in $H^2$ are respectively
$O(c_*\sqrt\nu)$ and $O((c_*^2+c_*\sqrt\nu)\nu)$.
The initial value of $S$ is carried by $R$. We insert $B\partial_x$ into
both transport operators. For the part of the wall-normal vorticity driven
by $2y\partial_z\phi$, set $A=\partial_x^2\Lambda^{-2}\omega^y$ and
$\mathcal R=\partial_x\Lambda^{-2}\partial_z$. The projected equation is
\[
 (\partial_t-\nu\Delta+(U+B)\partial_x)A+2\mathcal R(B_z A)
       =2y\partial_x\mathcal R\phi .
\]
The two contributions containing $B_{zz}A$ have the same sign. Combining
them before estimating the feedback $2\partial_y(B_zA)$ keeps one common
transport phase. The separate estimate for $A$ costs
$\nu^{-1/6}a^{-1/3}$ relative to $\|W\nabla\phi\|_2$. It suffices when
$a\ge\nu^{-1/5}$, since the normal-velocity energy controls
$\sqrt a\,\|W\nabla\phi\|_2$. At lower frequencies we subtract a clamped
correction in the outer region. We obtain the center trace by localizing
the Orr--Sommerfeld equation for $q=\Delta\phi$ before commuting the
Laplacian. This trace controls the central part of the projected Squire
response. The coupled estimate and a separate treatment of the initial
response give the improvement.

Sections~\ref{sec:local}--\ref{sec:mean} give the regularity and nonlinear
estimates. Sections~\ref{sec:squire}--\ref{sec:low} establish the coupled
bound. Section~\ref{sec:closure} closes the argument. The appendices give
the resolvent, wall and evolution proofs. The lettered labels distinguish
the moment and wall argument (M), the spectral argument (S), and the
physical Fourier modes (P).
Proposition~\ref{prop:loss} gives a localized example showing the
cost of estimating the feedback without the correction.

\subsection{Organization of the estimates}
The proof separates two uses of linear theory. For zero initial
data the two input classes in Proposition~\ref{prop:osclamped}
control the commutators created by localization. For the initial
velocity the wall values of $\Delta\phi_i$ are free. Proposition~\ref{prop:P-initial}
uses a different resolvent estimate and the spare horizontal derivatives
of the initial datum. Both paths are needed in Section~\ref{sec:closure}.
The analytic semigroup arguments establish integrability at fixed
parameters before Plancherel is applied. All uniform estimates are
obtained separately.

\begin{center}
\small
\begin{tabular}{@{}p{.29\linewidth}p{.41\linewidth}l@{}}
\toprule
Estimate & Input & Location\\
\midrule
Roll and streak & Quadratic products and lift-up & \S\ref{sec:mean}\\
Velocity from $\phi,F$ & Two scalar forcing estimates & \S\ref{sec:squire}\\
Forced normal velocity & Common phase and clamped correction & \S\S\ref{sec:couple}--\ref{sec:low}\\
Clamped resolvent & Two moment constraints and wall sign & Apps.~A--D\\
Initial response & Weak wall energy and spectral line & Apps.~M, S, P\\
\bottomrule
\end{tabular}
\end{center}
% ---- local.tex ----
\section{Local solutions and summability}\label{sec:local}
Let $H$ be the closed subspace of solenoidal fields in $L^2$ with
zero normal trace, $V=H\cap H^1_0$, and $\mathbb P$ the Leray projection.
The Stokes operator $\mathcal A_{\rm St}$ of the Dirichlet form on
$V$ is positive self-adjoint with compact resolvent. Its domain is
$V\cap H^2$ and $\|u\|_{H^2}\lesssim\|\mathcal A_{\rm St}u\|_2$, as shown below.
\begin{lemma}[Local strong solutions]\label{lem:local}
For $\nu>0$ and $u_i\in D(\mathcal A_{\rm St})$ there is a time $T>0$ depending
only on $\nu$ and $\|u_i\|_{H^1}$ on which \eqref{eq:ns} admits a unique
solution satisfying
\[
 u\in C([0,T],D(\mathcal A_{\rm St}))\cap L^2(0,T;H^3),\qquad
 u_t\in C([0,T],H)\cap L^2(0,T;V).
\]
Moreover $g=-U\partial_xu-U'u_2e_1-u\cdot\nabla u$ belongs to
$C([0,T],H^1)\cap H^1(0,T;L^2)$.
\end{lemma}
\begin{proof}
Use the Galerkin projections onto Stokes eigenfunctions for
$u_t+\nu\mathcal A_{\rm St}u=\mathbb P g$ and the data. The initial graph norms
are bounded. Testing by $\mathcal A_{\rm St}u$ and using
$\|u\|_6\lesssim\|\nabla u\|_2$ and
$\|\nabla u\|_3\lesssim\|\nabla u\|_2^{1/2}\|\mathcal A_{\rm St}u\|_2^{1/2}$
gives, with $Y=\|\nabla u\|_2^2$,
\[
 Y'+\nu\|\mathcal A_{\rm St}u\|_2^2\lesssim\nu^{-1}Y+\nu^{-3}Y^3.
\]
This gives common $L^\infty V\cap L^2 D(\mathcal A_{\rm St})$ bounds on the
asserted interval. Differentiate in time and test by $z=u_t$. The
initial values of $z$ converge in $H$ to $\mathbb P g(0)-\nu\mathcal A_{\rm St}u_i$.
Both transport terms are skew in the real part and
\[
|\langle z\cdot\nabla u,z\rangle|
 \lesssim\|\nabla u\|_2\|z\|_2^{1/2}\|\nabla z\|_2^{3/2}.
\]
Young's and Gronwall's inequalities give a uniform bound in
$L^\infty H\cap L^2 V$ for $z$. Since
\[
 \nu\|\mathcal A_{\rm St}u\|_2\le\|z\|_2+
 C(\|\nabla u\|_2+\|\nabla u\|_2^{3/2}\|\mathcal A_{\rm St}u\|_2^{1/2}),
\]
the solutions are bounded in $L^\infty H^2$. Compactness and
equicontinuity give strong convergence along a subsequence in $CH^s$
for $3/2<s<2$, sufficient for the products. The differentiated weak
equation gives $z_t\in L^2 V'$, hence $z\in CH$ by the Hilbert triple
trace theorem. The equation gives $u\in C D(\mathcal A_{\rm St})$.
An $L^2$ estimate for differences using the same trilinear bound
proves uniqueness. The product rule gives $g\in CH^1$ and
$g_t\in L^2L^2$ by $L^6\cdot L^3$ for $z\cdot\nabla u$ and
$L^\infty\cdot L^2$ for $u\cdot\nabla z$. Steady Stokes regularity with
the unprojected force $g-z\in L^2 H^1$ gives $u\in L^2 H^3$.
No trace condition on the projected nonlinearity is needed.
\end{proof}

\subsection{Steady estimates in the flat channel}
Consider $-\Delta u+\nabla p=g$, with $\nabla\cdot u=0$ and no slip.
At a nonzero horizontal Fourier mode $k$ set $h=|k|$ and
$\Delta_h=\partial_y^2-h^2$. In this paragraph the horizontal velocity
is resolved parallel and perpendicular to $k$, and $\phi=u_2$.
\[
-\Delta_h u_\parallel+ih p=g_\parallel,\qquad
 -\Delta_h u_\perp=g_\perp,\qquad
 -\Delta_h\phi+p'=g_2,\qquad
 ih u_\parallel+\phi'=0 .
\]
The first equation defines the distribution $p$ and solenoidal tests
then give the third. Testing by $u$ gives
$h\|u'\|_2+h^2\|u\|_2\lesssim\|g\|_2$. Divergence controls
$\|\phi''\|_2$, hence $\|p'\|_2$, by $C\|g\|_2$.
Divide the interval into equal subintervals $I$ of length $\ell\asymp h^{-1}$.
On each use a nonnegative interior bump $\eta$ of integral $\ell$
with $\|\eta\|_2\lesssim\sqrt\ell$ and $\|\eta'\|_2\lesssim1/\sqrt\ell$.
Testing the first equation yields, for $p_\eta=\ell^{-1}\int_I\eta p$,
\[
h\sqrt\ell\, |p_\eta|
 \le C(\|g\|_{2,I}+h^2\|u\|_{2,I}+h\|u'\|_{2,I}) .
\]
Also $h\|p-p_\eta\|_{2,I}\lesssim h\ell\|p'\|_{2,I}$. Squaring and
summing gives $h\|p\|_2\lesssim\|g\|_2$. The system now controls
$\|u''\|_2$. For $g\in H^1$ multiply the previous estimates by $h$
to control derivatives involving a horizontal direction. The last
normal derivatives follow from
\[
 \begin{aligned}
 \phi'''&=-ih u_\parallel'',&p''&=g_2'+\phi'''-h^2\phi',\\
 u_\parallel'''&=h^2u_\parallel'+ihp'-g_\parallel',&
 u_\perp'''&=h^2u_\perp'-g_\perp'.
 \end{aligned}
\]
For $k=0$ we have $\phi=0$, $p'=g_2$, and scalar Dirichlet problems
for the other components. Summing proves the stated $H^2$ and $H^3$
estimates. In two dimensions the perpendicular equation is absent.

\subsection{Taking modal suprema before summation}\label{sec:sums}
The projection $\Pi_k$ onto a horizontal Fourier mode commutes with
$\mathbb P$ and $\mathcal A_{\rm St}$. Apply the real energy inequality and
Poincar\'e's inequality to each mode of $z_t+\nu\mathcal A_{\rm St}z=\mathbb P g_t$.
The fundamental theorem of calculus for $g$ gives the second inequality in
\[
\begin{aligned}
 \sum_k\sup_{0\le t\le T}\|\Pi_k z(t)\|_2^2
 &\lesssim\|z(0)\|_2^2+\nu^{-1}\int_0^T\|g_t\|_2^2\,dt,\\
 \sum_k\sup_{0\le t\le T}\|\Pi_k g(t)\|_2^2
 &\le 2\|g(0)\|_2^2+2T\int_0^T\|g_t\|_2^2\,dt .
\end{aligned}
\]
Since $\nu\mathcal A_{\rm St}\Pi_k u=\Pi_k(\mathbb P g-z)$,
$\sum_k\sup_t\|\Pi_k u\|_{H^2}^2<\infty$. Together with $u\in L^2H^3$
this gives a summable majorant on any compact interval of existence
for the squared terms of the energy below, even with $W$.
Continuity of each mode and dominated convergence imply continuity
of $E([0,t])$, with $E([0,0])\lesssim\delta$. The local constants here
may depend on $\nu,T$. They play no role in the uniform estimates.

\section{The oscillatory equations and the energy}\label{sec:energy}
We use normalized Haar measure in the periodic variables. Write
$e^{i(k_1x+k_3z)}$ for a horizontal Fourier mode. On the oscillatory
subspace put $k_1=\sigma a$ with $a\ge1$, $\sigma=\pm1$ and keep both signs
in every sum. For $k=(k_1,k_3)$ let $h=(a^2+k_3^2)^{1/2}$, the symbol
of $\Lambda$. At fixed $k_1$ write $D=(\partial_y,\partial_z,a)$.
We use $H^{-1}_a$ for the dual of $H^1_0$ on the cross-section with norm
$\|D\cdot\|_2$. At fixed $k$ set $D_h=(\partial_y,h)$,
$\Delta_h=\partial_y^2-h^2$. The symbol $\Delta$ denotes the full
Laplacian in the current representation. Put
\[
\begin{aligned}
 u&=(S,v_2,v_3)+w,\quad \phi=w_2,\quad
 \omega=\partial_z w_1-\partial_x w_3,\\
 N&=P_{\ne}(u\cdot\nabla u),\quad
 D_N=\partial_x N_1+\partial_z N_3,\quad
 G_N=\partial_z N_1-\partial_x N_3,\\
 L&=\partial_t-\nu\Delta+(1-y^2)\partial_x .
\end{aligned}
\]
Taking the divergence in \eqref{eq:ns} gives
$\Delta P_{\ne}p=4y\partial_x\phi-\mathrm{div}\,N$.
Applying $\Delta$ to the second equation and taking the wall-normal
curl yield, using no slip and incompressibility,
\[
\begin{aligned}
 L\Delta\phi+2\partial_x\phi&=\Lambda^2 N_2+\partial_yD_N,\\
 L\omega&=2y\partial_z\phi-G_N,\\
 \phi=\partial_y\phi=\omega&=0\quad(y=\pm1),\\
 \Lambda^2w_3&=\partial_x\omega+\partial_z\partial_y\phi .
\end{aligned}
\]
Write $q=\Delta\phi$ and $L_0=L$.
For an interval $[0,T]$ write $\|f\|=\|Wf\|_{L^2_tL^2}$ and
\[
 |f|_\infty^2=\sum_{k_1\ne0}\sup_{0\le t\le T}
 \|W(t)f_{k_1}(t)\|_{L^2_{y,z}}^2 .
\]
At fixed $k_1$ only the indicated summand is used. A subscript $W^2$
doubles the exponent. The supremum follows the sum over spanwise
modes, since multiplication by $B(t,y,z)$ mixes these modes. In
particular $B\partial_x$ is skew on the whole cross-section.
With $h$ acting as a multiplier set
\[
\begin{aligned}
 X={}&\|\sqrt a\,\nabla\phi\|
 +\nu^{1/4}\|\sqrt{ah}\,\nabla\phi\|
 +\sqrt\nu\|\sqrt h\,\Delta\phi\|+\nu^{3/4}\|h\Delta\phi\|\\
 &+|\sqrt h\,\nabla\phi|_\infty
 +\nu^{1/4}|h\nabla\phi|_\infty
 +\nu^{7/24}(|\Delta\phi|_\infty+\sqrt\nu\|\partial_y\Delta\phi\|),\\
 Z={}&\nu^{3/8}|h^{-1/2}\nabla\omega|_\infty+
 \nu^{7/8}\|h^{-1/2}\Delta\omega\|+
 \nu^{9/8}\|\Delta\omega\|+
 \nu^{1/2}\|h^{-1/2}\nabla\omega\|,\\
 E_3={}&\nu^{1/8}|h^{3/2}w_3|_\infty+
 \nu^{1/2}\|h^{3/2}\nabla w_3\|
 +\nu^{1/4}\|\sqrt a\,h^{3/2}w_3\|\\
 &+\nu^{1/4}|h^2 w_3|_\infty
 +\nu^{3/4}\|h^2\nabla w_3\|,\qquad E=X+Z+E_3 .
\end{aligned}
\]
Subscripts $a$ on $X,E$ and related quantities refer to one signed
frequency. The finite sum of the component norms is equivalent to the
square sum in $k_1$ of the corresponding modal energies. Time and space
are listed in that order in mixed norms. Constants implicit in $\lesssim$
are independent of the modes, $T$ and $\nu$, except when dependence
is indicated. We always take $0<\nu\le1$.
% ---- mean.tex ----
\section{Nonlinear interactions and the evolving mean}\label{sec:mean}
The estimates here hold on every compact time interval of existence.
Set $\nabla_h=(\partial_x,\partial_z)$ and $A_{\rm nl}=w\cdot\nabla w$.
The subscript distinguishes this product from the projected vorticity
used later.

\subsection{Oscillation against oscillation}
\begin{lemma}\label{lem:quadratic}
With unweighted space-time norms on the left we have
\begin{align*}
 \|W^2(A_{\rm nl},\nabla_h A_{\rm nl})\|_2&\lesssim\nu^{-1}E^2,\\
 \|W^2\nabla(A_{\rm nl})_1\|_2&\lesssim\nu^{-19/16}E^2 .
\end{align*}
\end{lemma}
\begin{proof}
Use the horizontal div--curl identities
\[
 \Lambda^2w_1=\partial_x\partial_y\phi-\partial_z\omega,\quad
 \Lambda^2w_3=\partial_x\omega+\partial_z\partial_y\phi,\quad
 \partial_xw_1=-\partial_y\phi-\partial_z w_3
\]
and the Dirichlet identity
$\|\Delta_h u\|_2^2=\|u''\|_2^2+2h^2\|u'\|_2^2+h^4\|u\|_2^2$.
The last div--curl identity is useful in the first two lines of
\[
\begin{aligned}
 |a h w|_\infty+|h\nabla\phi|_\infty+|h^2 w_3|_\infty
 &\lesssim\nu^{-1/4} E,\\
 \|ah\nabla w\|&\lesssim
 \|h\Delta\phi\|+\|h^2\nabla w_3\|\lesssim\nu^{-3/4}E,\\
 |h^{1/2}\nabla w|_\infty&\lesssim
 |h^{-1/2}\nabla\omega|_\infty+|\Delta\phi|_\infty+
 |h^{1/2}\nabla\phi|_\infty\lesssim\nu^{-3/8}E,\\
 \|h\nabla w\|&\lesssim\|\nabla\omega\|+\|\Delta\phi\|
 \lesssim \nu^{-11/16}E .
\end{aligned}
\]
Indeed $h$ is bounded by the square root of the negative Dirichlet
Laplacian, so Cauchy--Schwarz in its spectral resolution gives
\[
\|\nabla\omega\|\le
 \|h^{-1/2}\nabla\omega\|^{1/2}
 \|h^{-1/2}\Delta\omega\|^{1/2}
 \lesssim(\nu^{-1/2}\nu^{-7/8})^{1/2}E.
\]
Applying $\Delta$ to the first two identities gives
\[
\|\sqrt h\,\Delta w\|\lesssim
 \|h^{-1/2}\Delta\omega\|+
 \|h^{-1/2}\partial_y\Delta\phi\|+\|\sqrt h\,\Delta\phi\|
 \lesssim\nu^{-7/8}E .
\]
We also have $\|\sqrt h\,\nabla w\|\lesssim\nu^{-1/2}E$ by the same
reconstruction with one fewer derivative. For a component $f$ of $Ww$
and $G=\nabla_h$ or $\nabla$, spatial integration by parts gives
\[
\int |Gf|^4\le C\|f\|_\infty\int|G^2 f||Gf|^2,\qquad
 \|Gf\|_4^2\le C\|f\|_\infty\|G^2 f\|_2 .
\]
There are no horizontal boundary terms and the wall terms vanish by
no slip. Squaring the second bound and integrating in time gives its
space-time version with $\|f\|_{L^\infty_{t,x,y,z}}$.
At each time, $\|f_k\|_{\infty,y}^2\le2\|f_k\|_2\|f'_k\|_2$.
Apply H\"older in $k$ with indices $4,4,2$ and weights $ah,\sqrt h$
on the first two factors. Since $\sum_{k_1\ne0,k_3}a^{-1}h^{-3/2}<\infty$,
\[
 \|Ww\|_{L^\infty_{t,x,y,z}}\lesssim
 |ahw|_\infty^{1/2}|\sqrt h\,\nabla w|_\infty^{1/2}
 \lesssim \nu^{-5/16}E .
\]
Combining this bound with the estimates for $\|h\nabla w\|$,
$\|\Delta\phi\|$ and $\|\Delta w\|$ gives
\[
\begin{aligned}
 \|W\nabla_h w\|_4^2&\lesssim\nu^{-1} E^2,\\
 \|W\nabla_h \phi\|_4^2&\lesssim\nu^{-13/16} E^2,\\
 \|W\nabla w\|_4^2&\lesssim\nu^{-19/16} E^2 .
 \end{aligned}
\]
When the outer horizontal derivative hits the advecting factor,
the horizontal transport uses the first line, and the normal transport
uses the geometric mean of the last two lines. The cost is exactly
$(13/16+19/16)/2=1$. When it hits the second factor the cost is
$5/16+11/16=1$. Without the outer derivative it is at most $13/16$.
For the full gradient the cost is at most $5/16+7/8=19/16$.
The argument extends by the regularity of Section~\ref{sec:local}.
\end{proof}

\subsection{Rolls, streak and remainder}\label{sec:rolls}
Use cross-sectional Sobolev spaces and $J_z=(1,\partial_z)$. Define
\[
 M=\|e^{\nu t}J_zv\|_{L^\infty_tH^1}
       +\sqrt\nu\|e^{\nu t}J_zv\|_{L^2_tH^2}.
\]
Since $\partial_y v_2=-\partial_z v_3$, this controls
$\|e^{\nu t}v_2\|_{L^\infty H^2}$. The embedding
$H^1_yH^1_z\hookrightarrow L^\infty$ controls the entire vector $e^{\nu t}v$.
The cross-sectional equation is the two-dimensional Stokes system with
force $-v\cdot\nabla_{y,z}v-P_0(A_{\rm nl})_{2,3}$. Choose
$\nu_0\le4c^2$, so $W^2\ge e^{\nu t}$. Apply $e^{\nu t}J_z$ and
test with the Stokes operator, which commutes with $\partial_z$.
The lowest eigenvalue is at least $\pi^2/4>1$, leaving a fixed fraction
of the dissipation after absorbing the exponential weight.
For the advecting velocity use $L^\infty$. For the differentiated
product $\partial_zv\cdot\nabla v$ use $L^4\cdot L^4$, with the first
factor bounded by $\|\partial_zv\|_{H^1}$ and the second by $\|v\|_{H^2}$.
The force norm costs $\nu^{-1/2}$ in the Stokes estimate. Thus
Lemma~\ref{lem:quadratic} gives
\begin{equation}\label{eq:Mmean}
 M\lesssim\delta+\nu^{-1}M^2+\nu^{-3/2}E^2 .
\end{equation}
This calculation uses only horizontal derivatives of the oscillatory product.

Write $S=B+R$, with zero boundary values for each part, and solve
\[
 (\partial_t-\nu\Delta)B=2y v_2,\quad B(0)=0,\qquad
 (\partial_t-\nu\Delta)R=-v\cdot\nabla_{y,z} S-P_0(A_{\rm nl})_1,
 \quad R(0)=S(0).
\]
Fix a sufficiently large absolute constant $C_B$ and define
\[
 b=C_B\nu^{-1}M,\qquad b_0=\sup_{0\le t\le T}W^{-1}\|B(t)\|_{W^{1,\infty}} .
\]
These quantities satisfy
\begin{equation}\label{eq:b}
 \|B\|_{L^\infty_t W^{2,\infty}}\le b,\qquad
 \|B_t\|_{L^\infty_{t,y,z}}\le\nu b,\qquad b_0\lesssim\nu^{-3/4} M .
\end{equation}
Indeed $2yv_2\in H^2\cap H^1_0=D(-\Delta_D)$ uniformly after weighting.
The heat operator gains $3/2$ derivatives with kernel bounded by
$C(\nu t)^{-3/4}e^{-c_1\nu t}$. Indeed a zero-trace $H^2$ source
admits an odd periodic $H^2$ extension across both walls, since
the first normal derivative agrees across each reflection and the
tangential trace vanishes. In the resulting sine series the required
bound follows by taking the supremum of
$\lambda^{3/4}e^{-\nu t\lambda}$ over $\lambda\ge\pi^2/4$.
Integration and $H^{7/2}\hookrightarrow W^{2,\infty}$ give the first
bound, and the heat equation gives the second. The gain of one
derivative costs $C(\nu t)^{-1/2}$, giving
$\|B(t)\|_{H^3}\lesssim\nu^{-1/2}t^{1/2}M$. Taking the supremum after
multiplying by $W^{-1}$ gives the stated $b_0$.
Set
\[
 \mathcal H(F)=\|e^{\nu t}F\|_{L^\infty_t H^2}
           +\sqrt\nu\|e^{\nu t}F\|_{L^2_t H^3},\qquad r=\mathcal H(R).
\]
The Dirichlet energy estimate at order two bounds $\mathcal H$
by the initial $H^2$ norm plus $\nu^{-1/2}$ times the weighted
$L^2 H^1_0$ norm of the source. Pair the square root of
$-\Delta_D$ on the source with its power $3/2$ on the solution.
This test can first be made on finite Dirichlet spectral sums.
The source has zero trace in both equations, so its order-one
spectral norm is the ordinary Dirichlet form norm. The initial
order-two norm requires only $H^2\cap H^1_0$. Passing to the limit
gives the stated estimate, without any trace condition on
$\Delta S(0)$. For $B$, the $L^2_t$ part of $M$
gives $\mathcal H(B)\lesssim\nu^{-1}M$. For $R$ use
$\|v\cdot\nabla S\|_{H^1}\lesssim\|v\|_{H^1}\|S\|_{H^3}$
in two dimensions and Lemma~\ref{lem:quadratic}, relaxing $19/16$ to $3/2$.
Thus
\begin{equation}\label{eq:r}
 r\lesssim\delta+\nu^{-1}M(r+\nu^{-1}M)+\nu^{-2}E^2 .
\end{equation}

\subsection{Interaction with the cross-stream mean}
Write $f=(0,v_2,v_3)$ and $N[v]=f\cdot\nabla w+w\cdot\nabla f$.
We claim
\[
\|(\partial_x,\partial_z)N[v]\|\lesssim\nu^{-3/4} M E .
\]
When both derivatives hit $w$, use $\|f\|_\infty$ and $\|h\nabla w\|$.
For $\partial_z f\cdot\nabla w$ use $H^1_{y,z}\hookrightarrow L^4_{y,z}$
on $\partial_z f$ and
\[
 \|W\nabla w\|_{L^2_tL^2_xL^4_{y,z}}
 \lesssim\|\nabla w\|^{1/2}(\|\nabla w\|+\|\nabla^2w\|)^{1/2}
 \lesssim \nu^{-11/16}E .
\]
Here $\|\nabla^2w\|\lesssim\|\Delta w\|$. For the product of $\nabla f$
and $\nabla_hw$ place $\nabla f$ in $L^2_yL^\infty_z$ by $M$, and
$\nabla_hw$ in $L^\infty_yL^2_{x,z}$ by one normal derivative.
When both derivatives hit $f$, use $\|\nabla\partial_z f\|_{L^2_{y,z}}$
and $\|Ww\|_{L^2_t L^\infty}\lesssim\nu^{-3/4}E$. For the latter
repeat the modal interpolation of Lemma~\ref{lem:quadratic} in $L^2_t$
with $\|ahw\|\lesssim\|ah\nabla w\|$ and $\|\sqrt h\nabla w\|$.
This requires no uniform bound for $\partial_y^2 v_3$.

\subsection{The streamwise mean and the exact source terms}
For a scalar $J$ independent of $x$ define
\[
 N[J]=J\partial_xw+(\phi J_y+w_3 J_z)e_1,\qquad
 f(P)=\Lambda^2P_2+\partial_yD_P ,
\]
where $D_P$ and $G_P$ use the formulas of Section~\ref{sec:energy}.
Incompressibility gives the intermediate identity
\[
 D_{N[J]}=-J\partial_x\partial_y\phi+J_y\partial_x\phi
                +2J_z\partial_xw_3.
\]
On differentiation the terms containing $J_y\partial_x\partial_y\phi$
cancel. In the horizontal curl we use
$J_z(\partial_x w_1+\partial_z w_3)=-J_z\partial_y\phi$. We obtain
\[
\begin{aligned}
 f(N[J])&=-J\partial_x q
 -2J_z\partial_z\partial_x\phi+(J_{yy}-J_{zz})\partial_x\phi+
 2\partial_y(J_z\partial_x w_3),\quad q=\Delta\phi,\\
 G_{N[J]}&=J\partial_x\omega+J_y\partial_z\phi-J_z\partial_y\phi+
 J_{yz}\phi+J_{zz}w_3 .
\end{aligned}
\]
Set $F^R=G_{N[R]}$, $f^R=f(N[R])$. At fixed signed $k_1$ we have
\[
\boxed{\ \|F^R\|+\|f^R\|_{L_W^2H^{-1}_a}\lesssim r\nu^{-1/2} E_a .\ }
\]
Indeed, on the cross-section $\|u\|_\infty\lesssim
\|\Lambda^{1/2}Du\|_2$ for zero-trace $u$ by one-dimensional
interpolation and $\sum_{k_3}h^{-2}\lesssim1$.
Use also $H^{1/2}_{y,z}\hookrightarrow L^4$ and
$\|R\|_\infty+\|\nabla R\|_4+\|\nabla^2 R\|_2\lesssim r$.
The energy gives
\[
\begin{aligned}
\|aD\phi\|+\|\Lambda^{1/2}D\phi\|&\lesssim\nu^{-1/4} E_a,\\
\|\Delta\phi\|+\|\Lambda^{3/2}D w_3\|
&\lesssim\nu^{-1/2} E_a,\\
\|D\phi\|_{L_W^2L^4_{yz}}+
\|\phi\|_{L_W^2L^\infty_{yz}}
&\lesssim\nu^{-1/4} E_a,\\
\|a w_3\|_{L_W^2L^\infty_{yz}}+\|a\omega\|
&\lesssim\nu^{-1/2} E_a .
\end{aligned}
\]
For the third line interpolate $D\phi$ between $L^2$ and $H^1$.
For the last use $\partial_x\omega=\Lambda^2w_3-\partial_z\partial_y\phi$.
To estimate $-R\partial_x\Delta\phi$ in the dual norm, integrate by
parts against a zero-trace test function. The resulting terms cost
$Cr\|aD\phi\|$ using $L^\infty$ on $R$, and $L^4$ on $\nabla R$ and
the test function. In the two middle terms use
$\|g\|_{H^{-1}_a}\le a^{-1}\|g\|_2$ to remove $\partial_x$.
The last term costs $2\|R_z\partial_xw_3\|$. For $F^R$ the products
are $R\partial_x\omega$, $\nabla R\,\nabla\phi$ and
$\nabla^2 R\,(\phi,w_3)$. The displayed estimates prove the claim.

Write $N^B=N[B]$, $L_B=L_0+B\partial_x$, and introduce
\[
 \mathcal R=\partial_x\Lambda^{-2}\partial_z,\qquad
 T=B_{zz}\partial_x\Lambda^{-2},\qquad
 A(\omega)=\partial_x^2\Lambda^{-2}\omega .
\]
Here $T$ denotes an operator when added to $L_B$. Since
$\partial_x w_3=A(\omega)+\mathcal R\partial_y\phi$, setting
\[
\begin{aligned}
 f_r&=\Lambda^2(N-N^B)_2+\partial_y D_{N-N^B},\\
 F&=G_{N-N^B}+B_y\partial_z\phi-B_z\partial_y\phi+
       B_{yz}\phi+B_{zz}\partial_z\Lambda^{-2}\partial_y\phi .
 \end{aligned}
\]
yields the exact equations
\[
\begin{aligned}
 (L_B+T)\omega&=2y\partial_z\phi-F,\\
 L_B q+2\partial_x\phi&=f_r+f_B+2\partial_y(B_z A(\omega)),\\
 f_B&=-2B_z\partial_z\partial_x\phi+
 (B_{yy}-B_{zz})\partial_x\phi+
 2\partial_y(B_z\mathcal R\partial_y\phi).
 \end{aligned}
\]
For $f_B$ use the $a^{-1}$ dual bound on the first two terms and
duality on the last, giving cost $CbE$. In $F$ the four displayed
terms involving $B$ have the same bound. For the rest use
$N-N^B=P_{\ne}A_{\rm nl}+N[v]+N[R]$. For $N[R]$ take the square
sum of the boxed estimate above. For each of the first two terms $P$ use
$\|f(P)\|_{L_W^2 H^{-1}}+\|G_P\|\lesssim\|\nabla_h P\|$,
where $H^{-1}$ denotes the square sum of the $H^{-1}_a$ norms and
$L_W^2$ includes $W$. We obtain
\[
\begin{aligned}
 \|F\|+\|(f_r,f_B)\|_{L_W^2H^{-1}}
 &\lesssim (\nu^{-1}E+\nu^{-3/4}M+\nu^{-1/2}r+b)E .
\end{aligned}
\]
Under the assumptions
\begin{equation}\label{eq:bootstrap}
 E+M\le\eta\nu^{3/2},\qquad r\le\eta\nu
\end{equation}
the right side is at most $C\eta\sqrt\nu\,E$ and
$b\le C\eta\sqrt\nu$. We will also use
$b_0\lesssim\eta\nu^{3/4}$ for the initial response only.
% ---- coupling.tex ----
\section{Scalar propagation and the Squire equation}\label{sec:squire}

Fix $k_1=\sigma a\ne0$ and retain the entire spanwise Fourier series.
Here and in the next two sections put
\[
 \epsilon=\nu/a,\qquad \kappa=\epsilon^{-1/3},\qquad
 m=\min\{(\nu a)^{-1/4},\nu^{-1/2}a^{-1}\}.
\]
Recall that $D=(\partial_y,\partial_z,a)$ and that $\Lambda$ has symbol
$h=(a^2+k_3^2)^{1/2}$. In this section the time weight in the space-time
norms can be either $W$ or $W^2$. We first establish two scalar estimates
that distinguish forcing of the form $yg$ from general forcing. The
factor $y$ vanishes at the stationary streamline.

\subsection{The Dirichlet inverse at fixed temporal frequency}\label{sec:scalar0}

Take the Fourier transform in $t,z$ after multiplication by
$\exp(\beta\sqrt\nu\,t)$, $0\le\beta\le2c$. The corresponding
parameter multiplying $\sqrt{\nu a}$ in the appendices is
$\beta_{\rm app}=\beta/\sqrt a$. With $D_h=(\partial_y,h)$,
$\Delta_h=\partial_y^2-h^2$, set
\[
 \mu=1+\tau/k_1,\quad p=\mu-y^2,\quad
 \mathcal A=-\epsilon\Delta_h+i\sigma p-\beta\sqrt\nu/a,\qquad
 R_k=(a\mathcal A)^{-1}
\]
with homogeneous Dirichlet data. Uniformly in $\mu\in\mathbb R$,
\begin{equation}\label{eq:scalar-basic}
 \|R_k\|_{2\to2}\lesssim m^2,\qquad
 \sqrt\nu\|D_h R_k\|_{2\to2}\lesssim m.
\end{equation}
For $|\mu|\le2$ define
\[
 s=\sqrt{|\mu|}+\epsilon^{1/4},\qquad
 d=(\epsilon/s)^{1/3},\qquad \rho=sd.
\]
Then $d\le s$, $\nu=a\rho d^2$ and $a\rho\ge\sqrt{\nu a}$.
At $\beta=0$ solve $a\mathcal A u=f$ by coercivity.
The set $|p|\le\rho$ has length $O(d)$. Indeed, if
$\sqrt{|\mu|}\lesssim\epsilon^{1/4}$ then $|y|\lesssim d$ there.
Otherwise the possible components lie within $O(d)$ of the two roots
for positive $\mu$, and the set is empty for sufficiently negative $\mu$.
Choose a smooth approximation $\eta$ of the sign function, equal to it
outside $(-1,1)$ and satisfying $\eta(x)x\ge0$. On the support of
$\partial_y\eta(p/\rho)$ we have $|y|\lesssim s$, so this derivative is
$O(d^{-1})$. Use $\eta(p/\rho)u$ in the imaginary part and $u$ in the
real part. Writing $l=\|u\|_2$ and $j=\|D_hu\|_2$, and bounding the
mass in the layer by $Cd\|u\|_\infty^2\lesssim dlj$, we get
\[
 a\rho l^2\lesssim \|f\|_2l+(\nu/d+a\rho d)jl,\qquad
 \nu j^2\le\|f\|_2l.
\]
Consequently,
\begin{equation}\label{eq:scalar-layer}
 \|R_k\|\lesssim(a\rho)^{-1},\quad
 \|D_hR_k\|+\|R_k\partial_y\|\lesssim(\nu a\rho)^{-1/2},\quad
 \|D_hR_k\partial_y\|\lesssim\nu^{-1}.
\end{equation}
The last two bounds follow by applying the same estimates to the
adjoint and using the real part for divergence data. For $|\mu|>2$
the imaginary part has fixed sign, and one can replace $\rho$ by
$|\mu|$ in these bounds. Energy also gives $\|R_k\|\le(\nu h^2)^{-1}$
at zero shift. A Neumann series preserves all these inequalities
up to absolute constants for $2c$ sufficiently small, since the
unshifted norm times $2c\sqrt\nu$ is small. This proves
\eqref{eq:scalar-basic}.

Let $S_0$ be the causal zero-data inverse of
$L_0=\partial_t-\nu\Delta+i\sigma a(1-y^2)$ with Dirichlet conditions.
We justify the Fourier estimates for this inverse. The unweighted
homogeneous semigroup is a contraction. Multiply its trajectory by
a smooth time cutoff which rises from zero to one over $[0,m^2]$
and falls back to zero over $[T,T+m^2]$, $T>m^2$. The $L^2_t$ norm of
the derivative of the cutoff is $O(m^{-1})$. Plancherel and
\eqref{eq:scalar-basic} give an $L^2_t L^2$ bound of $Cm$ times the
initial norm on $[m^2,T]$, and contraction covers the initial interval.
Letting $T$ tend to infinity and using monotonicity gives an operator
norm at most $1/2$ at time $C_0m^2$ for a fixed $C_0$.
Iteration gives exponential decay at rate $c_1/m^2\ge c_1\sqrt\nu$.
Reduce $c$ if necessary. The causal solution for a source extended by
zero past $T$ thus admits the weighted Fourier transform. On the time
line, approximate by compactly supported sources and use
\eqref{eq:scalar-basic}. Uniqueness in weighted $L^2$ follows from
invertibility at each temporal frequency. Some decompositions below
use this whole-line inverse on fields that need not themselves be causal.

\subsection{Two estimates for forcing with a factor of \(y\)}
For $g$ with zero trace at both walls we claim
\begin{equation}\label{eq:y-refined}
 \|S_0(yg)\|+\kappa^{-1}\|DS_0(yg)\|
 \lesssim \frac{\sqrt\kappa}{a}\|\Lambda^{-1/2}Dg\|.
\end{equation}
For arbitrary $g\in L^2$ in the weighted norm we also have
\begin{equation}\label{eq:y-coarse}
 \|S_0(yg)\|+\kappa^{-1}\|DS_0(yg)\|
 \lesssim\frac{\kappa}{a}\|g\|.
\end{equation}
For the first bound take one transformed coefficient, still denoted by
$g$. If $h\le\kappa$ and $|\mu|\le2$, put
\[
 u_0=\frac{yg}{\nu h^2+a\rho+ik_1p},\qquad
 R_k(yg)-u_0=R_k[(a\rho+\beta\sqrt\nu)u_0+\nu u_0''] .
\]
This identity holds weakly since $u_0$ has zero trace. With
$\xi=\big||y|-\sqrt{|\mu|}\big|$, the function
$y/(\epsilon h^2+\rho+i\sigma p)$ and its derivative are bounded
by $C/(d+\xi)$ and $C/(d+\xi)^2$, respectively. Indeed,
$|p|\ge\xi(|y|+\sqrt{|\mu|})$ and on $\xi\le d$ one has
$|y|\lesssim s$, $\rho=sd\ge d^2$. Thus
\[
 \|u_0\|_2+d\|u_0'\|_2
 \lesssim a^{-1}\big(d^{-1/2}\|g\|_\infty+\|g'\|_2\big).
\]
By \eqref{eq:scalar-layer} this controls the same norm of $R_k(yg)$.
Use $d^{-1}\lesssim\kappa$, $h/\kappa\le1$ and
$\|g\|_\infty^2\lesssim h\|g\|_2^2+h^{-1}\|g'\|_2^2$ to obtain
\[
 \|R_k(yg)\|_2+\kappa^{-1}\|D_hR_k(yg)\|_2
 \lesssim a^{-1}\sqrt{\kappa/h}\,\|D_hg\|_2.
\]
For $|\mu|>2$ use the bounds $C/a$ and $C(\nu a)^{-1/2}$ on the
two operators, with $(\nu a)^{-1/2}=\kappa^{3/2}/a$. When
$h\ge\kappa$, the two coefficients $(\nu h^2)^{-1}$ and
$(\kappa\nu h)^{-1}$ are at most $\sqrt{\kappa h}/a$. Squaring
and integrating proves \eqref{eq:y-refined}.

For \eqref{eq:y-coarse} write $R=\mathcal A^{-1}$. The imaginary
part of the equation gives, for $|\mu|\le2$,
\[
 \|yRg\|_2\lesssim (s/\rho+\rho^{-1/2})\|g\|_2
 \lesssim\kappa\|g\|_2 .
\]
Use $|y|\le1$ for the remaining $\mu$. Applying this argument to the
adjoint gives $\|R(yg)\|_2\lesssim\kappa\|g\|_2$. The real part yields
$\|D_hR(yg)\|_2\lesssim\kappa^2\|g\|_2$ because
$\epsilon=\kappa^{-3}$ and $(\beta\sqrt\nu/a)\kappa^2\lesssim\kappa$.
Divide by $a$ and apply Plancherel. In particular, for
$u=R_k(2iy k_3\phi_k)$ the two estimates at fixed frequency give
\[
 \|u\|_2+\kappa^{-1}\|D_hu\|_2
 \lesssim a^{-1}\min\{\kappa,\sqrt{\kappa h}\}\|D_h\phi_k\|_2.
\]

\subsection{The variable coefficient and ordinary forcing}
Let $B$ be real with $\|B\|_{L^\infty_tW^{2,\infty}_{y,z}}\le b
\le\eta_0\sqrt\nu$. Recall the operators
\[
 L_B=L_0+i\sigma aB,\qquad
 T=B_{zz}\partial_x\Lambda^{-2},\qquad
 \mathfrak L=L_B+T .
\]
In the following proposition $u$ denotes a scalar Dirichlet solution.
Write $H=\|u\|$, $J=\|Du\|$, $H_-=\|\Lambda^{-1/2}u\|$,
$J_-=\|\Lambda^{-1/2}Du\|$ and $V=\|D\phi\|$.

\begin{proposition}\label{prop:squire}
Uniformly on finite time intervals, for $\mathfrak Lu=f$, $u(0)=u_0$,
\begin{align}
 H+\sqrt\nu\,mJ&\lesssim m\|u_0\|_2+m^2\|f\|,\label{eq:plain-u}\\
 H_-+\sqrt\nu\,mJ_-&\lesssim m\|\Lambda^{-1/2}u_0\|_2+
 m^2\|\Lambda^{-1/2}f\|.\label{eq:plain-v}
\end{align}
For $\mathfrak Lu=2y\partial_z\phi$, $u(0)=0$, with $\phi$ of zero trace,
\begin{align}
 H+\kappa^{-1}J&\lesssim(\kappa/a)V,\label{eq:y-u}\\
 H_-+\kappa^{-1}J_-&\lesssim(\sqrt\kappa/a)V.\label{eq:y-v}
\end{align}
\end{proposition}

\begin{proof}[Proof of \eqref{eq:plain-u}--\eqref{eq:plain-v}]
For fixed $\nu,a$ the two perturbations are bounded in $L^2$, so local
solutions follow by iteration of Duhamel's formula. Work first with smooth
solutions. Consider $L_B$ alone. For $a\le K^2$ or $a\ge\nu^{-1/2}$,
where $K$ is a large fixed constant, one has respectively
\[
 a m^2 b\le\eta_0 K,\qquad a m^2 b\le\eta_0 .
\]
Thus the unperturbed $H$ estimate absorbs the contribution of
$i\sigma aBu$. The real part gives
\begin{equation}\label{eq:scalar-real}
 \sqrt\nu\,mJ\lesssim m\|u_0\|_2+m^2\|f\|+H
\end{equation}
since $\sqrt\nu m^2\le1$. Here the skew-adjoint multiplication is
used on the entire cross-section.

For $a\ge K^2$ let $\ell=K/\sqrt a$. Choose a smooth real partition
$\sum_j\chi_j^2=1$ on the spanwise circle with equally spaced centers
$z_j$, uniformly finite overlap, supports of width $O(\ell)$ and
$\|\partial_z^p\chi_j\|_\infty\le C_p\ell^{-p}$. Specifically take
$N_\ell=\lceil 2\pi/\ell\rceil$ grid points at spacing
$2\pi/N_\ell\asymp\ell$. Translate a fixed smooth bump rescaled to
this spacing, positive on the middle interval of radius one spacing
and supported within two spacings. Divide by the square root of the
sum of squares of the translates. These choices also give a lower
bound on the distance between separated patches in Section~\ref{sec:low}.
Put
\begin{equation}\label{eq:partition}
 \begin{aligned}
 B_j(t)&=B(t,0,z_j),&\theta_j(t)&=\sigma a\int_0^t B_j(r)\,dr,\\
 u_j&=e^{i\theta_j}\chi_j u,& E_j&=2\chi_j'\partial_z+\chi_j'' .
 \end{aligned}
\end{equation}
For $a<K^2$ use one patch with $\ell=1$, $\chi=1$ and
$B_j=\theta_j=0$. We use these conventions throughout. Given a family
of norms, a subscript $\Sigma$ on a norm denotes the square root of
the sum of its squares over $j$.

For $K^2\le a\le\nu^{-1/2}$ freeze only the spatial value, retaining
the exact time dependence. Then
\[
 L_0u_j=e^{i\theta_j}
 [\chi_j f-\nu E_ju+i\sigma a(B_j-B)\chi_j u] .
\]
On the patch the difference is a function of size $O(b\ell)$ plus
$y$ times a function of size $O(b)$. Apply \eqref{eq:scalar-basic}
and \eqref{eq:y-coarse} to the two parts and take the square sum.
This gives
\[
 H\lesssim m\|u_0\|_2+m^2\|f\|+
 \nu m^2(\ell^{-1}J+\ell^{-2}H)+(ab\ell m^2+b\kappa)H.
\]
Use \eqref{eq:scalar-real} together with
\[
 \sqrt\nu m/\ell\le(\nu a)^{1/4}/K,\qquad
 ab\ell m^2\le\eta_0 K,\qquad b\kappa\le\eta_0 .
\]
Choose $K$ large and then $\eta_0$ small to absorb the errors.

For the remaining terms we have
\[
 \|T\|_{2\to2}\le b/a,\qquad
 \|\Lambda^{-1/2}T\Lambda^{1/2}\|_{2\to2}
 \le a^{-1/2}ba\,a^{-3/2}=b/a.
\]
Conjugation by $\Lambda^{-1/2}$ also produces
$i\sigma a[\Lambda^{-1/2},B]\Lambda^{1/2}$. Its norm is $O(b)$ since
\[
 \left|\sqrt{h(l)/h(n)}-1\right|\le |l-n|/a,\qquad
 \sum_n |n\widehat B_n|\lesssim b
\]
by the uniform $H^2_z$ bound and Cauchy--Schwarz. Here $h(l)$ is
$(a^2+l^2)^{1/2}$. Since $m^2b\le\eta_0$, these costs are absorbed
using the $L_B$ estimate. No third spatial derivative of $B$ is needed.
\end{proof}

\subsection{Localized forcing and the negative half derivative}
\begin{proof}[Proof of \eqref{eq:y-u}--\eqref{eq:y-v}]
At $a\le K^2$ and $a\ge\nu^{-1/2}$ apply \eqref{eq:y-coarse} to
$2\partial_z\phi$ and \eqref{eq:y-refined} to
$2\partial_z\Lambda^{-1/2}\phi$. The zeroth order perturbations are
absorbed in $H,H_-$ as above. For the derivative part of the response
to the perturbations the additional factor is bounded by
\[
 C\nu^{-1/2}mab/\kappa\le
 \begin{cases}
 C\eta_0\nu^{1/12}a^{5/12},& a\le K^2,\\
 C\eta_0\nu^{-1/6}a^{-1/3},&a\ge\nu^{-1/2}.
 \end{cases}
\]
Both are uniformly bounded. This separate derivative estimate is
needed at the upper end.

On the intervening range $\kappa^{-1}\le\sqrt\nu\,m$. The ratio is
$(\nu/a)^{1/12}$ below $a=\nu^{-1/3}$ and $(\nu a^2)^{1/3}$ above it.
The ordinary source coefficient $Cm^2$ therefore controls both
terms on the left of \eqref{eq:y-u} and \eqref{eq:y-v}. Localize
$u$ and $\Lambda^{-1/2}u$ as in \eqref{eq:partition}. The errors from
cutoff derivatives cost at most
\[
 C(\nu m^2\kappa/\ell+\nu m^2/\ell^2)\lesssim K^{-1}+K^{-2},
 \qquad
 \nu m^2\kappa/\ell\le\nu^{1/6}a^{1/3}/K\le K^{-1}.
\]
The differences of $B$ cost $O(ab\ell m^2+b\kappa)$ as before.
Estimate $T$ and the commutator of multiplication with
$\Lambda^{-1/2}$ on the entire cross-section before localization.
Their contribution costs $O(m^2 b)$.

The map $f\mapsto(\chi_j f)_j$ is uniformly bounded from
$H^{-1/2}_a(z)$ into its Hilbert direct sum, where
$\|f\|_{H^\alpha_a(z)}=\|\Lambda^\alpha f\|_{L^2_z}$.
Indeed, its adjoint is bounded from the direct sum to the single
space in $L^2$ and $H^1_a(z)$ by finite overlap,
$\sum_j|\chi_j'|^2\lesssim\ell^{-2}$ and $a\ell\ge1$.
Interpolate and dualize. The same proof works with $\ell\chi_j'$.

Use \eqref{eq:y-coarse} for the local forcing of $u$. For the other
equation put $g_j=2e^{i\theta_j}\chi_j\partial_z\Lambda^{-1/2}\phi$.
The phase has no spatial derivatives. Thus
\[
 \|\Lambda^{-1/2}Dg_j\|_\Sigma
 \lesssim\|\Lambda^{-1}\partial_zD\phi\|
 +\ell^{-1}\|\Lambda^{-1}\partial_z\phi\|
 \lesssim (1+(a\ell)^{-1}) V .
\]
Apply \eqref{eq:y-refined} to $yg_j$. Keeping the derivative inside
$g_j$ saves a loss of order $\nu^{-1/6}a^{-5/6}$ in an estimate of
the cutoff term alone. Reconstruct the gradients by
$\sum_j\chi_j\chi_j'=0$ and absorb as above. We take
$\nu_0\le K^{-4}$ to order the ranges. Approximate $\phi$ in
$L^2_W H^1_0$ by smooth zero-trace functions. The last display
applied to differences shows convergence of $\Lambda^{-1/2}Dg_j$
in the square sum. This does not require $Dg_j$ itself to converge
in $L^2$. The ordinary forcing converges in $L^2_W L^2$, so the
limiting scalar solution is identified by uniqueness. Weak lower
semicontinuity preserves the estimates independently of the interval.
\end{proof}

\subsection{Recovery of the spanwise velocity and higher energies}
Write $\mathfrak L\omega=2y\partial_z\phi-F$ and let $\omega^y$
be the response to the first term with zero initial data. Denote
$\omega-\omega^y$ by $\omega^r$ in this subsection. Set
\[
 U_+=\|\Lambda^{1/2}D\phi\|,\qquad
 L_a=a\|\omega(0)\|_2+am\|F\|,\qquad
 \mathcal K_a=X_a+L_a+\nu^{-1/4}\|F\|+\|D\omega(0)\|_2 .
\]
We prove $E_a\lesssim\mathcal K_a$. Proposition~\ref{prop:squire} gives
\begin{align*}
 H(\omega^y)+\kappa^{-1}J(\omega^y)&\lesssim\kappa V/a,&
 H_-(\omega^y)+\kappa^{-1}J_-(\omega^y)&\lesssim\sqrt\kappa V/a,\\
 H(\omega^r)&\lesssim m L_a/a,&
 J(\omega^r)&\lesssim\nu^{-1/2}L_a/a .
\end{align*}

\paragraph{The \(E_3\) terms.}
Use $\Lambda^2w_3=\partial_x\omega+\partial_z\partial_y\phi$.
All contributions of the second term are bounded by $X_a$ by
Dirichlet elliptic regularity. For the time integrals it remains to bound
\[
 \nu^{1/2}aJ_-+\nu^{3/4}aJ+\nu^{1/4}a^{3/2}H_-
 \lesssim \mathcal K_a .
\]
For $\omega^r$ use $h\ge a$ and $m\le(\nu a)^{-1/4}$.
For $\omega^y$ the terms are bounded respectively by constants times
$\sqrt a V$, $\nu^{1/12}a^{2/3}V$ and $\nu^{1/12}a^{2/3}V$.
Here
\[
 \nu^{1/12}a^{2/3}\lesssim\sqrt a+\nu^{1/4}a,\qquad
 (\sqrt a+\nu^{1/4}a)V\lesssim X_a .
\]
For the time suprema we need $\nu^{1/8}a|\Lambda^{-1/2}\omega|_\infty$
and $\nu^{1/4}a|\omega|_\infty$. The real part in $L^2$ gives
$|\omega^r|_\infty\lesssim L_a/a$ by
$m^2\sqrt\nu\le1$, $m^2b/a\le\eta_0$ and
$\|F\|H(\omega^r)\lesssim (L_a/a)^2$.
For $\omega^y$ take real parts at orders zero and $-1/2$ in $z$.
With $H,H_-$ evaluated on this component,
\begin{align*}
 \nu^{1/2}a^2|\omega^y|_\infty^2
 &\lesssim\nu^{1/2}a^2[(\sqrt\nu+b/a)H^2+VH],\\
 \nu^{1/4}a^2|\Lambda^{-1/2}\omega^y|_\infty^2
 &\lesssim\nu^{1/4}a^2[(\sqrt\nu+ab+b/a)H_-^2+VH_-].
\end{align*}
After substitution the coefficients of $V^2$ are bounded by
$C(a+\sqrt\nu a^2)$. In the first line compare
$\nu\kappa^2+\sqrt\nu a\kappa$ with this bound, and in the second
compare $\nu^{1/4}(\sqrt\nu\kappa+a\sqrt\kappa)$.
After division by $a$, powers $1/3$ and $1/6$ of $\sqrt\nu a$ are
bounded by $1+\sqrt\nu a$. The remaining contribution satisfies
$\nu^{1/4}ab\kappa/(a+\sqrt\nu a^2)\lesssim\eta_0\nu^{1/4}$.

\paragraph{The \(Z\) terms.}
For fixed $a,\nu,T$, place all zeroth order terms in the force of
the Dirichlet heat equation. The force is in $L^2_tL^2$ and
$\omega(0)\in H^1_0$ by tangential differentiation of no slip.
Testing Dirichlet spectral truncations against $-\Delta\omega$ and
applying the same estimate to differences gives
$\omega\in C H^1_0\cap L^2 H^2$ and $\partial_t\omega\in L^2L^2$
on this interval. This justifies the tests below. Only the following
weighted estimates have to be uniform.

Test separately for the two components against $-\Delta\omega$,
using $\Lambda^{-1/2}$ on both factors for the first energy and
no multiplier for the second. Here $\omega$ denotes the component
being tested and
$f_e=F_r+i\sigma a B\omega+T\omega$, with $F_r=F$ for $\omega^r$
and $F_r=0$ for $\omega^y$. Multiply the energies by $\nu^{3/4}$ and
$\nu^{5/4}$, respectively. Young's inequality on the highest derivative,
followed by a square root, gives the costs
$\nu^{-1/8}\|\Lambda^{-1/2}f_e\|$ and $\nu^{1/8}\|f_e\|$.
Even with the larger first coefficient we have
\begin{align*}
 \nu^{-1/4}\|\Lambda^{-1/2}f_e\|
 &\lesssim\nu^{-1/4}\|F\|+\nu^{-1/4}b(mL_a+\sqrt\kappa V),\\
 \nu^{1/8}\|f_e\|&\lesssim\nu^{1/8}\|F\|+
 \nu^{1/8}b(mL_a+\kappa V).
\end{align*}
Both are $O(\mathcal K_a)$ since $b\le\eta_0\sqrt\nu$.
We used the $O(b)$ bound on multiplication by $B$ in $H^{-1/2}_a(z)$.
For the first energy transfer one derivative to the vanishing-trace
source and use $\|\Lambda^{-1/2}D(y\partial_z\phi)\|\lesssim U_+$.
Use Young's inequality directly for this source in the second energy.
The commutator of $D$ with the base transport has norm $O(a)$.
Writing $\mathbf 1_y$ for the indicator of the $\omega^y$ calculation,
we obtain
\begin{align*}
 &\nu^{3/4}\big(|\Lambda^{-1/2}D\omega|_\infty^2+
          \nu\|\Lambda^{-1/2}\Delta\omega\|^2\big)\\
 &\qquad\lesssim\mathcal K_a^2+
     \nu^{3/4}(aH_-J_-+\sqrt\nu J_-^2+\mathbf 1_y U_+J_-),\\
 &\nu^{9/4}\|\Delta\omega\|^2
 \lesssim\mathcal K_a^2+
 \nu^{5/4}(aHJ+\sqrt\nu J^2+\mathbf 1_y\nu^{-1}V^2).
\end{align*}
For $\omega^y$ the three terms after $\mathcal K_a^2$ in the first
bound are at most constants times
$\nu^{1/12}a^{-1/3}V^2$, $\nu^{1/4}a^{-1}V^2$
and $\nu^{1/4}a^{-1/2}U_+V$. The first two in the second bound
are controlled by $\nu^{1/4}V^2$ and $\nu^{5/12}a^{-2/3}V^2$.
Use $\nu^{1/4}\sqrt a U_++\sqrt a V\lesssim X_a$.
For $\omega^r$ insert the bounds on $H,J$ directly, for example
$\nu^{3/4}aHJ\lesssim\nu^{1/4}mL_a^2/a\lesssim L_a^2$.
The term $\nu^{1/2}J_-$ has already been estimated.
Summing over both signs and all $a$ yields
\begin{equation}\label{eq:EfromX}
 E\lesssim\delta+X+\|amF\|+\nu^{-1/4}\|F\|.
\end{equation}

\subsection{The projected feedback}\label{sec:feedback}
Let $A=\partial_x^2\Lambda^{-2}\omega^y$ and
$\mathcal R=\partial_x\Lambda^{-2}\partial_z$. Proposition~\ref{prop:squire}
implies
\begin{equation}\label{eq:roughA}
 \|A\|\le\sqrt a H_-(\omega^y)\lesssim\nu^{-1/6}a^{-1/3}V,\qquad
 \|DA\|\le\sqrt a J_-(\omega^y)\lesssim\nu^{-1/2}V .
\end{equation}
For $a\ge\nu^{-1/5}$ the first coefficient is at most $\sqrt a$.
At smaller $a$ we use the correlation of $A$ and $\phi$.
Indeed $\Lambda^2 A=\partial_x^2\omega^y$,
$[L_B,\Lambda^2]A=\partial_x(B_{zz}A+2B_z\partial_z A)$, and
$\partial_x^2T\omega^y=\partial_x(B_{zz}A)$. These last two terms
enter with the same sign and add up to $2\partial_x\partial_z(B_z A)$.
Applying $\Lambda^{-2}$ gives
\begin{equation}\label{eq:Aeq}
 L_B A+2\mathcal R(B_z A)=2y\partial_x\mathcal R\phi .
\end{equation}
Of the two coefficients $B_z$ and $B_{zz}$ in this projection, only
$B_z$ requires a multiplier bound in negative temporal regularity.

\section{The coupled problem with zero initial data}\label{sec:couple}

The equation for the normal velocity and \eqref{eq:Aeq} contain the
same transport by $B$. We freeze it with a common phase and estimate
a corrected normal velocity. Only low streamwise frequencies will
require a nonzero correction.

\begin{proposition}\label{prop:couple}
Suppose $B$ is real, vanishes at both walls and at $t=0$, and satisfies
\[
 \|B\|_{L^\infty_tW^{2,\infty}_{y,z}}\le b,\qquad
 \|\partial_t B\|_\infty\le\nu b,\qquad b\le\eta_0\sqrt\nu .
\]
There are absolute $\eta_0,\nu_0>0$ such that, for $0<\nu\le\nu_0$,
every $a\ge1$ and either sign of $k_1$, the system
\begin{equation}\label{eq:coupled}
 \begin{aligned}
 L_Bq+2\partial_x\phi&=f+2\partial_y(B_z A),&q&=\Delta\phi,\\
 L_B A+2\mathcal R(B_z A)&=2y\partial_x\mathcal R\phi,\\
 \phi|_\partial=\partial_y\phi|_\partial&=A|_\partial=0,&
 q(0)&=A(0)=0
 \end{aligned}
\end{equation}
has a unique solution on $[0,T]$ and
\begin{equation}\label{eq:couplegoal}
 X_a(\phi)\lesssim\mathcal O,\qquad
 \mathcal O=\nu^{-1/2}\|f\|_{L^2_W H^{-1}_a}.
\end{equation}
The constant is independent of $T$. The same bound holds for the
first equation alone with $A=0$.
\end{proposition}

\subsection{Extension and auxiliary norms}\label{sec:extend}
Regard $B$ and $f$ as given and extend the original equations first.
Set $f=0$ outside $[0,T]$, $B=0$ for negative times and
$B(t)=B(T)\varrho(\nu(t-T))$ for $t>T$, where $\varrho$ is smooth,
compactly supported and one near zero. The assumptions persist up to
fixed constants, including the time Lipschitz bound since $B(0)=0$.

For fixed $a,\nu$ take the state space $H^{-1}_a\times L^2$ for
$(q,A)$. The Dirichlet inverse $\Delta_D^{-1}$ identifies $H^{-1}_a$
isometrically with $H^1_0$ equipped with the $D$ norm. The clamped
evolution is realized by the sectorial form of Appendix~M in the latter
space. Its direct sum over $k_3$ gives the unperturbed evolution,
since the lower order terms are bounded for fixed $a$ uniformly in
$k_3$. Multiplication by $B$ acts boundedly on $H^{-1}_a$,
$\partial_y(B_z\,\cdot)$ maps $L^2$ into $H^{-1}_a$, and
$2y\partial_x\mathcal R\Delta_D^{-1}$ maps $H^{-1}_a$ into $L^2$.
Both $\mathcal R(B_z\,\cdot)$ and $B\partial_x$ are bounded on $L^2$.
Duhamel iteration on successive short intervals gives existence and
uniqueness, with constants at this step allowed to depend on $a,\nu,T$.
Equation~\eqref{eq:Aeq} and uniqueness imply that $A$ is exactly the
projection of $\omega^y$ from Section~\ref{sec:feedback}.
In particular \eqref{eq:roughA} holds on every finite interval.

Extend the solution by zero to negative time. After the supports of
$B,f$ end, the first equation is unperturbed and homogeneous, and the
second has only the linear forcing from $\phi$. The weighted norms
are finite before any uniform estimate. Indeed, for fixed $a$ only
finitely many $k_3$ have $h\le4\kappa$, where the spectral argument
of Appendix~S applies. The remaining modes are summable by the uniform
energy estimates of Appendices~P.1 and M.4. More explicitly, for the
first equation the terms containing $B$ can already be viewed as known,
compactly supported $L^2_tH^{-1}_a$ forcing by the local construction.
Use the unperturbed zero-data estimates on this source, then the scalar
estimates for $A$. Take $c$ small enough to permit the doubled weight.
This establishes finiteness without the uniform assertion of
Proposition~\ref{prop:couple}. All corrections below act on this
whole-line solution. Restriction to $[0,T]$ at the end gives the
original solution by uniqueness. No time derivative of a terminal
cutoff of $q$ occurs.

For all $a\ge1$ set
\[
 V=\|D\phi\|,\qquad Y=\|yD\phi\|,\qquad Q=\|q\|,\qquad
 M_a=\sqrt a V+aY .
\]
For $a\le9\nu^{-1/2}$ use \eqref{eq:partition}, including its
single-patch convention, for
$\phi_j,A_j$. Norms on the line include $W$, and temporal Fourier
multipliers act after this weighting. Set
\begin{align*}
 s&=\sqrt{|1+\sigma\tau/a|}+\epsilon^{1/4},&
 P_q&=\nu^{-1/4}a^{-1/4}+\nu^{-1/3}a^{-2/3},\\
 \mathcal Z&=\sqrt a
 \|s^{-1/2}\widehat{W\phi_j}(\tau,0,z)\|_{L^2_{\tau,z},\Sigma},&
 \mathcal N&=M_a+\mathcal Z+P_q^{-1}Q+\sqrt\nu\|q|_\partial\|.
\end{align*}
Here $\partial$ denotes the two end points, with their Euclidean norm,
and $\mathcal Z$ uses only the time transform. This norm is finite
at fixed parameters by $s\ge\epsilon^{1/4}$ and the trace estimate.

Suppose that clamped fields $C_j$ on the line vanish also at $y=0$.
They may be noncausal. At fixed parameters we require
$WC_j\in L^2_tH^3$ and $W\partial_t C_j\in L^2_tH^1_0$, properties
verified for the correction in Section~\ref{sec:low}. Define
$\mathcal R_j=2\partial_y(B_z A_j)+(L_0\Delta+2\partial_x)C_j$ and
suppose that
\begin{equation}\label{eq:costC}
 \begin{aligned}
 &\nu^{-1/2}\|\mathcal R_j\|_{L^2_W H^{-1}_a,\Sigma}
 +a\|DC_j\|_\Sigma+P_q^{-1}\|\Delta C_j\|_\Sigma
 +\sqrt\nu\|(\Delta C_j)|_\partial\|_\Sigma\le H,\\
 &\nu^{-1/2}b\sqrt a\|A\|_{L^2_W H^{-1}_a}\le H,\qquad
 \nu^{-1/2}b\|A\|\le D_a H_1,\qquad
 D_a=\sqrt a+\nu^{-1/6}a^{-5/6}.
 \end{aligned}
\end{equation}
We shall prove
\begin{equation}\label{eq:aux-goal}
 \mathcal N\lesssim\mathcal O+H,\qquad
 X_a(\phi)\lesssim\mathcal O+H+H_1 .
\end{equation}
For $A=0$ take $C_j=0$ and $H=H_1=0$.

\subsection{Two classes of forcing for the clamped inverse}
Let $\psi$ be clamped on the line with $W\psi\in L^2_t H^3$,
$W\partial_t\psi\in L^2_t H^1_0$, and
$(L_0\Delta+2\partial_x)\psi=f_-+f_+$. Take $f_-$ in $L^2_W H^{-1}_a$
and $f_+$ in $L^2_W H^1_0$. Transform in $t,z$ and divide by $a$.
The estimates R1 and R2 of Appendix~A give
\begin{equation}\label{eq:os-mixed}
 \begin{aligned}
 &\sqrt a\|D\psi\|+a\|yD\psi\|
 +(\nu a)^{1/4}\|\Delta\psi\|+\sqrt\nu\|(\Delta\psi)|_\partial\|\\
 &\hspace{25mm}\lesssim
 \nu^{-1/2}\|f_-\|_{L^2_W H^{-1}_a}+a^{-1/2}\|Df_+\| .
 \end{aligned}
\end{equation}
Indeed R1 gives $a^{-1}\epsilon^{-1/2}$ for the first unscaled norm,
and $\sqrt a/(a\sqrt\epsilon)=\nu^{-1/2}$. For the second use
$h\ge a$, and for the last two use the factors $\epsilon^{3/4}$ and
$\epsilon$ of R1. In R2 the same conversions give $a^{-1/2}$ for all
four terms. The wall trace commutes with the time transform because it is a
bounded map on $H^1_y$ applied to $W\Delta\psi$. The inversion
requires no causality. R2 is used only
with vanishing wall data, and we do not infer a center trace from it.

\subsection{Localization and wall terms}\label{sec:patchcost}
Put $\Phi_j=\phi_j+C_j$. The localization commutes with the return
term because $\chi_j$ is independent of $y$. Direct expansion gives
\begin{equation}\label{eq:localizedOS}
 \begin{aligned}
 &(L_0\Delta+2\partial_x)\Phi_j-\mathcal R_j\\
 &\quad=e^{i\theta_j}\big[\chi_j f-\nu E_jq+E_j L_B\phi
     -\nu[\Delta,E_j]\phi-2i\sigma a\chi_j' B_z\phi\\
 &\hspace{50mm}{}+i\sigma a(B_j-B)\Delta(\chi_j\phi)\big].
 \end{aligned}
\end{equation}
To estimate $E_j L_B\phi$, compute $\Delta L_B\phi$ from
\eqref{eq:coupled} and retain the boundary values of $L_B\phi$.
This gives
\begin{align*}
 L_B\phi&=w_0+w_A+w_1+w_\partial,\\
 w_0&=\Delta_D^{-1}f,\qquad
 w_A=2\Delta_D^{-1}\partial_y(B_z A),\\
 w_1&=\Delta_D^{-1}\big[-4i\sigma a\partial_y(y\phi)
   +i\sigma a(2\nabla_{yz}B\cdot\nabla_{yz}\phi+\Delta_{yz}B\,\phi)\big],\\
 \Delta w_\partial&=0,\qquad w_\partial(\pm1)=-\nu q(\pm1).
\end{align*}

By duality and $a\ell\ge1$ the map $g\mapsto(\chi_j g)_j$ is bounded
in $H^{-1}_a$ with the square sum. Also,
\[
 E_jg=2\partial_z(\chi_j'g)-\chi_j''g,\qquad
 [\Delta,E_j]=4\chi_j''\partial_z^2+4\chi_j'''\partial_z+\chi_j^{(4)} .
\]
Transfer one derivative to the test function and use $h\ge a$.
It follows that
$\|E_j g\|_{H^{-1}_a,\Sigma}\lesssim\ell^{-1}\|g\|_2$ and
$\|[\Delta,E_j]\phi\|_{L^2_W H^{-1}_a,\Sigma}\lesssim\ell^{-2} V$.
For the final term of \eqref{eq:localizedOS} integrate once by parts,
using $|B_j-B|\lesssim b(\ell+|y|)$ on the patch and
$|\nabla_{yz}B|\lesssim b$. Apart from $E_j w_A,E_j w_1,E_jw_\partial$,
the sources for $\Phi_j$ in the first norm on the right of
\eqref{eq:os-mixed}, summed in squares, cost at most a constant times
\[
 \mathcal O+H+\sqrt\nu(\ell^{-1}Q+\ell^{-2}V)
 +\frac b{a\ell\sqrt\nu}V+
 \frac b{\sqrt\nu}(a\ell V+aY+V).
\]
In particular $E_jw_0$ costs $O((a\ell)^{-1}\mathcal O)$.
When derivatives of the cutoffs occur, $a\ge K^2$, and
\[
 \sqrt\nu\,\ell^{-1}P_q=
 K^{-1}\big((\nu a)^{1/4}+\nu^{1/6}a^{-1/6}\big)\lesssim K^{-1},
 \qquad \sqrt\nu\,\ell^{-2} V\le K^{-2}\sqrt{\nu a}\,M_a .
\]
The difference in $B$ costs $O(\eta_0 K M_a)$. In the single patch
case the whole term involving $B$ costs $O(\eta_0aV)$, also bounded
by $C\eta_0 K M_a$.

\paragraph{Commutator of the return term.}
For $\psi\in L^2$ the function $\xi=\partial_y\Delta_D^{-1}\psi$
may have a nonzero wall trace. However, $B_z$ vanishes there,
so $B_z\xi\in H^1_0$ and $\|D(B_z\xi)\|_2\lesssim b\|\psi\|_2$.
Duality and \eqref{eq:costC} now give
\[
 \|w_A\|\lesssim b\|A\|_{L^2_W H^{-1}_a},\qquad
 \nu^{-1/2}\|E_jw_A\|_{L^2_W H^{-1}_a,\Sigma}\lesssim H/K .
\]
The negative norm of $A$ is essential in this step.

\paragraph{Harmonic extension.}
For each mode the harmonic lift has $L^2_y$ norm at most $Ch^{-1/2}$
times the Euclidean norm of its two boundary values. Hence
\[
 \nu^{-1/2}\|E_jw_\partial\|_{L^2_W H^{-1}_a,\Sigma}
 \lesssim\sqrt\nu\,\ell^{-1}a^{-1/2}\|q|_\partial\|
 \le K^{-1}\mathcal N
\]
when the commutator is present.

\paragraph{Positive regularity.}
Only $f_+=e^{i\theta_j}E_jw_1$ uses R2. Tangential differentiation
preserves the zero trace of $w_1$. By the Dirichlet elliptic estimate,
the cutoff bounds and $a\ell\ge1$,
\[
 \|D E_j w_1\|_\Sigma
 \lesssim\ell^{-1}\|\Delta w_1\|
 \lesssim\ell^{-1}a(Y+V/a+bV).
\]
After multiplication by $a^{-1/2}$ the cost is at most
$CK^{-1}(aY+V+abV)\lesssim K^{-1}M_a$ since $b\sqrt a\lesssim\eta_0$.

\paragraph{Reconstruction.}
Put
\[
 J_0=\mathcal O+H+(K^{-1}+\eta_0 K)\mathcal N .
\]
Apply \eqref{eq:os-mixed} to $\Phi_j$ and subtract $C_j$ using
\eqref{eq:costC}. The identity $\sum_j\chi_j\chi_j'=0$ gives
\[
 D\phi=\sum_j\chi_j e^{-i\theta_j}D\phi_j,\qquad
 q=\sum_j\chi_j e^{-i\theta_j}\Delta\phi_j+
 \sum_j(\chi_j')^2\phi .
\]
The final term costs at most $C(a\ell)^{-2}Q$ and is absorbed when
there is more than one patch. At the walls $E_j\phi=0$, so that
$\Delta\phi_j=e^{i\theta_j}\chi_j q$ there. We have obtained
\begin{equation}\label{eq:partialN}
 M_a+P_q^{-1}Q+\sqrt\nu\|q|_\partial\|\lesssim J_0 .
\end{equation}

\subsection{A separate trace estimate at the stationary streamline}
Localize $q$ before commuting the Laplacian, and set
\[
 q_j^f=e^{i\theta_j}\chi_j q+\Delta C_j
       =\Delta\Phi_j-e^{i\theta_j}E_j\phi .
\]
Then
\[
 L_0 q_j^f+2\partial_x\Phi_j=\mathcal R_j+
 e^{i\theta_j}\big[\chi_j f-\nu E_jq+i\sigma a(B_j-B)\chi_jq\big].
\]
The entire right side is bounded by $C\sqrt\nu J_0$ in
$L^2_W H^{-1}_a$ with the square sum. For the last term, integrate
$q=\Delta\phi$ by parts with $\chi_j$ on the test function. The
cost of differentiating $\chi_j$ is $(a\ell)^{-1}$ relative to the
usual estimate using $|B_j-B|\lesssim b(|y|+\ell)$. Moreover,
\[
 \|q_j^f\|_{L^2_W H^{-1}_a,\Sigma}
 \lesssim\|D\Phi_j\|_\Sigma+\ell^{-1}\|\phi\|\lesssim a^{-1/2}J_0 .
\]
Take weighted transforms in $t,z$ and write $F_j$ for the transform
of the right side. Use $\mathcal A$ of Section~\ref{sec:scalar0} with
$\beta=c$. If $hs\ge1$, use
$|u(0)|\lesssim h^{-1/2}\|D_hu\|_2$ on $u=\widehat{W\Phi_j}$.
If $hs<1$, take a smooth function $\zeta_s$ of integral one, obtained
by dilating a fixed bump to $|y|\le s/2$. Since $\epsilon\le s^4$,
$|\mu|\le s^2$ and $c\sqrt\nu/a\lesssim s^2$,
\[
 \|D_h\zeta_s\|_2\lesssim s^{-3/2},\qquad
 \|D_h\mathcal A^*\zeta_s\|_2\lesssim\sqrt s .
\]
Test the transformed equation divided by $a$ against $\zeta_s$.
The difference between $u(0)$ and its local average is bounded by
$C\sqrt s\|u'\|_2$. Thus
\[
 \frac{|u(0)|}{\sqrt s}
 \lesssim\|D_hu\|_2+\|\widehat{Wq_j^f}\|_{H^{-1}_h}
 +\frac{\|F_j\|_{H^{-1}_h}}{as^2}.
\]
Since $C_j(0)$ in the $y$ variable vanishes, $u(0)$ is the desired
trace. Use $\sqrt a/(as^2)\le\nu^{-1/2}$ and sum to get
$\mathcal Z\lesssim J_0$. Together with \eqref{eq:partialN}, this
proves the first bound of \eqref{eq:aux-goal} by choosing $K$ large
and then $\eta_0$ small.

These identities hold in distributions on the line. Appendices~M.1--M.2
and the unperturbed estimates give $W\phi\in L^2_tH^3$ and
$W\partial_t\phi\in L^2_t H^1_0$. For fixed $a,\nu$, multiplication
by $\chi_j$ and the phase preserves these properties. The $C_j$ below
have them as well. This permits the application of Appendix~A for a.e.\
$(\tau,k_3)$ without prescribing initial values for the corrections.

\subsection{Recovery of the full normal velocity energy}\label{sec:Xrecover}
Put $L_*=\mathcal O+H+H_1$ and define the size of the source relative
to $L_0$ by
\[
 \mathcal O^r=\nu^{-1/2}
 \|f+2\partial_y(B_zA)-B\partial_xq\|_{L^2_WH^{-1}_a}.
\]
By \eqref{eq:costC} and the first bound in \eqref{eq:aux-goal},
\[
 \mathcal O^r\lesssim \mathcal O+\eta_0 a V+\nu^{-1/2}b\|A\|
 \lesssim D_a L_*,\quad V\lesssim a^{-1/2}L_*,\quad Q\lesssim P_q L_* .
\]
For a mode $k=(k_1,k_3)$ write $V_k(t),Q_k(t)$ for the spatial
$L^2_y$ norms of $WD_h\phi_k,Wq_k$. A further subscript indicates
the time norm. For $h\le4\kappa$, multiply the $-\phi$ energy
inequality of Appendix~P.1 by $h$, retaining the forcing product
until after integration. Cauchy--Schwarz gives
\begin{align*}
 \sum_{k_3:\,h\le4\kappa} h(V_{k,\infty}^2+\nu Q_{k,2}^2)
 &\lesssim (a+\sqrt\nu\kappa)V^2+
          \sqrt\nu\,\kappa\,\mathcal O^r V
 \lesssim L_*^2 .
\end{align*}
Indeed $\sqrt\nu\,\kappa\lesssim1$ and
$\sqrt\nu\,\kappa D_a/\sqrt a=\sqrt\nu\,\kappa+a^{-1}$.
The estimate still holds with the extra weight $1+\sqrt\nu h$.
The time integral of $a(1+\sqrt\nu h)V_k^2$ on these modes sums to
at most $CM_a^2$.

For $h>4\kappa$ the same unperturbed equation gives
\[
 \sum_{k_3:\,h>4\kappa}
 \big[h^2(V_{k,\infty}^2+\nu Q_{k,2}^2)
      +Q_{k,\infty}^2+\nu\|WD_hq_k\|_{L^2_{t,y}}^2\big]
 \lesssim(\mathcal O^r)^2
\]
by Appendices~P.1 and M.4, using zero initial data.
Here $D_a^2\lesssim\kappa$ since $a\le9\nu^{-1/2}$.
Multiplication of the first pair by $h^{-1}+\sqrt\nu$ yields the
corresponding $X_a$ terms. For the time integrals use $V_k\le Q_k/h$
and
\[
 \sup_{h>4\kappa}\frac{a(1+\sqrt\nu h)}{\nu h^4}
 \lesssim\kappa^{-1}.
\]

To obtain the terms with factor $\nu^{7/24}$, apply the $q$ energy
of Appendix~M.4 with actual shift $c\sqrt\nu$. Its source square
costs $O(D_a^2 L_*^2)$ with $D_a^2\lesssim\kappa\lesssim\nu^{-1/2}$.
Using $h^2\le4\kappa h$ for the lower modes and the preceding
$h^2$ estimate for the others gives
\[
 \sum_{k_3}(\sqrt\nu+\nu h^2)Q_{k,2}^2
 \lesssim(\sqrt\nu P_q^2+\kappa+D_a^2)L_*^2
 \lesssim\nu^{-7/12}L_*^2.
\]
For the last term, use $h\ge a$ and H\"older's inequality to find
\begin{align*}
 \nu^{-1/3}a^{4/3}\sum_{k_3} h^{-2/3}V_{k,2}^{4/3}Q_{k,2}^{2/3}
 &\lesssim\nu^{-1/3}a^{2/3}V^{4/3}Q^{2/3}\\
 &\lesssim\nu^{-1/3}P_q^{2/3}L_*^2
 \lesssim\nu^{-5/9} L_*^2 .
\end{align*}
Since $5/9<7/12$, this proves the second estimate in
\eqref{eq:aux-goal}. The crucial bound for $Q$ came from the corrected
field in \eqref{eq:partialN}.

For $a>9\nu^{-1/2}$ we have $h>4\kappa$ for all modes. In this case
$aV\le Q\lesssim\mathcal O^r/(\sqrt\nu a)$, and
\[
 \mathcal O^r\le\mathcal O+C\nu^{-1/2}b\|A\|+C\eta_0 Q.
\]
The last term is absorbed for small $\eta_0$.
The high frequency estimate alone gives $M_a+X_a\lesssim\mathcal O^r$,
since $M_a\le2aV$ and $a(1+\sqrt\nu h)/(\nu h^4)$ is bounded
for $h\ge a>9\nu^{-1/2}$. By \eqref{eq:roughA},
$\|A\|\lesssim V$ in this range, so its contribution is absorbed as
well. For $\nu^{-1/5}<a\le9\nu^{-1/2}$, \eqref{eq:roughA} gives
$\|A\|\lesssim\sqrt a V$. Set $C_j=0$ and use
$\|A\|_{L^2_W H^{-1}_a}\le a^{-1}\|A\|$ in \eqref{eq:costC}.
We can take $H+H_1\lesssim\eta_0\mathcal N$ and absorb in
\eqref{eq:aux-goal}. This proves Proposition~\ref{prop:couple}
except for the coupled case with $1\le a\le\nu^{-1/5}$.

\section{Cancellation at low streamwise frequencies}\label{sec:low}

Throughout this section $1\le a\le\nu^{-1/5}$. Estimate \eqref{eq:roughA}
allows $H_1=C\eta_0 M_a$ in \eqref{eq:costC}. We now construct $C_j$
such that $H\le C\eta_0\mathcal N$. We use only the extension of
the original system from Section~\ref{sec:extend}.

\subsection{Negative temporal regularity and the spanwise partition}
The time transform after weighting by $W$ sends $\partial_t$ to
$i\tau-c\sqrt\nu$. Recall $\epsilon=\nu/a$ and set
\[
 \begin{gathered}
 r_0=\epsilon^{1/4},\quad \mu=1+\tau/(\sigma a),\quad
 s=\sqrt{|\mu|}+r_0,\quad d=(\epsilon/s)^{1/3},\\
 \lambda_0=\sqrt{\nu a},\qquad
 \Theta=(r_0/s)^{2/3}=\sqrt{d/s}.
 \end{gathered}
\]
With the partition and phases from \eqref{eq:partition}, define
\begin{align*}
 \|u\|_{\Theta,\mathrm{loc}}^2&=\sum_j\|\Theta\,\widehat{Wu_j}\|_2^2,\\
 \mathfrak V(u)&=\|Du\|+
 \left(\sum_j\int_{\mathbb R}s^{-1}
 \|\widehat{Wu_j}(\tau,0,\cdot)\|_{L^2_z}^2\,\frac{d\tau}{2\pi}\right)^{1/2}.
\end{align*}
The Fourier measure here and below is the Plancherel measure.
In particular $\mathfrak V=\mathfrak V(\phi)=V+\mathcal Z/\sqrt a$
and $\sqrt a\,\mathfrak V\le\mathcal N$.
The multipliers $\Theta$ and $s^{-1/2}$ are equivalent, respectively,
to $\langle(\tau+\sigma a)/\lambda_0\rangle^{-1/3}$ and
$r_0^{-1/2}\langle(\tau+\sigma a)/\lambda_0\rangle^{-1/4}$,
where $\langle x\rangle=(1+x^2)^{1/2}$.

\paragraph{Multiplication in time.}
Suppose an operator-valued function $P(t)$ on a Hilbert space satisfies
\[
 \|P\|_\infty\le C_P,\qquad
 \|P(t+u)-P(t)\|\le C_P\min(2,\sqrt{\lambda_0|u|}).
\]
It acts on both weighted Fourier norms with bound $CC_P$. By duality
it suffices to consider $P^*$ in the positive orders
$\theta=1/4,1/3$. Remove the carrier by modulation, rescale time by
$\lambda_0$ and use the $L^2$ norm squared plus
\[
 \int_{\mathbb R^2}
 \frac{\|f(t+u)-f(t)\|^2}{|u|^{1+2\theta}}\,dt\,du.
\]
The coefficient increment costs at most a constant times
$C_P^2\int_{\mathbb R}\min(4,|u|)|u|^{-1-2\theta}\,du<\infty$.

The spatial bound on $B$ and the bound on $B_t$ imply, by interpolation
in one spatial direction, that $B_y,B_z$ have increments bounded by
$Cb\min(1,\sqrt{\nu|u|})$. We can thus take $C_P=Cb$ for these
coefficients and for $(B(t,y,z)-B(t,0,z))/y$. The center difference
$B(t,0,z)-B_j(t)$, cut off on a fixed enlargement of the patch, admits
$C_P=Cb\ell$. Indeed its increment is at most
$Cb\min(\ell,\nu|u|)$, and $\nu/\ell\lesssim\lambda_0$.
These statements include the one-patch convention.

\paragraph{Interaction of different patches.}
The periodic Green function of $\Lambda^2$ differentiated once gives
a convolution kernel for $\mathcal R$ bounded by
$Ca\exp(-a\,\mathrm{dist}(z,0))$. If $n$ is the circular grid distance
between $j,l$, then
\[
 |\theta_j'-\theta_l'|\lesssim ab\ell(1+n)
 \lesssim \eta_0 K\lambda_0(1+n).
\]
Take $\eta_0 K\le1$ and write
\[
 \chi_j e^{i\theta_j}\mathcal Ru
 =\chi_j\mathcal R\sum_l\big[\chi_l e^{i(\theta_j-\theta_l)}u_l\big].
\]
The time multiplier bound for the relative phase and Schur's estimate
on the kernel give a bound $C(1+n)\exp[-c_2 a\ell(n-C)_+]$ for each
pair on either temporal norm. The lattice sum is uniformly bounded
since $a\ell\ge1$. Apply this also at $y=0$, and use commutation of
$D$ and $\mathcal R$ in the unlocalized energy. Thus
\begin{equation}\label{eq:patchR}
 \|\mathcal R(B_z A)\|_{\Theta,\mathrm{loc}}
 \lesssim b\|A\|_{\Theta,\mathrm{loc}},\qquad
 \mathfrak V(\mathcal R\phi)\lesssim\mathfrak V .
\end{equation}

\subsection{An outer component of the scalar resolvent}\label{sec:outer}
Fix $\tau,k_3$ and take
$\mathcal A=-\epsilon\Delta_h+i\sigma(\mu-y^2)-c\sqrt\nu/a$
with Dirichlet boundary conditions. For $\psi\in H^1_0(-1,1)$ let
\[
 S=\mathcal A^{-1}(y\psi),\qquad V_h=\|D_h\psi\|_2,\qquad
 X_s=V_h+|\psi(0)|/\sqrt s.
\]
Choose a smooth cutoff $\chi$ equal to zero for $|x|\le1/4$ and one
for $|x|\ge1/2$. For $|\mu|\le2$ define
\[
 v=\chi(y/s)S/y,\qquad S^i=(1-\chi(y/s))S .
\]
Then $v$ vanishes near the center and on both walls.

\begin{lemma}\label{lem:outer}
For $|\mu|\le2$ one has
\begin{align}
 \|S\|_2+d\|D_h S\|_2
 &\lesssim \min\{(hd)^{-1/2}V_h,\Theta^{-1}X_s\},
 \label{eq:Sfirst}\\
 \sqrt h\,\Theta\|yS\|_2&\lesssim X_s,\qquad
 \|S\|_{H^{-1}_h}\lesssim h^{-1}V_h,\label{eq:Sneg}\\
 \|S^i\|_2+\sqrt\epsilon\|D_h v\|_2+
 \sqrt\epsilon\,d\|\Delta_h v\|_2+\|D_h\mathcal A v\|_2
 &\lesssim X_s .\label{eq:Slast}
\end{align}
For $|\mu|>2$ set $v=0$, $S^i=S$. Then
$\|S\|_2\lesssim h^{-1}V_h/|\mu|$ and
$\sqrt\epsilon\|D_hS\|_2\lesssim h^{-1}V_h$.
\end{lemma}

\begin{proof}
For the first estimate use the approximation
$S_0^{\rm app}=y\psi/L_s$, $L_s=\epsilon h^2+sd+i\sigma(\mu-y^2)$.
As in Section~\ref{sec:scalar0}, \eqref{eq:scalar-layer} implies
\[
 \|S-S_0^{\rm app}\|_2+d\|D_h(S-S_0^{\rm app})\|_2
 \lesssim\|S_0^{\rm app}\|_2+d\|\partial_y S_0^{\rm app}\|_2 .
\]
For $hd\le1$, the bounds $C/(d+\xi)$ and $C/(d+\xi)^2$ for
$y/L_s$ and its derivative, together with
$\|\psi\|_\infty\lesssim h^{-1/2}V_h$, give the first alternative of
\eqref{eq:Sfirst}. For the second, on $|y|\le2s$ we have
$|\psi(y)|\lesssim\sqrt s\, X_s$. This gives a bound
$C\sqrt{s/d}\,X_s$. On $|y|>2s$, the multipliers $y/L_s$ and
$d\partial_y(y/L_s)$ are bounded by $C/|y|$. Integrate the constant
part $|\psi(0)|/|y|$ directly and apply Hardy's inequality on both
sides of zero to $(\psi(y)-\psi(0))/y$. When a derivative hits $\psi$,
use $d|y/L_s|\lesssim1$.

If $hd\ge1$, use $|y|\le s+\sqrt{|\mu-y^2|}$ and
$\epsilon=sd^3$ to obtain
\[
 |y/L_s|\lesssim s/(\epsilon h^2)+(\epsilon h^2)^{-1/2}
 \lesssim 1/[d(hd)],\qquad |\partial_y(y/L_s)|\lesssim d^{-2}.
\]
As $\|\psi\|_2\le V_h/h$,
$(1+dh)\|S_0^{\rm app}\|_2+d\|\partial_y S_0^{\rm app}\|_2
\lesssim(hd)^{-1}V_h$. This implies both alternatives.

The negative norm in \eqref{eq:Sneg} follows from the two-pole
pairing in Appendix~D.3. The imaginary part gives
\[
 \|yS\|_2^2\le s^2\|S\|_2^2+h^{-1}V_h\|S\|_2.
\]
For the first term use $\Theta s/\sqrt{hd}=\sqrt{s/h}$, and for the
second use $\Theta\|S\|_2\lesssim X_s$.

For \eqref{eq:Slast}, if $s\le4r_0$ then $\Theta^{-1}\lesssim1$.
Otherwise $\mu-y^2$ has fixed sign and modulus at least $c_3s^2$
on the support of $S^i$. Apply the imaginary part to the equation
for $S^i$. The source there has norm at most $Cs^2 X_s$ and cutoff
derivatives cost $O(s^{-1})$ per derivative. Thus
\[
 \|S^i\|_2\lesssim s^{-2}\big[
 s^2 X_s+\epsilon(s^{-2}+(sd)^{-1})\Theta^{-1}X_s\big]
 \lesssim X_s.
\]

On a dyadic annulus $|y|\asymp R$ with $R\gtrsim s$, take a smooth
cutoff $\eta_R$ equal to one there, supported in a slightly larger
annulus, with derivatives of order $l$ bounded by $C_l R^{-l}$.
It may equal one at a wall. Write $H_s=\Theta^{-1}X_s$.
Since $|\psi|\lesssim\sqrt R X_s$ on the enlarged annulus,
$\|D_h(\eta_R y\psi)\|_2\lesssim R X_s$.
Test the equation for $\eta_R S$ against $-\Delta_h(\eta_R S)$.
Both $\eta_R S$ and $\eta_R y\psi$ vanish at the walls.
The transport commutator contains $-2y$, and the shift is bounded
by $C\sqrt\epsilon$. The cutoff error
$\epsilon(2\eta_R'S'+\eta_R'' S)$ has norm at most
$C\epsilon H_s/(Rd)$, so Young's inequality gives
\begin{align*}
 \epsilon\|\Delta_h(\eta_R S)\|_2^2
 &\lesssim R X_s H_s/d+R H_s^2/d+\sqrt\epsilon\,H_s^2/d^2
              +\epsilon H_s^2/(R^2d^2)\\
 &\lesssim R H_s^2/d .
\end{align*}
Here $\sqrt\epsilon/(Rd)=\sqrt{sd}/R\lesssim1$ and
$\epsilon/(R^3d)=sd^2/R^3\lesssim1$. The Dirichlet elliptic identity
and $H_s=\sqrt{s/d}X_s$ imply
\[
 \epsilon\|D_h^2 S\|_{L^2(|y|\asymp R)}
 \lesssim s\sqrt{dR}\, X_s .
\]

Set $\alpha=\chi(y/s)/y$, so $|\alpha^{(l)}|\lesssim_l R^{-1-l}$
there. We have
\[
 \mathcal A v=\chi(y/s)\psi-\epsilon(\alpha''S+2\alpha'S').
\]
The $D_h$ norm of the first term is bounded using
$\|\psi\|_{L^2(|y|\le s)}\lesssim sX_s$. In the differentiated
remainder the second derivatives of $S$ contribute at most
$Cs\sqrt d R^{-3/2}X_s$ per annulus. Lower derivatives cost at most
$C\epsilon(R^{-4}+R^{-3}d^{-1})H_s$.
Geometric summation from $R\gtrsim s$ gives $O(X_s)$, since $d\le s$.
The same estimates with one or two derivatives on $\alpha S$ give
\[
 \|D_hv\|_2\lesssim H_s/(sd),\qquad
 \|\Delta_h v\|_2\lesssim \sqrt{sd}\,X_s/\epsilon.
\]
Using $\epsilon=sd^3$ proves \eqref{eq:Slast}. For $|\mu|>2$ the
imaginary part has fixed sign with modulus comparable to $|\mu|$,
and the last assertion follows from the imaginary and real parts.
\end{proof}

\subsection{Comparison with the coupled response}
Let $\psi_j=e^{i\theta_j}\chi_j\mathcal R\phi$. In each weighted
Fourier coefficient in $t,z$ use Lemma~\ref{lem:outer} with input
$\widehat{W\psi_j}$ and define $\widehat{WA_j^*}=2i\sigma S$.
A factor $\Theta$ in a norm below always acts on the weighted transform.
Put $P=\nu^{-1/6}a^{-1/3}$, distinct from $P_q$.
By \eqref{eq:patchR}, the lemma and Plancherel,
\begin{equation}\label{eq:starbound}
 \begin{aligned}
 \|A_j^*\|_\Sigma&\lesssim P V,&
 \sqrt\nu\|DA_j^*\|_\Sigma&\lesssim V,\\
 \|A_j^*\|_{L^2_WH^{-1}_a,\Sigma}&\lesssim a^{-1}V,&
 \|\Theta A_j^*\|_\Sigma+\sqrt a\|\Theta y A_j^*\|_\Sigma
 &\lesssim\mathfrak V .
 \end{aligned}
\end{equation}
Indeed $\|D\psi_j\|_\Sigma\lesssim V$ follows from $a\ell\ge1$.
For $|\mu|\le2$, use $d\gtrsim\epsilon^{1/3}$ and $h\ge a$ in
$(hd)^{-1/2}$, and
$\sqrt\nu/(\sqrt h d^{3/2})=\sqrt{as/h}\lesssim1$ for its derivative.
For the other frequencies use the final assertion of the lemma.

In the present range $m^2=(\nu a)^{-1/2}$. The whole-line inverse
$S_0$ of Section~\ref{sec:scalar0} satisfies
\begin{equation}\label{eq:time-inverse}
 \|S_0 f\|\lesssim m^2\|\Theta f\|,\quad
 \|S_0(yf)\|\lesssim(\kappa/a)\|f\|,\quad
 \sqrt\nu\|DS_0 f\|\lesssim m\|f\|.
\end{equation}
For the first estimate use $(asd)^{-1}=m^2\Theta$ in
\eqref{eq:scalar-layer} and $(a|\mu|)^{-1}\lesssim m^2\Theta$
for $|\mu|>2$. The others follow from \eqref{eq:y-coarse} and
\eqref{eq:scalar-basic}.

Let $D_j=A_j-A_j^*$, $G=\|D_j\|_\Sigma$ and $J=\sqrt\nu\|DA\|$.
From \eqref{eq:coupled},
\[
 L_0 D_j=-\nu e^{i\theta_j}E_j A+
 i\sigma a(B_j-B)(A_j^*+D_j)-2e^{i\theta_j}\chi_j\mathcal R(B_z A).
\]
Before splitting $A_j=A_j^*+D_j$, multiply $B_j-B$ by a cutoff on a
slightly wider patch equal to one on $\operatorname{supp}\chi_j$.
This is essential since $A_j^*$ need not be supported on the patch.
Decompose the resulting difference into the center difference and
$y$ times the normal difference quotient. For both terms involving
$A_j^*$ use the first estimate in \eqref{eq:time-inverse} with the
temporal multiplier bounds. The total cost is at most
\[
 C m^2 a b(\ell+a^{-1/2})\mathfrak V
 \lesssim \eta_0(K+1)\mathfrak V .
\]
For $D_j$ use the ordinary bound for the center difference and
the second estimate in \eqref{eq:time-inverse} for the $y$ factor.
The cost is $O((\eta_0 K+b\kappa)G)$.
In the single patch case $m^2ab\le\eta_0\sqrt a\le\eta_0 K$.
The term containing $\mathcal R$ contributes at most
$Cm^2b(\mathfrak V+G)$ by \eqref{eq:patchR} and \eqref{eq:starbound}.
When the cutoff derivatives are present, their cost is bounded by
\[
 C\nu m^2(\ell^{-1}\|DA\|+\ell^{-2}\|A\|)
 \lesssim K^{-1}J+\sqrt{\nu a}\,K^{-2}(P V+G).
\]
By \eqref{eq:roughA}, $J\lesssim V$ and $\|A\|\lesssim P V$
independently. Since $b\kappa\le\eta_0\nu^{1/6}a^{1/3}\le\eta_0$
and $\sqrt{\nu a}\,P=\nu^{1/3}a^{1/6}\le1$, we may absorb the
terms with $G$ for $K$ large and then $\eta_0$ small. We obtain
\begin{equation}\label{eq:D-bounds}
 G+J+\|A\|_{\Theta,\mathrm{loc}}+
 a\|A\|_{L^2_W H^{-1}_a}\lesssim\mathfrak V,\qquad
 \|A\|\lesssim P V+\mathfrak V .
\end{equation}
For the negative spatial norm, reconstruct by
$A=\sum_j\chi_j e^{-i\theta_j}(A_j^*+D_j)$ and dualize the square
sum estimate for localization of $H^1_0$ tests with the $D$ norm.
Use $\|D_j\|_{L^2_WH^{-1}_a,\Sigma}\le a^{-1}G$.
The argument avoids a negative time norm of multiplication by $B_{zz}$.

\subsection{A clamped correction to the outer response}
Extend $B$ oddly across each wall in $y$ and periodically in $z$.
The extension is bounded in $W^{2,\infty}$ since $B$ has zero trace.
Convolve in $y,z$ at scale $r_0$ with a smooth compactly supported
kernel of unit mass, even in the normal variable. Call the result
$B^d$. Then $B_z^d$ vanishes at the walls and
\begin{equation}\label{eq:smoothB}
 \begin{aligned}
 \|B_z-B_z^d\|_\infty&\lesssim br_0,&
 \|\nabla^l B_z^d\|_\infty&\lesssim_l b r_0^{-\max(0,l-1)},\\
 \|\partial_t\nabla^l B_z^d\|_\infty&\lesssim_l\nu b r_0^{-1-l}
 \qquad (l\ge0).
 \end{aligned}
\end{equation}
Let $v_j,S^i_j$ be the inverse transforms of $v,S^i$ in
Lemma~\ref{lem:outer} for $\widehat{W\psi_j}$, with the weight
removed. Define
\begin{equation}\label{eq:defineC}
 C_j=-a^{-1}B_z^d v_j.
\end{equation}
The multiplication by the time-dependent coefficient takes place
after Fourier inversion. Each $v_j$ vanishes on $|y|\le r_0/4$
and at the walls. Consequently $C_j$ vanishes near the center and
satisfies both clamped conditions.

In the weak sense on the time line,
\begin{equation}\label{eq:prodC}
 -a L_0 C_j=B_z^d L_0 v_j+
   (\partial_t-\nu\Delta_{yz})B_z^d\,v_j
   -2\nu\nabla_{yz}B_z^d\cdot\nabla_{yz}v_j .
\end{equation}
The coefficient of the second term and its first spatial derivative
are bounded by $C\nu b/r_0$ and $C\nu b/r_0^2$, respectively. When
two derivatives fall on $v_j$ in the differentiated last term, their
coefficient is $O(\nu b)$. The lemma and $d\gtrsim\epsilon^{1/3}$
on the frequency support give
\[
 \|Dv_j\|_\Sigma\lesssim\epsilon^{-1/2}\mathfrak V,\quad
 \|D^2v_j\|_\Sigma\lesssim\epsilon^{-5/6}\mathfrak V,\quad
 \|DL_0v_j\|_\Sigma\lesssim a\mathfrak V .
\]
The final estimate uses the symbol $a\mathcal A$ of the weighted
$L_0$. In particular $\|L_0v_j\|_\Sigma\lesssim\mathfrak V$.
Applying \eqref{eq:smoothB} to \eqref{eq:defineC} and \eqref{eq:prodC}
yields
\begin{align*}
 a\|DC_j\|_\Sigma&\lesssim\eta_0\sqrt a\,\mathfrak V,\\
 \|DL_0 C_j\|_\Sigma&\lesssim b\mathfrak V+
 \epsilon b\big[\|D^2v_j\|_\Sigma+
 r_0^{-1}\|Dv_j\|_\Sigma+r_0^{-2}\|v_j\|_\Sigma\big]
 \lesssim b\mathfrak V,\\
 \|\Delta C_j\|_\Sigma&\lesssim (b/a)\epsilon^{-5/6}\mathfrak V,\\
 \sqrt\nu\|(\Delta C_j)|_\partial\|_\Sigma
 &\lesssim\sqrt\nu(b/a)\epsilon^{-2/3}\mathfrak V .
\end{align*}
For the wall trace, $|\mu|\le2$ on the transformed support of $v_j$,
so $p,p'$ are uniformly bounded and
\[
 \epsilon\|D_h\Delta_hv\|_2\le
 \|D_h\mathcal A v\|_2+C\|D_hv\|_2.
\]
Thus for fixed parameters $\Delta v_j$ has a trace by $L^2_WH^1$
regularity. The bounded temporal frequency support also gives
$W\partial_t v_j\in L^2_tH^1_0$, and \eqref{eq:smoothB} gives
the same regularity for $W\partial_t C_j$.
Since both factors in \eqref{eq:defineC} vanish on the walls, the
only surviving term in the Laplacian there is
$-2 B_{zy}^d\partial_yv_j/a$. The trace of $\partial_yv_j$ is
bounded by the geometric mean of the first and second derivative
bounds, giving $\epsilon^{-2/3}$.

Finally,
\[
 (L_0\Delta+2\partial_x)C=\Delta L_0 C+4\partial_x\partial_y(y C),
 \qquad A_j^*=2i\sigma(S^i_j+yv_j).
\]
Inserting \eqref{eq:defineC} cancels the term $4i\sigma B_z^d yv_j$
inside the normal derivative. This gives the exact identity
\begin{equation}\label{eq:cancel}
 \mathcal R_j=\Delta L_0 C_j+2\partial_y\big[
 B_z D_j+(B_z-B_z^d)A_j^*+2i\sigma B_z^d S^i_j\big].
\end{equation}
Move one derivative from $\Delta L_0 C_j$ onto the zero-trace test
function. Using \eqref{eq:D-bounds} and $r_0 P=\nu^{1/12}a^{-7/12}\le1$,
we obtain
\[
 \nu^{-1/2}\|\mathcal R_j\|_{L^2_W H^{-1}_a,\Sigma}
 \lesssim\nu^{-1/2} b(\mathfrak V+G+r_0 P V)
 \lesssim\eta_0\mathfrak V .
\]
The remaining coefficients in \eqref{eq:costC} satisfy
\begin{align*}
 (b/a)\epsilon^{-5/6}
 &\le\eta_0\nu^{-1/3}a^{-1/6}\le\eta_0\sqrt a\,P_q,\\
 \sqrt\nu (b/a)\epsilon^{-2/3}&\le\eta_0\nu^{1/3}a^{-1/3},\\
 \nu^{-1/2}b\sqrt a\|A\|_{L^2_W H^{-1}_a}
 &\lesssim\eta_0 a^{-1/2}\mathfrak V .
\end{align*}
We can therefore take $H\lesssim\eta_0\sqrt a\,\mathfrak V
\le\eta_0\mathcal N$ up to a fixed constant. With
$H_1=C\eta_0 M_a$, the first estimate of \eqref{eq:aux-goal} absorbs
the error for small $\eta_0$ after $K$ has been fixed. The second
then proves
\[
 X_a(\phi)\le C\nu^{-1/2}\|f\|_{L^2_W H^{-1}_a}
\]
for every streamwise frequency, completing the proof of
Proposition~\ref{prop:couple}. The cancellation uses no bound on
$\partial_t B_{zz}$ and no center trace estimate for an arbitrary
positive-regularity forcing at a single temporal frequency.
% ---- example.tex ----

\subsection{A limitation of separate estimates}\label{sec:example}
The following example isolates the role of the coupling in
\eqref{eq:coupled}. We prescribe $\phi$ and the cross-stream mean
independently. We impose the second equation of \eqref{eq:coupled}
and the heat equation for $B$ exactly.

\begin{proposition}\label{prop:loss}
At $k_1=1$, for every sufficiently small fixed $\gamma>0$ and all
sufficiently small $\nu$, there are smooth inputs on a finite interval
with $b\le C\gamma\sqrt\nu$, $M\le C\gamma\nu^{3/2}$ and
$X_1(\phi)+\mathcal N(\phi)\le C$ for which the zero-data response
$A$ satisfies
\[
 \nu^{-1/2}\|\partial_y(B_z A)\|_{L_W^2H^{-1}_1}
 \ge c_1\gamma\nu^{-1/6}.
\]
Here $b$ may be taken as in \eqref{eq:b}, and $c_1,C$ are independent
of $\nu,\gamma$. The prescribed fields need not solve the cross-stream
momentum equation or the first equation of \eqref{eq:coupled} with
controlled forcing.
\end{proposition}
\begin{proof}
Put $d=\nu^{1/3}$, $L=d^{-1}$, $t_0=2/\nu$ and $I=(t_0,t_0+L)$.
Take real $\chi\in C_c^\infty(0,1)$ with $\|\chi\|_2=1$ and real
$g,\phi_0\in C_c^\infty(1/4,3/4)$ equal to one near $1/2$.
Take $\rho\in C_c^\infty(1,4)$ real and equal to one on $[2,3]$.
Suppress the factor $e^{ix}$ on the nonzero mode and set
\[
 \begin{aligned}
 u(t)&=L^{-1/2}\chi((t-t_0)/L)e^{-3it/4},\\
 W\phi&=u(t)\phi_0(y)e^{iz},\qquad
 B=\gamma\sqrt\nu\,\rho(\nu t)g(y)\sin z .
 \end{aligned}
\]
Use $[0,4/\nu]$. The clamped input has zero center trace.
Its weighted spatial derivatives of every fixed order have bounded
time $L^2$ norm and time supremum $O(\sqrt d)$. This bounds both
energies. Put $v_2=(\partial_t-\nu\Delta)B/(2y)$ on the support and
zero elsewhere. Take $v_3$ to be the mean-free periodic $z$ primitive
of $-\partial_yv_2$. This is a solenoidal no-slip roll of size
$O(\gamma\nu^{3/2})$ with the same bound for each fixed spatial
derivative. Its duration gives the asserted estimate of $M$.

Write $A^{(0)}$ for the response at $B=0$. Take a nonnegative
smooth bump $\zeta$ of mass one supported in $(-1,1)$ and set
$\zeta_d=d^{-1}\zeta((y-1/2)/d)$. Test the weighted scalar equation
by $u(t)\zeta_d(y)e^{iz}$. Since $\mathcal R=-1/2$ on this mode, the
modulus of the right pairing tends to $1/2$ for normalized periodic
measure. The adjoint applied to the test is supported in $I$ where
$g=1$ in space. The carrier cancels $U(1/2)$, so
\[
 \|(WL_0W^{-1})^*(u\zeta_d e^{iz})\|_2
 \lesssim L^{-1}d^{-1/2}+\nu d^{-5/2}
             +d^{1/2}+\sqrt\nu\,d^{-1/2}\lesssim d^{1/2}.
\]
Consequently $\|gWA^{(0)}\|_{L^2(I\times(-1,1)\times\mathbb T)}
\gtrsim d^{-1/2}$. The reverse upper bound on the entire interval
without $g$ follows from \eqref{eq:roughA}. By \eqref{eq:scalar-basic},
$\|A-A^{(0)}\|\lesssim\gamma\|A\|\lesssim\gamma d^{-1/2}$
after absorption.

On $I$ the zero spanwise coefficient of $B_z A^{(0)}$ is
$\gamma\sqrt\nu\,g A^{(0)}_1/2$, with subscript the spanwise index.
For $p$ supported in $(1/4,3/4)$,
$\|\partial_y p\|_{H^{-1}_1}\gtrsim\|p\|_2$ on this coefficient.
Indeed test with the function
$\eta(y)=\int_{-1}^y (p(s)-\tfrac12\int_{-1}^{1}p(r)\,dr)\,ds$
which vanishes at both ends.
The resulting pairing has modulus $\|p-\tfrac12\int p\|_2^2$,
comparable to $\|p\|_2^2$ by the support restriction. The test norm
is $O(\|p\|_2)$. Projecting onto this coefficient gives the claimed
lower bound up to an error $O(\gamma^2d^{-1/2})$ from $A-A^{(0)}$.
Fixing $\gamma$ sufficiently small completes the proof.
\end{proof}
The example rules out an estimate by $C\gamma(X_1+\mathcal N)$
using these separate input bounds. It gives no departure result
for solutions of \eqref{eq:ns}.
% ---- closure.tex ----
\section{The initial value and the global estimate}\label{sec:closure}
Resume the notation $M,r,b,b_0$ of Section~\ref{sec:rolls}. Suppose
\eqref{eq:bootstrap} holds. All coefficients in the following splitting
are taken from this one solution and held fixed. Use $W^2$ on the
homogeneous branch and $W$ on the forced branch. At $k_1=\sigma a$
the shift $\beta\sqrt{\nu a}$ in the appendices corresponds to
$\beta=2c/\sqrt a$ or $c/\sqrt a$, respectively.

\subsection{The initial wall trace}
Divergence and no slip give $\phi_i=\partial_y\phi_i=0$ at the walls.
The two harmonic moments of $q_i=\Delta\phi_i$ vanish by parts. Its
trace need not vanish. Indeed take $g=(1-y^2)^2$ and
$u_i=\lambda_i(-g'\sin x,g\cos x,0)$ with $\lambda_i>0$ arbitrarily
small. The wall values of $q_i$ are $8\lambda_i\cos x$, while
$\omega_i=0$. In particular the positive order zero-trace estimate
\eqref{eq:R2} cannot simply be applied to the initial source.

Let $L_0\Delta\phi^H+2\partial_x\phi^H=0$ with clamped conditions and
initial value $\phi_i$. Put $\phi^I=\phi-\phi^H$. With
$F_k=\|D_h q_{i,k}\|_{2,y}$ the data obey
\[
 \sum_{k_1\ne0,k_3} h^2 F_k^2+
 \sum_{k_1\ne0}\|D\omega_{i,k_1}\|_{2,yz}^2\lesssim\delta^2 .
\]
Proposition~\ref{prop:P-initial}, which uses the general $H^1$
resolvent input, gives
\[
X_{W^2}(\phi^H)+\|W^2 a\nabla\phi^H\|_{L^2_{t,x,y,z}}\le C\delta .
\]
Move one derivative off $\Delta\phi^H$ against a zero-trace test.
The factor $W^{-1}$ in $b_0$ applies both to $B$ and to $\nabla B$.
Thus only $aD\phi^H$ with doubled weight is required and
\[
\nu^{-1/2}\|B\partial_x\Delta\phi^H\|_{L_W^2H^{-1}}\lesssim
  \nu^{-1/2}b_0\delta\lesssim\eta\nu^{1/4}\delta .
\]

\subsection{Four Squire responses}
Use the same $\mathfrak L=L_B+T$ for the four terms in
$\omega=\omega^0+\omega^F+\omega^{yH}+\omega^{yI}$. The first
has initial value $\omega_i$ and zero source. The last three have
zero initial value and respective forces $-F$, $2y\partial_z\phi^H$,
$2y\partial_z\phi^I$. Since $\|A\|_{2\to2}\le1$ and $m\le\nu^{-1/4}$,
Proposition~\ref{prop:squire} and \eqref{eq:roughA} imply
\[
\begin{aligned}
 \|W^2 A(\omega^0)\|_{2,2}
       &\lesssim\nu^{-1/4}\delta,\\
 \|A(\omega^F)\|&\lesssim\nu^{-1/2}\|F\|,\\
 \|W^2 A(\omega^{yH})\|_{2,2}
       &\lesssim\nu^{-1/6}\delta .
 \end{aligned}
\]
In the third line we used $\|W^2D\phi^H\|_2\lesssim\delta$.
In $H^{-1}_a$ the outer normal derivative costs at most one as an
operator on $L^2$. Multiplying these three bounds by
$\nu^{-1/2}b_0,\nu^{-1/2}b,\nu^{-1/2}b_0$, respectively, gives costs
$C\eta\delta$, $C\eta^2 E$ and $C\eta\nu^{1/12}\delta$.
No doubled weight on $\phi^I$ is needed.
Set
\[
f_{\rm eff}=f_r+f_B-B\partial_x\Delta\phi^H+
 2\partial_y\Big(B_z A(\omega^0+\omega^F+\omega^{yH})\Big).
\]
With $A^I=A(\omega^{yI})$, \eqref{eq:Aeq} and Section~\ref{sec:mean}
give
\[
\begin{aligned}
 L_B\Delta\phi^I+2\partial_x\phi^I
       &=f_{\rm eff}+2\partial_y(B_z A^I),\\
 L_B A^I+2\mathcal R(B_z A^I)
       &=2y\partial_x\mathcal R\phi^I,\qquad
 A^I=A(\omega^{yI}),\\
 \nu^{-1/2}\|f_{\rm eff}\|_{L^2_WH^{-1}}
       &\lesssim\eta(E+\delta).
 \end{aligned}
\]
Both initial values are zero. To identify this pair in the solution
class of Proposition~\ref{prop:couple}, fix $k_1$ and the time window.
Lemma~\ref{lem:local} gives $\phi\in C H^2\cap L^2 H^3$,
$\phi_t\in L^2 H_0^1$. The homogeneous branch has the same properties
by Appendix~M.2, so $\partial_t\Delta\phi^I\in L^2 H^{-1}_a$.
The projected Squire response is a Dirichlet energy solution by
Section~\ref{sec:squire}. Uniqueness in the local construction of
Section~\ref{sec:extend} therefore identifies the pair on the given
window. Extending the linear problem does not use any extension of
the nonlinear solution.

Apply Proposition~\ref{prop:couple} at
each signed streamwise frequency and take the square sum. Using
\eqref{eq:EfromX}, $am\le\nu^{-1/2}$ and the initial data bound yields
\[
\begin{aligned}
 X&\lesssim\delta+\eta E,\\
 E&\lesssim\delta+X+\|amF\|+\nu^{-1/4}\|F\|
 \lesssim\delta+\eta E .
\end{aligned}
\]

\subsection{Uniformity of the constants and continuation}
Fix the positive shifts in Appendices~B--D and the unperturbed scalar
estimate. Choose $c>0$ so that $2c$ is admissible. Fix $K$ large enough
to absorb the terms with a pure $K^{-1}$ gain. Next choose $\eta_0$
so that the terms with coefficients $C\eta_0 K$ and $C\eta_0$ are
absorbed, including the extension constant in Section~\ref{sec:extend}.
Decrease $\nu_0$ to meet all the small viscosity restrictions and
$\nu_0\le\min(1,4c^2,K^{-4})$. Now choose $\eta$ to ensure
$C_B\eta\le\eta_0$ and $C\eta<1/2$ in the preceding inequalities.
None of these constants depends on the time window or the initial data.

Absorption gives $E\lesssim\delta$. In \eqref{eq:Mmean} the quadratic
mean term is at most $C\eta\sqrt\nu\,M$, and the oscillatory term is
bounded by $Cc_*\delta$. In \eqref{eq:r} the term linear in $r$ is
absorbed in the same way. For $c_*\le1$ we obtain
\[
M\lesssim\delta,\qquad
 r\lesssim\delta+\nu^{-2}\delta^2 .
\]
In particular
\[
\frac{E+M}{\nu^{3/2}}\le C(c_*+c_*^2),\qquad
 \frac{r}{\nu}\le C(c_*\sqrt\nu+c_*^2).
\]
Choose $c_*$ last to make both bounds strictly less than $\eta/2$
and to initiate \eqref{eq:bootstrap}. The energies on $[0,t]$ are
continuous by Section~\ref{sec:sums}, the heat equation and
Lemma~\ref{lem:local}. Hence the bounds persist on the whole maximal
interval. The $H^1$ norm of the velocity is bounded there for each
fixed $\nu$ by the reconstruction in Lemma~\ref{lem:quadratic} and
the mean estimates. In case of a finite endpoint, restart
Lemma~\ref{lem:local} at an $H^2$ time sufficiently close to it. Its
uniform positive lifespan crosses the endpoint, proving global existence.

For completeness, fix $\nu$. The bounds on $E,M,\mathcal H(B),r$ and
the estimate of $\sqrt h\,\Delta w$ in Lemma~\ref{lem:quadratic} give
$u\in L^\infty_t H^1\cap L^2_t H^2$ on the half-line. Hence the force
$g$ of Lemma~\ref{lem:local} and $z=u_t$ belong to $L^2_t L^2$.
The differentiated equation on each finite interval satisfies
\[
 \frac{d}{dt}\|z\|_2^2+\nu\|\nabla z\|_2^2
 \le C(1+\nu^{-3}\|\nabla u\|_2^4)\|z\|_2^2 .
\]
The right side is integrable on the half-line, whence
$z\in L^\infty_t H\cap L^2_t V$. The algebraic Stokes bound in
Lemma~\ref{lem:local} gives $u\in L^\infty_t H^2$. Now
$\|u\cdot\nabla u\|_{H^1}\lesssim\|u\|_{H^2}^2$ yields $g\in L^2_t H^1$.
The product estimate for $g_t$ and the steady estimate with force
$g-z$ give $g_t\in L^2_t L^2$ and $u\in L^2_t H^3$.
This last regularity argument requires no uniform estimate in $\nu$.

\subsection{Recovery of the four estimates}
Since $\mathcal H(B)\lesssim\nu^{-1}M$ and
$r\lesssim\delta+\nu^{-2}\delta^2\lesssim\nu^{-1}\delta$, the bound
for $S$ follows by two-dimensional embedding. The bound for $v$
follows from $M$ and divergence. These are \eqref{eq:streak}
and \eqref{eq:roll}. The $X,E_3$ terms and Lemma~\ref{lem:quadratic}
give the derivative estimates of \eqref{eq:wave}, including
$\nu^{7/24}|\Delta\phi|_\infty$ and
$\nu^{3/8}|\sqrt h\nabla w|_\infty$.
The horizontal velocity in $L^\infty$ costs at most $\nu^{-5/16}$.
For $\phi$ choose $0<\theta<1/2$ with $\theta\le4s$. Since $a\le h$,
\[
\left|a h^{1/2+\theta}\phi\right|_\infty
 \le\left|\sqrt h\,\nabla\phi\right|_\infty^{1-2\theta}
       \left|h\nabla\phi\right|_\infty^{2\theta}
 \lesssim \nu^{-\theta/2}\delta.
\]
Pair this bound with $|\sqrt h\,\partial_y\phi|_\infty$
in the one-dimensional interpolation of Lemma~\ref{lem:quadratic}.
The remaining squared weight $a^{-1}h^{-1-\theta}$ is summable,
since $\sum_{k_3}h^{-1-\theta}\lesssim_\theta a^{-\theta}$.
Thus $\|W\phi\|_{L^\infty_{t,x,y,z}}\lesssim_\theta\nu^{-\theta/4}\delta$.
This proves \eqref{eq:wave} without feeding any $s$-dependent constant
back into the proof.

Finally $\partial_xw_1=-\partial_y\phi-\partial_z w_3$ and $a\ge1$ imply
\[
|w|_\infty\lesssim|\nabla\phi|_\infty+|h w_3|_\infty\lesssim\nu^{-1/8}\delta,\qquad
 \|t e^{-c\sqrt{\nu} t}\|_{L^2_t(0,\infty)}\lesssim\nu^{-3/4}.
\]
It follows that $\nu^{7/8}\|tw_\parallel\|_{L^2_tL^2}\lesssim\delta$.
The two bounds for $\nabla\phi$ follow immediately from $X$.
Letting the interval increase to $\mathbb R_+$ gives
\eqref{eq:space} and completes the proof of Theorem~\ref{th:main}.
\hfill$\square$
\clearpage
\appendix
% ---- os.tex ----
% Source correspondence: blocks 383--393.
\section{The Orr--Sommerfeld resolvent for the fixed profile}\label{app:A}

Let $I=(-1,1)$ and $U(y)=1-y^2$. The physical parameters are
$k_1=\sigma a$, $\sigma\in\{-1,1\}$, $a\ge1$, and
$h=(a^2+k_3^2)^{1/2}$. For the resolvent we allow \emph{every real}
$h\ge1$. This extension will be used in the spectral argument of
Appendix~S. Write
\[
 D_h=(\partial_y,h),\qquad \Delta_h=\partial_y^2-h^2,
 \qquad \phi=\Delta_{h,D}^{-1}q ,
\]
where the inverse prescribes zero values at both ends. We omit the
subscript $h$ when it is fixed. Inner products are linear in the first
argument. We use $H^{-1}_h$ for the dual of $H_0^1(I)$ with test norm
$\|D_h g\|_2$. Thus $\|q\|_{H^{-1}_h}=\|D_h\phi\|_2$. Set
\[
 \begin{gathered}
 V=\|D_h\phi\|_2,\qquad Y=\|yD_h\phi\|_2,\qquad Q=\|q\|_2,\\
 J_q=\|D_h q\|_2,\qquad q_\partial^2=|q(-1)|^2+|q(1)|^2 .
 \end{gathered}
\]

\begin{proposition}[Clamped resolvent]\label{prop:osclamped}
There exist absolute constants $\epsilon_0,c_0,C>0$ such that for
$0<\epsilon\le\epsilon_0$, $0\le d\le c_0\sqrt\epsilon$,
$\lambda\in\mathbb R$, $h\ge1$ and $f\in H^{-1}_h$, the problem
\begin{equation}\label{eq:osclamped}
 \begin{gathered}
 [-\epsilon\Delta_h+i\sigma(U-\lambda)-d]q+2i\sigma\phi=f,
 \qquad q=\Delta_h\phi,\\
 \phi(\pm1)=\phi'(\pm1)=0
 \end{gathered}
\end{equation}
has a unique solution with $q\in H^1(I)$, $\phi\in H^3(I)$.
It obeys the estimates
\begin{align}
 \sqrt\epsilon(V+\sqrt h\,Y)+\epsilon^{3/4}Q+
 \epsilon q_\partial
 &\le C\|f\|_{H^{-1}_h},\tag{R1}\label{eq:R1}\\
 V+\sqrt h\,Y+\epsilon^{1/4}Q+\sqrt\epsilon q_\partial
 &\le C\|D_h f\|_2,\quad f\in H_0^1(I).\tag{R2}\label{eq:R2}
\end{align}
\end{proposition}

Appendix~B proves invertibility and the unweighted estimates, using
the Airy integral bound of Appendix~C. Appendix~D proves the weighted
estimates and completes both rows, using the large-$h$ trace calculation
of Appendix~M.4. The auxiliary Navier conditions used in the proof
disappear in the construction of the clamped inverse.

For the time-dependent problem we take $h\ge a\ge1$ and
$\epsilon=\nu/a$. The equation is
\begin{equation}\label{eq:ostime}
 \begin{gathered}
 (\partial_t-\nu\Delta_h+i\sigma aU)q+2i\sigma a\phi=f,
 \quad q=\Delta_h\phi,\quad \phi(\pm1)=\phi'(\pm1)=0,\\
 q(0)=q_i=\Delta_h\phi_i,\qquad \phi_i\in H_0^2(I).
 \end{gathered}
\end{equation}
The weight $\exp(\beta\sqrt{\nu a}\,t)$ with
$\beta=c/\sqrt a$ or $2c/\sqrt a$ gives $d=\beta\sqrt\epsilon$.
The two rows of Proposition~\ref{prop:osclamped} enter
Section~\ref{sec:couple} for zero initial data. Appendix~P.1 supplies
the accompanying energy bounds. For the homogeneous evolution from
the actual $H^4$ velocity, $q_i$ can have nonzero boundary values.
Here we use the separate $H^1$ estimate of Appendix~B.8 and the
time integration in Appendix~P.2.

% Source correspondence: blocks 394--406.
\section{An auxiliary Navier problem and the recovery of no slip}\label{app:B}

\subsection{The velocity bound for the auxiliary problem}\label{app:navier}

Set $\kappa=\epsilon^{-1/3}$, $\mu=1-\lambda$,
$p(y)=\mu-y^2$ and $J_\lambda=1+|\lambda|$. Consider
\begin{equation}\label{eq:navier}
 -\epsilon\Delta_h q+i\sigma(pq+2\phi)-dq=f,\qquad
 q=\Delta_h\phi,\qquad \phi(\pm1)=q(\pm1)=0 .
\end{equation}
At $d=0$ the variational equation for $q$ has real part
$\epsilon\|D_h q\|_2^2$ since $p+2\Delta_{h,D}^{-1}$ is self-adjoint
on $L^2$. Thus for fixed $\epsilon>0$ it has a unique solution
$q\in H_0^1$ for every $f\in H^{-1}_h$. The main assertion of
Appendices~B.1--B.3 is
\begin{equation}\label{eq:nav-V}
 V\le C\|D_h f\|_2,\qquad f\in H_0^1,\quad d=0,
\end{equation}
uniformly in $\epsilon,h,\mu$. The zero trace of $f$ allows a
direct integration by parts.

Suppose \eqref{eq:nav-V} fails. Normalize a sequence by $V=1$,
$\|D_h f\|_2=o(1)$. Testing by $q$ and using
$\langle f,q\rangle=-\langle D_h f,D_h\phi\rangle$ gives
\begin{equation}\label{eq:nav-contr}
 \sqrt\epsilon\|D_h q\|_2=o(1),\qquad
 \int_I p|q|^2=2+o(1),\qquad
 Q^2\le V\|D_h q\|_2=o(\epsilon^{-1/2}).
\end{equation}
Since $Q\ge hV$, we have $\epsilon\to0$. Also $\mu>0$ eventually and
$\mu/\sqrt\epsilon\to\infty$ by the second and third relations.

We need the sharp inequality
\begin{equation}\label{eq:nav-hardy}
 2\int_{-1}^1\frac{|b|^2}{1-Y^2}\,dY
 \le\int_{-1}^1|b'|^2\,dY,\qquad b\in H_0^1(-1,1).
\end{equation}
For smooth compactly supported functions the difference is
$\int (1-Y^2)^2|(b/(1-Y^2))'|^2$. On an endpoint interval of
length $\ell\le1$, the weighted integral on the left is bounded by
$C\ell\|b'\|_2^2$, since $|b(Y)|^2\le(1-|Y|)\|b'\|_2^2$.
This bound and interior compactness give a compact embedding into
the weighted $L^2$ space. By density and lower semicontinuity on
interior intervals, equality requires $b=\alpha(1-Y^2)$, which
indeed gives equality.

If $\mu\ge1$ along a subsequence, then $p\ge1-y^2$ and
\[
 1=|\langle q,\phi\rangle|
 \le(2+o(1))^{1/2}\left(\int_I\frac{|\phi|^2}{1-y^2}\,dy\right)^{1/2}
 \le (1+o(1))\|\phi'\|_2 .
\]
It follows that $h\|\phi\|_2\to0$. Weighted compactness then makes
the middle integral tend to zero, a contradiction.

% Source correspondence: blocks 407--419.
\subsection{Rescaling both critical points}

We are left with $0<\mu<1$. Set
\[
 r=\sqrt\mu,\qquad Y=y/r,\qquad L=1/r,\qquad H=hr,\qquad
 \tau=\epsilon/r^4\longrightarrow0,\qquad \delta=\tau^{1/3}.
\]
In this rescaling $Y$ denotes a coordinate. On $I_L=(-L,L)$ put
\[
 \begin{gathered}
 \Phi(Y)=r^{-1/2}\phi(rY),\qquad P(Y)=1-Y^2,\qquad
 W(Y)=r^{3/2}q(rY)=\Delta_H\Phi(Y),\\
 g(Y)=f(rY)/(i\sigma\sqrt r),\qquad v=\Phi-g/2 .
 \end{gathered}
\]
All of $\Phi,W,g$ vanish at the endpoints and
\begin{equation}\label{eq:nav-scale}
 \begin{gathered}
 PW+2v=-i\sigma\tau\Delta_H W,\qquad
 \|D_H\Phi\|_2=1,\qquad
 \|D_Hg\|_2=o(1),\qquad \sqrt\tau\|D_HW\|_2=o(1).
 \end{gathered}
\end{equation}

First $H\delta$ stays bounded. Otherwise take a subsequence with
$H\delta\to\infty$, so $H\to\infty$. Test
$-\tau\Delta_H W+i\sigma(PW+2\Phi)=i\sigma g$ by $-\Phi$.
The identity
\[
 \operatorname{Re}\langle PW,\Phi\rangle
 =-1+\|YD_H\Phi\|_2^2-\|\Phi\|_2^2
\]
shows that the imaginary part gives
$\|YD_H\Phi\|_2^2+\|\Phi\|_2^2\le1+o(1)/H^2$.
The real part gives
\[
 \tau H^2\le\tau\|W\|_2^2
 \le o(1)/H^2+2\|Y\Phi'\|_2\|\Phi\|_2\lesssim H^{-1},
\]
contradicting $\tau H^3\to\infty$.

\paragraph{Two local moments.}
Choose nonnegative smooth test functions $\zeta_1,\zeta_2$ of mass
one supported in $(-2,-1)$ and $(-4,-3)$ respectively. Set
$\zeta_{j,\delta}=\delta^{-1}\zeta_j((Y-1)/\delta)$. On the
intersection of $I_L$ with $|Y-1|\le C\delta$ we have
\[
 |v(Y)-v(1)|\lesssim_C\sqrt\delta,\qquad
 \delta|W(Y)-W(1)|\le C'\delta^{3/2}\|W'\|_2=o(1).
\]
Since $\|D_H\zeta_{j,\delta}\|_2\lesssim\delta^{-3/2}$,
the diffusion term in \eqref{eq:nav-scale} paired with either test
is $o(1)$. Hence for $j=1,2$,
\[
 2v(1)+\delta W(1)
 \left(-2\int t\zeta_j(t)\,dt-\delta\int t^2\zeta_j(t)\,dt\right)=o(1).
\]
The two coefficients have distinct limits. This implies
$v(1)=o(1)$ and $\delta W(1)=o(1)$. Reflection gives the same at
$-1$. Consequently $v,\delta W$ converge uniformly to zero on
each fixed multiple of the $\delta$-neighborhoods of the roots.
Both tests lie between the roots, so the argument covers $L-1<\delta$.

% Source correspondence: blocks 420--435.
\subsection{The equality case and a test across a critical point}

Let $\eta_\delta$ vanish at distances $\le\delta$ from either root
and equal one at distances $\ge 2\delta$. Choose smooth transitions
that are monotone in the distance and symmetric across each root.
Test \eqref{eq:nav-scale} by $\eta_\delta v/P$. We have $|v|\lesssim1$
near the roots and $|v(Y)|\lesssim 1+\sqrt{|Y|}$ elsewhere by the
derivative bound and the estimates at the roots. In particular
\[
 \|D_H(\eta_\delta v/P)\|_2
 \lesssim \delta^{-1}\|D_Hv\|_2+C\delta^{-3/2}
 \lesssim \delta^{-3/2}.
\]
Indeed the derivative of the reciprocal is of order distance to
the power $-2$ close to the roots, and its product with $v$ is
square integrable uniformly away from them. The cutoff derivative
has the same cost. The diffusion pairing is $o(1)$. The deleted
neighborhoods contribute $o(1)$ to $\int W\bar v$ by the local
moment bounds. Since $\langle W,v\rangle=-1+o(1)$ by integration
by parts, we obtain the signed identity
\begin{equation}\label{eq:nav-signed}
 1=2\int_{I_L}\frac{\eta_\delta|v|^2}{P}\,dY+o(1).
\end{equation}

Let $l$ be the affine interpolant through $v(\pm1)$ and set
$b=v-l$ on $(-1,1)$. We claim
\begin{equation}\label{eq:nav-inside}
 \int_{I_L}\frac{\eta_\delta |v|^2}{P}\,dY
 \le\int_{-1}^1\frac{|b|^2}{P}\,dY+o(1).
\end{equation}
Inside $(-1,1)$, the mixed term has absolute integral $o(1)$
because $|b|\lesssim(1-|Y|)^{1/2}$ and $\|l\|_{C^1}=o(1)$.
Within distance $1/4$ of an endpoint $e=\pm1$, we can replace
$|l|^2$ by $|v(e)|^2$ at cost $o(1)$. On the outside within the
same distance, expand $v=v(e)+(v-v(e))$ and discard the nonpositive
term $-\eta_\delta|v-v(e)|^2/|P|$. Again the mixed term is $o(1)$
in absolute integral. The singular parts of the constant terms
cancel over the common interval by the symmetry of the cutoff,
since $1/P=-e/(2(Y-e))+O(1)$ there. The contribution left over is
bounded by
\[
 C|v(e)|^2
 \big(1+|\log\max\{\delta,\min(L-1,1/4)\}|\big).
\]
This tends to zero even if $L-1\to0$, since the zero wall value gives
$|v(e)|^2\le C(L-1)$. Farther outside the integral is nonpositive.
This proves \eqref{eq:nav-inside}.

Combining \eqref{eq:nav-hardy}, \eqref{eq:nav-signed} and
\eqref{eq:nav-inside} gives
\[
 1\le2\int_{-1}^1|b|^2/P+o(1)
 \le\int_{-1}^1|b'|^2+o(1)\le1+o(1).
\]
The last inequality uses derivative orthogonality of $b$ and $l$.
Along a subsequence the weak $H_0^1$ limit of $b$ attains equality
by weighted compactness and lower semicontinuity. Thus $b\to\alpha P$
strongly in $H_0^1(-1,1)$ for some $\alpha\ne0$. The interior
derivative energy tends to one, the exterior derivative energy tends
to zero, and $H\|v\|_2\to0$. Hence $H\to0$ and $L=h/H\to\infty$.
The endpoint values and the exterior derivative estimate now give
$v\to\alpha(1-Y^2)_+$ in $H^1$ on every compact interval.

Choose $\zeta\in C_c^\infty(\mathbb R)$ supported away from $-1$
with $\zeta(1)\ne0$. Test \eqref{eq:nav-scale} by $\eta_\delta\zeta/P$.
Its $D_H$ norm is $O(\delta^{-3/2})$ and the deleted part of
$\int W\bar\zeta$ is $o(1)$. It follows that
\[
 \langle W,\zeta\rangle
 =-2\int_{I_L}\eta_\delta v\bar\zeta/P+o(1)
 \longrightarrow -2\alpha\int_{-1}^1\bar\zeta\,dY .
\]
For the limit, subtract $v(1)\overline{\zeta(1)}$ from $v\bar\zeta$
on a fixed symmetric neighborhood of $1$. The constant contribution
tends to zero by cancellation. The remainder before division by $P$
is uniformly $O(|Y-1|^{1/2})$. On the other hand,
$W=\Delta_H\Phi$ and $\|D_H(\Phi-v)\|_2\to0$. For a fixed
test $\zeta$, the derivative pairing with $\Phi-v$ therefore tends
to zero, and $H^2|\langle\Phi,\zeta\rangle|\le H\|\zeta\|_2\to0$.
No bound on the limiting additive constant of $g$ is needed.
The distributional
limit is $\alpha((1-Y^2)_+)''$, with an additional atom
$2\alpha\delta_1$ on the support of the test. This contradiction
proves \eqref{eq:nav-V}.

% Source correspondence: blocks 436--441.
\begin{remark}[The lower frequency bound]\label{rem:lower}
There is no uniform extension of \eqref{eq:nav-V} to $h\downarrow0$.
To see this take $h=l$, $\epsilon=l^3$, $p=1-y^2$, $d=0$. With a
fixed smooth $\xi$ vanishing near zero and equal to one past $1$ set
\[
 q_l=-2\xi((1-y)/l)\xi((1+y)/l),\quad
 \phi_l=\Delta_{h,D}^{-1}q_l,\quad
 f_l=-\epsilon\Delta_h q_l+i\sigma(pq_l+2\phi_l).
\]
The auxiliary conditions hold and $f_l$ has zero trace. The
one-dimensional Dirichlet estimate gives
$\|\phi_l-p\|_{H^2}\lesssim \sqrt l+h^2$ by comparing
$q_l$ with $\Delta_h p$. On the two boundary strips of length $l$,
$p=O(l)$ and $(p(q_l+2))'=O(1)$, and this product vanishes elsewhere.
Also $\epsilon\|\Delta_h q_l\|_{H^1}=O(\sqrt l)$ by scaling. Thus
$\|D_h f_l\|_2\to0$ while $\|D_h\phi_l\|_2\to\sqrt{8/3}$.
This concerns the auxiliary inverse. For the fixed horizontal periods
of Theorem~\ref{th:main}, every nonzero streamwise mode has $h\ge1$.
\end{remark}

\subsection{Duality and the spectral shift}

Write $R_N^\sigma$ for the inverse mapping $f$ to $q$ in
\eqref{eq:navier}. We claim, uniformly for $0\le d\le c_0\sqrt\epsilon$,
\begin{align}
 V+\epsilon^{1/4}Q+\sqrt\epsilon\|D_h q\|_2
 &\le C\|D_h f\|_2,\qquad f\in H_0^1,\label{eq:nav-plus}\\
 \sqrt\epsilon V+\epsilon^{3/4}Q+\epsilon\|D_h q\|_2
 &\le C\|f\|_{H^{-1}_h}.\label{eq:nav-minus}
\end{align}
At $d=0$, the real part gives
$\epsilon\|D_hq\|_2^2\le\|D_h f\|_2 V$ for $f\in H_0^1$.
Together with \eqref{eq:nav-V} and $Q^2\le V\|D_hq\|_2$ this proves
\eqref{eq:nav-plus}. Since $p$ and the Dirichlet inverse are
self-adjoint, $(R_N^\sigma)^*=R_N^{-\sigma}$ in $L^2$. Apply the
derivative bound of \eqref{eq:nav-plus} to the adjoint with
$H_0^1$ data of unit $D_h$ norm. Duality, with density in $H^{-1}_h$,
gives $V=\|q\|_{H^{-1}_h}\le C\epsilon^{-1/2}\|f\|_{H^{-1}_h}$.
For $H^{-1}_h$ data the real part gives
$\epsilon\|D_hq\|_2\le\|f\|_{H^{-1}_h}$, so interpolation proves
\eqref{eq:nav-minus}.

Let $R$ denote the inverse at $d=0$. The shifted problem is
$q=Rf+R(dq)$. The norm of $dR$ on $H^{-1}_h$ is at most $Cc_0$,
which we take below $1/2$. The Neumann series gives existence,
uniqueness and the bound on $V$ in both rows. Applying
\eqref{eq:nav-minus} at $d=0$ to the correction and using
$\|dq\|_{H^{-1}_h}\le c_0\sqrt\epsilon V$ recovers the other
terms. Adjoint symmetry is unchanged by the real shift.

% Source correspondence: blocks 442--460.
\subsection{Inputs with nonzero trace for the Navier problem}

For now assume $h\le4\kappa$, $|\lambda|\le4$. Define distances
$r_\pm=1\mp y$ and harmonic functions
\begin{equation}\label{eq:harmonic-gamma}
 \gamma_\pm(y)=\frac{\sinh(h(1\pm y))}{\sinh(2h)},\qquad
 m_\pm(q)=\langle q,\gamma_\pm\rangle=\pm\phi'(\pm1).
\end{equation}
These moments are evaluated on solutions with $L^2$ regularity.
They are discontinuous on general $H^{-1}_h$ inputs, since a unit-mass
layer of width $l$ next to the upper wall can have dual norm
$O(\sqrt l)$ at fixed $h$ and upper moment tending to one. Indeed use
$l^{-1}\xi((1-y)/l)$ for a smooth bump $\xi$ of integral one supported
in $(0,1)$ and the square-root decay of Dirichlet tests.
The moment identity follows by integration by parts with $\phi$
zero at both walls. We have $0\le\gamma_j\le1$ and
$|\partial_y^m\gamma_j|\le C_m h^m e^{-h r_j}$ for $m=0,1,2$.
For $f=\gamma_j$ we show
\begin{equation}\label{eq:nav-gamma}
 V+\epsilon^{1/4}Q+\sqrt\epsilon\|D_h q\|_2\le C.
\end{equation}
The uniformity in $h$ here will also control the boundary moments
for negative-order forcing.

Fix one wall and suppress its index. Take a smooth cutoff $\chi(r)$
equal to one for $r\le1/8$ and zero for $r\ge1/4$, and a smooth
$\xi(t)$ equal to zero for $t\le1$ and one for $t\ge2$. Both range
in $[0,1]$. Decompose $\gamma$ into
\[
 (1-\chi)\gamma,\qquad \chi(1-\xi(\kappa r))\gamma,\qquad
 \theta=\chi\xi(\kappa r)\gamma .
\]
The first piece is in $H_0^1$ with bounded $D_h$ norm by exponential
decay. The second has $H^{-1}_h$ norm $O(\kappa^{-3/2})=O(\sqrt\epsilon)$
since every zero-trace test satisfies
$|\eta(y)|\le\sqrt r\|\eta'\|_2$. Thus \eqref{eq:nav-plus} and
\eqref{eq:nav-minus} suffice for these two pieces. For the last one,
\[
 |\theta|\le1,\qquad |\theta'|\lesssim\kappa,\qquad
 |r\theta'|\lesssim1,\qquad |r\theta''|\lesssim\kappa .
\]
Put $C_\lambda=\max(1,4(1-\lambda))$ and
\[
 \begin{split}
 J(p)&=\int_0^\infty
   \exp[-i\sigma pt-\epsilon C_\lambda t^3/3-(\epsilon h^2-d)t]\,dt,\\
 q_*&=\theta J(p(y)),\qquad \phi_*=\Delta_{h,D}^{-1}q_* .
 \end{split}
\]
Integration by parts in $t$ gives
$(-\epsilon C_\lambda\partial_p^2+\epsilon h^2-d+i\sigma p)J=1$.
On the real $p$-axis, Plancherel gives
\[
 \|\widehat J\|_\infty\lesssim1,\qquad
 \|J\|_2\lesssim\kappa^{1/2},\qquad
 \|J'\|_2+\|pJ''\|_2\lesssim\kappa^{3/2}.
\]
Indeed, after $t=\kappa s$, the real part of the exponent is
bounded above by $C-s^3/6$ and $(\epsilon h^2-d)\kappa$ is
bounded. The last estimate differentiates the kernel times $t^2$
once, with no point mass at zero.

On the support of $\theta$, $|p'|\ge3/2$ and
$|(p')^2-C_\lambda|\lesssim|p|$. For the latter inequality, if
$4\mu<1$ then $|p|\ge9/16-1/4$, and otherwise the difference is
$-4p$. Consequently $\|D_h q_*\|_2\lesssim\kappa^{3/2}$. For any
$\eta\in H_0^1$, the function $\theta\eta/|p'|$ in the coordinate
$p$, extended by zero, has real-line $H^1$ norm at most
$C\|D_h\eta\|_2$. This follows from $|r\theta'|\lesssim1$ and
Hardy's inequality $\|\eta/r\|_2\le2\|\eta'\|_2$. Its Fourier
transform has $L^1$ norm bounded by the same quantity. Pairing with
$\widehat J$ gives $\|q_*\|_{H^{-1}_h}=\|D_h\phi_*\|_2\lesssim1$.
We also have $\|q_*\|_2\lesssim\kappa^{1/2}$.

The scalar residual equals
\[
 \begin{aligned}
 &(-\epsilon\Delta_h+i\sigma p-d)q_*-\theta\\
 &\qquad=-\epsilon\big[
 ((p')^2-C_\lambda)\theta J''+p''\theta J'
    +2p'\theta'J'+\theta''J\big].
 \end{aligned}
\]
The first two terms including $\epsilon$ have $L^2$ norm
$O(\sqrt\epsilon)$. For the last two, use
$\|\theta'\eta\|_2\lesssim\|\eta'\|_2$ and
$\|\theta''\eta\|_2\lesssim\kappa\|\eta'\|_2$ to get the same bound
in $H^{-1}_h$. The remaining residual $2i\sigma\phi_*$ belongs
to $H_0^1$ with bounded $D_h$ norm. Since $q_*$ vanishes on both
walls, \eqref{eq:nav-minus} and \eqref{eq:nav-plus} applied to the
respective residuals prove \eqref{eq:nav-gamma}.

For $f\in H^1$ let $f_0=f-f(1)\gamma_+-f(-1)\gamma_-$. The harmonic lift is
orthogonal to $H_0^1$ in the $D_h$ inner product, so
$\|D_h f_0\|_2\le\|D_h f\|_2$. The one-dimensional trace estimate
$|f(\pm1)|\le Ch^{-1/2}\|D_hf\|_2$ follows, for instance, by
averaging on a wall interval of length $1/h$. We conclude
\begin{equation}\label{eq:nav-general}
 V+\epsilon^{1/4}Q+\sqrt\epsilon\|D_h q\|_2
 \le C\|D_h f\|_2,\qquad f\in H^1,\quad
 h\le4\kappa,\quad |\lambda|\le4 .
\end{equation}
This argument uses only the Navier inverse.

% Source correspondence: blocks 461--467.
\subsection{Moment estimates and large spectral parameters}

Let $F_-=\|f\|_{H^{-1}_h}$, $F_+=\|D_h f\|_2$, and $q_N=R_N^\sigma f$.
For $h\le4\kappa$ and every real $\lambda$,
\begin{equation}\label{eq:nav-moments}
 \begin{aligned}
 |m_\pm(q_N)|&\lesssim\epsilon^{-1/2}J_\lambda^{-1/2}F_-,
 &&f\in H^{-1}_h,\\
 |m_\pm(q_N)|&\lesssim\epsilon^{-1/8}J_\lambda^{-1}F_+,
 &&f\in H^1.
 \end{aligned}
\end{equation}
When $|\lambda|\le4$, the first bound follows from
$\langle q_N,\gamma_j\rangle=\langle f,R_N^{-\sigma}\gamma_j\rangle$
and the derivative estimate in \eqref{eq:nav-gamma}. The second
follows from \eqref{eq:nav-general} and the trace interpolation
\begin{equation}\label{eq:moment-trace}
 |\phi'(\pm1)|\lesssim V^{1/2}Q^{1/2}.
\end{equation}
Indeed $\phi$ vanishes at both walls, so
$Q^2=\|\phi''\|_2^2+2h^2\|\phi'\|_2^2+h^4\|\phi\|_2^2$
and $V\le Q/h$. These bounds absorb the lower-order term in the
one-dimensional trace inequality applied to $\phi'$.

When $|\lambda|>4$, the quadratic form of
$p+2\Delta_{h,D}^{-1}$ has constant sign and magnitude at least
$|\lambda|/2$ on unit vectors. Here $0\le U\le1$ and
$\|\Delta_{h,D}^{-1}\|_{2\to2}\le(h^2+\pi^2/4)^{-1}$.
Testing by $q_N$ and taking first the imaginary and then the real
part yields, for $f\in L^2$,
\begin{equation}\label{eq:nav-far}
 Q\lesssim J_\lambda^{-1}\|f\|_2,\qquad
 \sqrt\epsilon\|D_h q_N\|_2\lesssim J_\lambda^{-1/2}\|f\|_2 .
\end{equation}
In fact $\epsilon\|D_h q_N\|_2^2\le\|f\|_2 Q+dQ^2$.
Apply the derivative bound to the adjoint with data $\gamma_j$,
and pair the $Q$ bound directly with $\gamma_j$. This proves
\eqref{eq:nav-moments}. We also retain $V\le Q/h$.

% Source correspondence: blocks 468--482.
\subsection{Wall solutions and the sign of their moments}

Keep $h\le4\kappa$ and $\lambda\in\mathbb R$. We first take $\sigma=1$.
The other sign follows by conjugation. Appendix~\ref{app:C} proves
that, for some $\delta_0,c,C>0$ and $\operatorname{Im}z\le\delta_0$,
\begin{equation}\label{eq:airy-required}
 \begin{gathered}
 A_0(z)=\int_{e^{i\pi/6}z}^{+\infty}\operatorname{Ai}(s)\,ds\ne0,\\
 |A_0'/A_0|\le C(1+\sqrt{|z|}),\qquad
 \operatorname{Re}(A_0'/A_0)\le-c(1+\sqrt{|z|}).
 \end{gathered}
\end{equation}
Only strict positivity of the absolute constant $c$ is required.
At either wall take $r=1\mp y$, so $U=2r-r^2$, and put
\[
 \begin{gathered}
 K=(2/\epsilon)^{1/3},\qquad
 z=K(-\lambda/2-i\epsilon h^2/2+i d/2),\qquad
 \ell=[K(1+\sqrt{|z|})]^{-1},\\
 T(r)=A_0(z+Kr)/A_0(z),\qquad W(r)=-T'(r).
 \end{gathered}
\]
Thus $\operatorname{Im}z\le C\epsilon^{1/6}$,
$\ell\lesssim\epsilon^{1/3}$,
$\ell^{-1}\lesssim\epsilon^{-1/2}J_\lambda^{1/2}$ and $h\ell\lesssim1$.
The Airy equation gives $W''=iK^3(r+z/K)W$, so
\[
 [-\epsilon(\partial_r^2-h^2)+i(2r-\lambda)-d]W=0 .
\]
For $s\ge0$ we have
$\int_0^s(1+\sqrt{|z+t|})\,dt\ge c s(1+\sqrt{|z|}+\sqrt{s})$.
For $s\le|z|/2$ this follows from the triangle inequality.
For $s>|z|/2$ the exceptional set $|z+t|<s/4$ has length at most
$s/2$. Integrating \eqref{eq:airy-required} along the horizontal ray
and using its modulus bound gives
\begin{equation}\label{eq:wall-decay}
 |T(r)|\le e^{-c r/\ell},\qquad
 |W(r)|\le C\ell^{-1}e^{-c' r/\ell},\qquad
 |W(0)|\ge c\ell^{-1}.
\end{equation}
For the middle inequality the additional factor
$1+\sqrt{Kr}$ is absorbed by reducing the exponent.

Let $W_j(y)=W(r_j)$, $j=\pm$. Express $\gamma_j$ in the same wall
coordinate. Integration by parts keeps the phase of $T(0)=1$ and
gives
\begin{equation}\label{eq:wall-sign}
 \begin{aligned}
 m_j(W_j)&=1+\int_0^2\partial_r\gamma_j(r)\,T(r)\,dr,\\
 \operatorname{Re}m_j(W_j)
 &\ge\int_0^2(-\partial_r\gamma_j)(1-|T|)\,dr\ge c_{\rm w}>0 .
 \end{aligned}
\end{equation}
Indeed $\gamma_j$ decreases from one to zero with
$|\partial_r\gamma_j|\le Ch$. The mass of $-\partial_r\gamma_j$
on $[0,c_1\ell]$ is at most $Chc_1\ell\le1/2$ for a fixed
$c_1>0$ small enough. Outside this interval $1-|T|$ has an absolute
positive lower bound. For the opposite wall, $\gamma_{-j}\le Cr_j$,
as follows also by convexity. Thus $|m_{-j}(W_j)|\lesssim\ell$.
Finally, writing $V(q)=\|q\|_{H^{-1}_h}$, \eqref{eq:wall-decay}
and the square-root decay of zero-trace tests at a wall yield
\begin{equation}\label{eq:wall-norm}
 V(W_j)\lesssim\ell^{1/2},\qquad
 \|W_j\|_2\lesssim\ell^{-1/2},\qquad
 \|r_j^2W_j\|_{H^{-1}_h}\lesssim\ell^{5/2}.
\end{equation}

% Source correspondence: blocks 483--500.
\subsection{From the Navier inverse to the clamped inverse}\label{app:B8}

Let $\mathcal Lq$ denote the left side of \eqref{eq:navier} with
$\phi=\Delta_{h,D}^{-1}q$. Define exact homogeneous columns
\begin{equation}\label{eq:wall-exact}
 W_j^e=W_j-R_N^\sigma
 \big(-i\sigma r_j^2W_j+2i\sigma\Delta_{h,D}^{-1}W_j\big),
\end{equation}
using the conjugate $W_j$ when $\sigma=-1$.
Since $U=2r_j-r_j^2$, $\mathcal L W_j^e=0$.
The first forcing in the correction has $H^{-1}_h$ norm
$O(\ell^{5/2})$. By \eqref{eq:nav-minus} its contributions to
$V,Q$ are bounded respectively by
\[
 C\epsilon^{-1/2}\ell^{5/2}\le C\epsilon^{1/3},\qquad
 C\epsilon^{-3/4}\ell^{5/2}\le C\epsilon^{1/12}.
\]
The second belongs to $H_0^1$ with $D_h$ norm $O(\ell^{1/2})$.
Its contributions by \eqref{eq:nav-plus} are bounded by
\[
 C\ell^{1/2}\le C\epsilon^{1/6},\qquad
 C\epsilon^{-1/4}\ell^{1/2}\le C\epsilon^{-1/12}.
\]
Consequently \eqref{eq:moment-trace} and \eqref{eq:wall-norm} give
\begin{equation}\label{eq:wall-column}
 \begin{gathered}
 |m_i(W_j^e-W_j)|\lesssim\epsilon^{1/24},\qquad
 V(W_j^e)\lesssim\epsilon^{1/6},\\
 \|W_j^e\|_2\lesssim\epsilon^{-1/4}J_\lambda^{1/4}.
 \end{gathered}
\end{equation}
By \eqref{eq:wall-sign}, the matrix $M_{ij}=m_i(W_j^e)$ has a
uniformly bounded inverse for small $\epsilon$. A second matrix
records the values of $W_j^e$ at the two endpoints. The Navier
correction vanishes there, so the diagonal entries have modulus
$\ge c\ell^{-1}$ and off-diagonal entries have modulus
$\le C\ell^{-1}e^{-2c'/\ell}$. This matrix too is invertible.

\paragraph{The homogeneous space.}
For any homogeneous solution with $\phi\in H^2\cap H_0^1$, the
equation gives $q''\in L^2$ and hence $q\in H^2$. Subtract a linear
combination of $W_j^e$ using the endpoint value matrix to cancel
both traces of $q$. The remainder solves the homogeneous Navier
problem and vanishes by Appendix~B.4. Thus the two columns span
the homogeneous space with zero Dirichlet data for $\phi$. If in
addition $\phi'(\pm1)=0$, both moments vanish and invertibility of
$M$ forces both coefficients to be zero. This proves the kernel
assertion for all real $1\le h\le4\kappa$.

\paragraph{The inhomogeneous problem.}
For $f\in H^{-1}_h$ take $q_N=R_N^\sigma f$ and set
\[
 q=q_N-\sum_{j=\pm}c_j W_j^e,\qquad
 \binom{c_+}{c_-}=M^{-1}\binom{m_+(q_N)}{m_-(q_N)} .
\]
Then $q\in H^1$, $\phi=\Delta_{h,D}^{-1}q\in H^3$, and
$\phi(\pm1)=\phi'(\pm1)=0$. Estimates \eqref{eq:nav-minus},
\eqref{eq:nav-moments} and \eqref{eq:wall-column} imply
\begin{equation}\label{eq:os-minus}
 \sqrt\epsilon V+\epsilon^{3/4}Q\lesssim F_- .
\end{equation}
Indeed the correction costs at most
$C\epsilon^{-3/4}J_\lambda^{-1/4}F_-$ in $Q$ and
$C\epsilon^{-1/3}J_\lambda^{-1/2}F_-$ in $V$. For general $H^1$
inputs, \eqref{eq:nav-general}, \eqref{eq:nav-far} and the second
moment bound in \eqref{eq:nav-moments} give
\begin{equation}\label{eq:os-general}
 V\lesssim J_\lambda^{-1}F_+,\qquad
 Q\lesssim\epsilon^{-3/8}J_\lambda^{-3/4}F_+,
 \qquad h\le4\kappa,\quad f\in H^1.
\end{equation}
The powers in the correction are
$\epsilon^{1/6-1/8}=\epsilon^{1/24}$ and
$\epsilon^{-1/4-1/8}=\epsilon^{-3/8}$. Both spectral weights in
\eqref{eq:os-general} are square integrable in $\lambda$.
No wall value of this input is prescribed.

% Source correspondence: blocks 501--504.
\subsection{Large horizontal frequencies}

If $h>4\kappa$, test \eqref{eq:osclamped} directly by $-\phi$
on $H_0^2$. The real part and
$2\|\phi'\|_2\|\phi\|_2\le V^2/h$ give
\[
 \epsilon Q^2\le |\langle f,\phi\rangle|+(d+1/h)V^2,\qquad V\le Q/h.
\]
Since $\epsilon h^3>64$ and $d/(\epsilon h^2)$ is small,
the last term is absorbed. The form with test $-\psi$ is
coercive on $H_0^2$ with norm $\|\Delta_h\psi\|_2$, giving existence
and uniqueness. For fixed parameters the equation gives
$q''\in H^{-1}$, hence $q\in H^1$ and $\phi\in H^3$ by
one-dimensional regularity. Indeed one may first subtract the
zero-Dirichlet solution with the same second derivative, leaving
an affine function. We have
\[
 Q\lesssim(\epsilon h)^{-1}F_-,\qquad
 V\lesssim(\epsilon h^2)^{-1}F_-,\qquad
 Q\lesssim(\epsilon h^3)^{-1}F_+ \quad(f\in H^1),
\]
where the last bound uses $F_-\le h^{-2}F_+$.
These imply the $V,Q$ bounds in both rows of
Proposition~\ref{prop:osclamped}. The normal weight and wall traces
are treated in Appendices~D and M.

% Source correspondence: blocks 505--517.
\section{The sign of the Airy integral at the two walls}\label{app:C}

\subsection{Statement and contour normalization}

Let $\theta=\pi/6$, $\zeta=e^{i\theta}z$, and write
\[
 A(z)=\int_\zeta^{+\infty}\operatorname{Ai}(s)\,ds,\qquad
 B(z)=e^{i\theta}\operatorname{Ai}(\zeta),\qquad F(z)=A(z)/B(z).
\]
Here $A$ is the function $A_0$ of Appendix~B.7.

\begin{lemma}\label{lem:airy-sign}
There are constants $c,C,\delta_0>0$ such that for
$\operatorname{Im}z\le\delta_0$,
\[
 A(z)\ne0,\qquad
 |A'/A|\le C(1+\sqrt{|z|}),\qquad
 \operatorname{Re}(A'/A)\le-c(1+\sqrt{|z|}).
\]
\end{lemma}

Since $A'=-B$, it suffices to prove that $B$ has no zeros there and
\begin{equation}\label{eq:airy-F}
 \operatorname{Re}F\ge c/(1+\sqrt{|z|}),\qquad
 |F|\le C/(1+\sqrt{|z|}).
\end{equation}
Indeed $A'/A=-1/F$ and $\operatorname{Re}(1/F)=\operatorname{Re}F/|F|^2$.

For clarity we give the normalization of the Airy contours
(cf.\ \cite[Ch.~9]{DLMF}). For any $d>0$ integrate upwards along a
vertical line to define
\[
 I_j(\zeta)=\frac{1}{2\pi i}\int_{d-i\infty}^{d+i\infty}
 e^{t^3/3-\zeta t}t^{-j}\,dt,\quad j=0,1,\qquad
 A=I_1(\zeta),\qquad B=e^{i\theta}I_0(\zeta).
\]
Gaussian decay makes these entire functions, and horizontal
truncations show independence of $d$. Integration by parts gives
$I_0''=\zeta I_0$ and differentiation gives $I_1'=-I_0$.
Along the positive real axis $I_1(\zeta)\to0$ by the fixed vertical
line formula. Deforming the two ends to rays of arguments
$\pm\pi/3$ and passing to the right of zero yields
\begin{equation}\label{eq:airy-origin}
 \begin{gathered}
 A(0)=\tfrac13,\qquad
 I_0(0)=\frac{\sqrt3}{2\pi}\int_0^\infty e^{-t^3/3}\,dt,\qquad
 -I_0'(0)=\frac{\sqrt3}{2\pi}\int_0^\infty t e^{-t^3/3}\,dt .
 \end{gathered}
\end{equation}
For the deformation take horizontal segments at imaginary parts
$\pm R$ from real part $d$ to $R/\sqrt3$. On such segments the
real part of $t^3/3$ is $x^3/3-xR^2\le-8xR^2/9$. At $\zeta=0$
the two rays cancel in $I_1$ and the small arc contributes $1/3$.
In particular $A'=-B$ and $B''=izB$ with the normalization
\eqref{eq:airy-origin}.

% Source correspondence: blocks 518--527.
\subsection{Explicit estimates in the exterior region}

Take $b=\sqrt\zeta$ on the principal branch, $r=|b|$ and
$\rho=\operatorname{Re}b/r>0$. Move the vertical line through $b$
and write $t=b+iu$. The cubic phase is exactly
$-2b^3/3-bu^2-iu^3/3$. Suppressing the common factor, define
\[
 I=\int_{\mathbb R}e^{-bu^2-iu^3/3}\,du,\qquad
 J=\int_{\mathbb R}e^{-bu^2-iu^3/3}\frac b{b+iu}\,du,\qquad
 F=\frac{e^{-i\theta}}{b}\frac{J}{I}.
\]
Write $G=\sqrt{\pi/b}$. In $I$, subtract $1-iu^3/3$ from the
oscillatory factor. The odd term integrates to zero and the
remainder is at most $u^6/18$ in modulus. The sixth Gaussian moment
therefore gives
\[
 \frac{|I-G|}{|G|}\le\frac5{48}\rho^{-7/2}r^{-3}.
\]
For $J-I$ use
\[
 \frac b{b+iu}-1=-\frac{iu}b-\frac{u^2}{b(b+iu)}.
\]
In the first term subtract the odd integrand with the oscillatory
factor replaced by one and use $|e^{-iu^3/3}-1|\le|u|^3/3$.
In the second term $|b+iu|\ge\rho r$. The fourth and second
Gaussian moments yield
\[
 \frac{|J-I|}{|G|}
 \le\left(\tfrac14+\tfrac12\right)\rho^{-5/2}r^{-3}.
\]
On the lower half-plane $\arg\zeta\in[-5\pi/6,\pi/6]$,
so $\rho\ge\cos(5\pi/12)>1/4$ and
$\operatorname{Re}(e^{-i\theta}/b)\ge1/(\sqrt2\,r)$. For
$|z|\ge16$ we have $I\ne0$ and
\[
 |J/I-1|\le\frac{24}{r^3-40/3}<\tfrac12 .
\]
This proves \eqref{eq:airy-F} in the exterior. On the positive
real axis for $z\ge2$, taking $\rho=\cos(\pi/12)>19/20$ in the two
Gaussian bounds also gives $|J/I-1|<1/2$. In the exterior the
inequalities $\rho>1/4$ and
$\operatorname{Re}(e^{-i\theta}r/b)>2/3$ have uniform margins.
Thus the exterior estimates persist when the upper bound on
$\operatorname{Im}z$ is increased from zero by a sufficiently
small absolute constant.

% Source correspondence: blocks 528--531.
\subsection{Reduction to the real axis}

For $\operatorname{Im}z\le0$ set $w(s)=B(z+s)$ on $s\ge0$.
Then $w''=i(z+s)w$. The vertical line through the saddle in
Appendix~C.2 gives exponential decay of $w,w'$ as $s\to\infty$.
Indeed $\operatorname{Re}[(e^{i\theta}(z+s))^{3/2}]$ grows as a positive
multiple of $s^{3/2}$, and differentiation of the integral introduces
only a polynomial factor. If $w(0)=0$, integration by parts gives
\[
 -\int_0^\infty|w'|^2\,ds
 =(-\operatorname{Im}z)\int_0^\infty|w|^2\,ds\ge0 ,
\]
contradicting the nontriviality of $B$. Thus $F$ has no pole on
the closed lower half-plane.

Appendices~C.4--C.7 prove $\operatorname{Re}(A\overline B)>0$
on the real axis. Together with the exterior bounds this makes
$\operatorname{Re}F$ strictly positive on the boundary of the
lower half-disk of radius $16$. By the harmonic minimum principle
$\operatorname{Re}F$ has a positive lower bound there and throughout
the half-disk. Also $|F|$ is bounded by compactness. Continuity
extends the bounds and the nonvanishing of $B$ across the diameter
to a narrow strip. Combining this with the exterior estimates
gives \eqref{eq:airy-F} on the stated half-plane once the real-axis
claim is established.

% Source correspondence: blocks 532--543.
\subsection{The positive real axis via a half-line operator}

For $0\le\arg\zeta\le\theta$ or $\zeta=0$ let
\[
 f_\zeta(s)=\frac{\operatorname{Ai}(s+\zeta)}{\operatorname{Ai}(\zeta)},
 \qquad m(\zeta)=-f_\zeta'(0),\qquad s\ge0 .
\]
The denominator cannot vanish. Otherwise the decaying solution
$\operatorname{Ai}(s+\zeta)$ of $(-\partial_s^2+s+\zeta)f=0$ would
have zero boundary value and vanish by the real part of its energy.
Decay follows already from the fixed vertical line formula.
Integration by parts with the normalized boundary value gives
\[
 m(\zeta)=\int_0^\infty
 \big[|f_\zeta'|^2+(s+\zeta)|f_\zeta|^2\big]\,ds,\qquad
 0\le\operatorname{Im}m\le(\tan\theta)\operatorname{Re}m .
\]

We show that $\operatorname{Re}m(\zeta+t)$ increases with $t\ge0$.
Let $L=-\partial_s^2+s$ on the positive half-line with Dirichlet
boundary condition. Its positive self-adjoint realization has
strictly positive spectral bottom by the zero-trace Poincar\'e
inequality on $[0,1]$ and the potential on $[1,\infty)$. The zero
trace of $f_\zeta-f_0$ and the Wronskian of the two equations give
\[
 \begin{aligned}
 f_\zeta&=[1-\zeta(L+\zeta)^{-1}]f_0,\\
 m(\zeta)-m(0)&=\zeta\int_0^\infty f_\zeta f_0\,ds,\\
 m'(\zeta)&=\int_{(0,\infty)}
 \frac{\lambda^2}{(\lambda+\zeta)^2}\,d\mu_{f_0}(\lambda).
 \end{aligned}
\]
The last line follows from the spectral theorem with the scalar
spectral measure of the real function $f_0$. The integrand has
argument in $[-2\theta,0]$, so its real part is strictly positive.

For $z\ge0$, integrate along the horizontal ray to obtain
\[
 \frac{A(z)}{B(z)}=e^{-i\theta}\int_0^\infty f_\zeta(s)\,ds,\qquad
 f_\zeta(s)=e^{-u(s)-iv(s)},\qquad
 u(s)+iv(s)=\int_0^s m(\zeta+t)\,dt .
\]
Here $u$ runs from zero to infinity with positive increasing
derivative and $0\le v\le u\tan\theta$. In the variable $u$ the
density $e^{-u}\,ds/du$ is the exponential density times a positive
decreasing function. After normalization its first and second
moments are at most $1$ and $2$, respectively. Indeed, the covariance
of $u^j$ and $ds/du$ under the exponential law is nonpositive,
as follows by integrating the product of their differences at
two independent points. Since $\cos v\ge1-v^2/2$ and $\sin v\le v$,
\[
 \frac{\operatorname{Re}(A/B)}{\int_0^\infty e^{-u(s)}\,ds}
 \ge\cos\theta(1-\tan^2\theta)-\sin\theta\tan\theta
 =\frac1{2\sqrt3}>0.
\]

% Source correspondence: blocks 544--549.
\subsection{Differential identities on the negative real axis}

Use the local variable $x=-z\ge0$ and the functions $a(x)=A(-x)$,
$b(x)=B(-x)$. Then $a'=b$ and $b''=-ixb$. Define the four real
functions
\[
 u=|b|^2,\qquad h=\operatorname{Im}(b\overline{b'}),\qquad
 w+iv=a\overline b .
\]
Differentiation yields
\begin{equation}\label{eq:airy-system}
 u'''=4xh,\qquad h'=xu,\qquad
 w''=\tfrac32 u'-xv,\qquad v''=h+xw .
\end{equation}
For example $u''=2|b'|^2$ and
$(w+iv)''=u'+b\overline{b'}+ix(w+iv)$.
We prove positivity on $[0,2]$ and then positivity of every ordinary
Taylor coefficient of $w$ at $2$. Each conjugated entire function
on the real line extends to an entire function by conjugation of
its coefficients. Thus the power series has infinite radius.

% Source correspondence: blocks 550--565.
\subsection{Rational enclosures at the origin and at two}

In the following enclosures $\pm r$ on a complex number permits
separate errors at most $r$ in its real and imaginary parts. Write
$\mathcal I_m=\int_0^\infty t^m e^{-t^3/3}\,dt$ for $m=0,1$.
By \eqref{eq:airy-origin},
\[
 a(0)=\tfrac13,\qquad
 b(0)=\frac{3+i\sqrt3}{4\pi}\mathcal I_0,\qquad
 b'(0)=\frac{\sqrt3+3i}{4\pi}\mathcal I_1.
\]
Only coarse integral bounds are needed. The first $36$ Taylor terms
on $[0,3]$ give the rational sums and inequalities
\[
 \begin{gathered}
 T_m=3^{m+1}\sum_{j=0}^{35}\frac{(-9)^j}{j!(3j+m+1)},\\
 1.28788647<T_0<1.28788648,\qquad
 0.93885314<T_1<0.93885315 .
 \end{gathered}
\]
The integrated remainder is between $0$ and
$3^{m+1}9^{36}/[36!(109+m)]<5\cdot10^{-9}$. The tail is at most
$3^{m-2}e^{-9}<3^{m-2}/8000$ by comparison with
$3^{m-2}t^2 e^{-t^3/3}$ and the first $36$ terms for $e^9$.
Hence
\[
 1.287886<\mathcal I_0<1.287901,\qquad
 0.938852<\mathcal I_1<0.938896 .
\]
Using $3.14159<\pi<3.14160$ and $1.73205<\sqrt3<1.73206$ gives
\begin{equation}\label{eq:airy-b0}
 b(0)=0.30746+0.17751i\ \pm10^{-5},\qquad
 b'(0)=0.12941+0.22414i\ \pm10^{-5}.
\end{equation}

Let $c_n$ be the coefficient of $t^n$ in $b(2t)$. Then
\[
 c_0=b(0),\qquad c_1=2b'(0),\qquad c_2=0,\qquad
 c_{n+3}=\frac{-8i c_n}{(n+3)(n+2)} .
\]
With the centers of \eqref{eq:airy-b0}, the sums
\[
 \frac13+2\sum_{n=0}^{18}\frac{c_n}{n+1},\qquad
 \sum_{n=0}^{18}c_n,\qquad \frac12\sum_{n=0}^{18}n c_n
\]
lie within $2\cdot10^{-6}$ of
$1.403319+0.500103i$, $0.948466-0.061023i$ and
$0.587866-1.051204i$, respectively. The amplification factors on
the componentwise initial errors are below $6,7,8$, respectively.
To verify this use $1,2,0$ in the initial slots of the absolute
recursion and take the sums with the displayed weights. The last
coefficients satisfy $|c_{16}|<1.1\cdot10^{-5}$, $c_{17}=0$,
$|c_{18}|<10^{-6}$. For $n\ge16$ the factor in each three-step
recurrence is at most $1/40$. Even for the derivative sum the
omitted tail is bounded by
\[
 6\cdot10^{-6}\sum_{j\ge1}(18+3j)40^{-j}
 =6\cdot10^{-6}(18/39+120/39^2)<4\cdot10^{-6}.
\]
This gives the wider enclosures
\begin{equation}\label{eq:airy-b2}
 \begin{aligned}
 a(2)&=1.4033+0.5001i\ \pm0.0002,\\
 b(2)&=0.9485-0.0610i\ \pm0.0002,\\
 b'(2)&=0.5879-1.0512i\ \pm0.0002 .
 \end{aligned}
\end{equation}

To cover $[0,2]$, write $b=P+iQ$. Then $P''=xQ$, $Q''=-xP$.
Before the first zero of $P$ we have $Q\le0.18+0.225x$, so
\[
 P\le0.31+0.13x+0.18x^3/6+0.225x^4/12\le1.11 .
\]
Substitution gives $Q\ge0.17+0.22x-1.11x^3/6$ and then
\[
 P\ge0.30+0.129x-1.11x^6/180>0,\qquad 0\le x\le2 ,
\]
where positivity follows by concavity and checking the endpoints.
Thus there is no first zero. Now $Q$ is concave and $Q(2)>-0.07$,
so $Q\ge-0.07$ and $P\ge0.30+0.129x-0.07x^3/6\ge0.30$.
Also $\operatorname{Im}a(x)=\int_0^x Q(s)\,ds\in[-0.14,0.81]$.
If $Q(x)\ge0$, concavity and $Q(0)>0$ imply
$\operatorname{Im}a(x)\ge0$. A negative product of $Q$ with
$\operatorname{Im}a$ therefore requires $Q<0$. In all cases
\[
 w=(\operatorname{Re}a)P+(\operatorname{Im}a)Q
 \ge0.30/3-0.07\cdot0.81>0 .
\]

% Source correspondence: blocks 566--579.
\subsection{Positivity of all Taylor coefficients at two}

Expand in $t=x-2$ with ordinary coefficients $u_n,h_n,v_n,w_n$.
Use $(xf)_n=2f_n+f_{n-1}$ with $f_{-1}=0$. Evaluating at $x=2$
gives
\[
 \begin{gathered}
 u_0=|b|^2,\quad u_1=2\operatorname{Re}(b\overline{b'}),\quad
 u_2=|b'|^2,\quad h_0=\operatorname{Im}(b\overline{b'}),\\
 w_0+iv_0=a\overline b,\qquad w_1+iv_1=u_0+a\overline{b'} .
 \end{gathered}
\]
By \eqref{eq:airy-system} the recurrences are
\begin{equation}\label{eq:airy-recurrence}
 \begin{aligned}
 (n+1)h_{n+1}&=(xu)_n,\\
 (n+3)(n+2)(n+1)u_{n+3}&=4(xh)_n,\\
 (n+2)(n+1)v_{n+2}&=h_n+(xw)_n,\\
 (n+2)(n+1)w_{n+2}&=\tfrac32(n+1)u_{n+1}-(xv)_n .
 \end{aligned}
\end{equation}
We have $u_0,u_1,u_2,h_0>0$ by \eqref{eq:airy-b2}, so
$u_n,h_n>0$ for all $n$. For the remaining two sequences we need
$v_0,v_1>0$, $0<w_1\le3u_0/2$ and $w_0,\ldots,w_7>0$.
Six iterations of \eqref{eq:airy-recurrence} from
\eqref{eq:airy-b2}, using interval addition, subtraction,
multiplication and division by positive integers, give
\[
 \begin{gathered}
 0.902<u_0<0.904,\qquad 0.559<v_0<0.561,\qquad
 1.768<v_1<1.771,\\
 (1.29,1.20,0.37,0.041,0.035,0.047,0.035,0.020)\\
 <(w_0,w_1,\ldots,w_7)\\
 <(1.31,1.21,0.38,0.043,0.037,0.049,0.036,0.021).
 \end{gathered}
\]
The inequalities are componentwise. The displayed decimal endpoints
are outward bounds applied only after the six iterations.

Suppose $w_0,\ldots,w_{m+1}>0$, $m\ge6$. The recurrences imply
positivity of $v_n$ up to the required order and
$n w_n\le3u_{n-1}/2$ for $1\le n\le m+1$. Thus for $2\le n\le m$,
\[
 0<(xw)_n\le\tfrac32\left(\frac{2u_{n-1}}n+
 \frac{u_{n-2}}{n-1}\right)\le\tfrac32\frac n{n-1}h_n .
\]
Hence $(n+2)(n+1)v_{n+2}\le4h_n$, strictly for $n\ge3$.
Applying this with $n=m-2,m-3$ gives
\[
 \begin{aligned}
 (xv)_m&<4\left(\frac{2h_{m-2}}{m(m-1)}
 +\frac{h_{m-3}}{(m-1)(m-2)}\right)\\
 &\le\frac{4m}{m-2}\frac{(xh)_{m-2}}{m(m-1)}
 \le\frac{6(xh)_{m-2}}{m(m-1)}
 =\tfrac32(m+1)u_{m+1}.
 \end{aligned}
\]
The last recurrence yields $w_{m+2}>0$, completing the induction.
The entire series gives $w(x)>0$ for every $x\ge2$. The rational
enclosures only initialize the induction. With the real-axis sign
now proved, Appendices~C.2--C.3 give the half-plane bounds of
Lemma~\ref{lem:airy-sign} and hence \eqref{eq:airy-required}.
% ---- time.tex ----
% Source correspondence: blocks 580--644.
\section{The normal weight and the two resolvent bounds}\label{app:D}

\subsection{The weighted estimate}\label{app:D1}

In this appendix $h\geq 1$ is real, $I=(-1,1)$,
$D=(\partial_y,h)$ and $\Delta=\partial_y^2-h^2$.
Write $p=\mu-y^2$ with $\mu=1-\lambda\in\mathbb R$. Denote the
shift of Appendix~\ref{app:A} by $d_0$ to reserve $d$ for a
length. Let $0\leq d_0\leq c_0\sqrt{\epsilon}$, where $\epsilon$
and $c_0$ are sufficiently small, and set
\[
 A=-\epsilon\Delta+i\sigma p-d_0,\qquad \sigma=\pm1.
\]
Use the dual norm $H^{-1}_h$ of $H_0^1(I)$ equipped with
$\|D\,\cdot\,\|_2$. We will complete \eqref{eq:R1} and \eqref{eq:R2} of
Proposition~\ref{prop:osclamped}. The key estimate in \eqref{eq:R1} is
\begin{equation}\label{eq:D-normal}
 \|yD\phi\|_2\lesssim(\epsilon h)^{-1/2}\|f\|_{H^{-1}_h},
 \qquad
 \begin{cases}
 A q+2i\sigma\phi=f,\quad q=\Delta\phi,\\
 \phi(\pm1)=\phi'(\pm1)=0.
 \end{cases}
\end{equation}
We transfer $y$ to the input of an adjoint equation. In the
scalar part of this argument two Cauchy kernels occur with equal
coefficients, uniformly through coalescence of the critical points.

\subsection{The scalar Dirichlet inverse}\label{app:D2}

In this subsection and the next, $R=A^{-1}$ denotes the scalar
Dirichlet inverse. We claim that
\begin{equation}\label{eq:D-scalar}
 \|R(yg)\|_{H^{-1}_h}\lesssim h^{-1}\|Dg\|_2,\qquad
 g\in H_0^1(I).
\end{equation}
If $|\mu|>2$, $p$ has constant sign and $|p|\geq 1$. The imaginary
part against the solution gives $\|R\|_{2\to 2}\leq 1$, and
\eqref{eq:D-scalar} follows from $\|u\|_{H^{-1}_h}\leq h^{-1}\|u\|_2$.
Existence here also follows by the Fredholm alternative for the
Dirichlet realization.

Suppose $|\mu|\leq 2$ and put
\[
 s=\sqrt{|\mu|}+\epsilon^{1/4},\qquad
 d=(\epsilon/s)^{1/3},\qquad
 \rho=sd .
\]
Then $\epsilon=\rho d^2$, $d\leq s$ and $\rho\geq\sqrt{\epsilon}$.
For $\mathcal Y(u)=\|u\|_2+d\|Du\|_2$ one has
\begin{equation}\label{eq:D-ordinary}
 \mathcal Y(Rf)\lesssim \rho^{-1}\|f\|_2,\qquad
 \mathcal Y(R\partial_y f)\lesssim(\rho d)^{-1}\|f\|_2 .
\end{equation}
Here $\partial_y f$ is distributional. First take $d_0=0$.
The real part is coercive for fixed $\epsilon,h$. For $u=Rf$,
$l=\|u\|_2$, $j=\|Du\|_2$, it gives
$\epsilon j^2\leq\|f\|_2 l$. For the imaginary part test against
$\chi(p/\rho)u$, with $\chi$ a smooth nondecreasing odd function
equal to $\operatorname{sgn}$ outside $(-1,1)$. On
$\{|p|\leq\rho\}$ one has $|y|\lesssim s$, so the derivative of
the multiplier has size $O(d^{-1})$. This set has length $O(d)$.
Indeed if $\sqrt{|\mu|}\leq 2\epsilon^{1/4}$ then $s\asymp d$,
while otherwise $|\,|y|-\sqrt{|\mu|}\,|\lesssim\rho/s$ there.
Using $\|u\|_\infty^2\leq 2lj$ on the exceptional set gives
\[
 \rho l^2\lesssim
 \|f\|_2 l+(\epsilon/d)lj+\rho dlj
 \lesssim\|f\|_2 l+\rho dlj .
\]
Young's inequality and $\rho d^2j^2\leq\|f\|_2l$ prove the first
bound. Its derivative estimate for the adjoint gives the $L^2$
part of the second by duality. The real part for the derivative
source gives $\epsilon j^2\leq \|f\|_2 j$, as required.
Since $d_0\leq c_0\rho$, the shift is absorbed on $L^2$ by a
Neumann series, after which \eqref{eq:D-ordinary} bounds the
derivatives as well. All these arguments apply to $R^*$ by
changing $\sigma$ to $-\sigma$.

For $F\in H_0^1(I)$ consider
\[
 L=\epsilon h^2+\rho+i\sigma p,\qquad u_0=F/L,\qquad
 RF-u_0=R\big((\rho+d_0)u_0+\epsilon\partial_y^2u_0\big).
\]
The identity holds in the weak Dirichlet formulation since $u_0$
vanishes at both walls. By \eqref{eq:D-ordinary},
\begin{equation}\label{eq:D-approx}
 \|RF\|_2+d\|\partial_y RF\|_2
 \lesssim \|u_0\|_2+d\|u_0'\|_2.
\end{equation}
When $dh\leq 1$ the left hand side also controls $\mathcal Y(RF)$.

\subsection{The two poles and the residual pairing}\label{app:D3}

Set $\xi=\big||y|-\sqrt{|\mu|}\big|$. We have
\begin{equation}\label{eq:D-poles}
 \left|\frac{y}{L}\right|\lesssim\frac{1}{d+\xi},\qquad
 \left|\left(\frac{y}{L}\right)'\right|\lesssim\frac{1}{(d+\xi)^2},
 \qquad
 |L^{-1}|+d|(L^{-1})'|\lesssim\frac{d}{\rho(d+\xi)} .
\end{equation}
For $\xi\leq d$ use $|y|\leq 2s$, $|L|\geq sd\geq d^2$.
For $\xi>d$ use $|p|\geq\xi(|y|+\sqrt{|\mu|})$, where the
second factor is at least $\xi$ and at least a fixed multiple
of $s$. The latter follows directly if $\sqrt{|\mu|}\geq
\epsilon^{1/4}$, and from $s\asymp d$ otherwise. Differentiation
uses $L'=-2i\sigma y$.

For $F=yg$ put $q_0=yg/L$. Integrating the first two bounds in
\eqref{eq:D-poles} in $L^2$ and using
$\|g\|_\infty\lesssim h^{-1/2}\|Dg\|_2$ gives
\begin{equation}\label{eq:D-q0}
 \|q_0\|_2+d\|q_0'\|_2
 \lesssim d^{-1/2}\|g\|_\infty+\|g'\|_2
 \lesssim\big((dh)^{-1/2}+1\big)\|Dg\|_2 .
\end{equation}
For $dh\geq1$, \eqref{eq:D-approx} gives
$\|R(yg)\|_2\lesssim\|Dg\|_2$, proving \eqref{eq:D-scalar}.

Let $dh\leq1$. Choose either root
$z^2=\mu-i\sigma(\epsilon h^2+\rho)$. The exact decomposition
\[
 \frac{y}{L}=\frac{i\sigma}{2}
 \left(\frac{1}{y-z}+\frac{1}{y+z}\right)
\]
has no factor $1/z$. Extend $g,\eta\in H_0^1(I)$ by zero to the
line. For either nonreal pole $w$ the Fourier transform of
$(y-w)^{-1}$ is bounded uniformly in $w$. For example, when
$\operatorname{Im}w>0$ the kernel equals
$i\int_0^\infty e^{-it(y-w)}\,dt$, and conjugation gives the
other half-plane. Thus
\[
 |\langle q_0,\eta\rangle|
 \lesssim\|\widehat g\|_1\|\widehat\eta\|_1
 \lesssim h^{-1}\|Dg\|_2\|D\eta\|_2 .
\]
The second inequality uses
$\int_{\mathbb R}(h^2+\zeta^2)^{-1}\,d\zeta=\pi/h$
for each factor. Estimating $|y/L|$ before pairing would lose
this cancellation.

For $\zeta=R^*\eta$ use \eqref{eq:D-approx} with
$\eta/\overline L$ and the last bound in \eqref{eq:D-poles}.
Since $dh\leq1$,
\[
 \|\zeta\|_2+d\|\zeta'\|_2
 \lesssim \rho^{-1}\big(\sqrt d\,\|\eta\|_\infty+
 d\|\eta'\|_2\big)
 \lesssim \frac{\sqrt d}{\rho\sqrt h}\|D\eta\|_2 .
\]
One integration by parts and \eqref{eq:D-q0} yield
\[
 \begin{aligned}
 |\langle R(yg)-q_0,\eta\rangle|
 &\leq(\rho+d_0)\|q_0\|_2\|\zeta\|_2+
                  \epsilon\|q_0'\|_2\|\zeta'\|_2\\
 &\lesssim\rho(dh)^{-1/2}\frac{\sqrt d}{\rho\sqrt h}
                \|Dg\|_2\|D\eta\|_2
 = h^{-1}\|Dg\|_2\|D\eta\|_2 .
 \end{aligned}
\]
This proves \eqref{eq:D-scalar} in the remaining range.

\subsection{Duality for the auxiliary inverse}\label{app:D4}

Write $R_N=R_N^\sigma$ for the inverse of Appendix~B.4 with zero Dirichlet
values for both $\phi$ and $q$. For $q_s=R(yg)$ and
$q_N=R_N(yg)$ we have
\[
 q_N=q_s-R_N(2i\sigma\Delta_D^{-1}q_s).
\]
The correction has a source in $H_0^1(I)$, with
$\|D\Delta_D^{-1}q_s\|_2=\|q_s\|_{H^{-1}_h}$.
Appendix~B.4 and \eqref{eq:D-scalar} imply
\begin{equation}\label{eq:D-slip}
 V_N:=\|q_N\|_{H^{-1}_h}\lesssim h^{-1}\|Dg\|_2.
\end{equation}
Testing the auxiliary equation against $q_N$ and taking real
parts, we use $\|q_N\|_2^2\leq V_N\|Dq_N\|_2$ to obtain
\[
 \begin{aligned}
 \epsilon\|Dq_N\|_2^2
 &\leq \|D(yg)\|_2 V_N+d_0 V_N\|Dq_N\|_2\\
 &\leq C h^{-1}\|Dg\|_2^2+\tfrac12\epsilon\|Dq_N\|_2^2 .
 \end{aligned}
\]
Here $d_0^2/\epsilon\leq c_0^2$ and $h\geq1$.
Consequently $\sqrt\epsilon\|DR_N(yg)\|_2\lesssim
h^{-1/2}\|Dg\|_2$. The adjoint has opposite sign $\sigma$ and
the same estimates. Duality gives, for every $f\in H^{-1}_h$,
\begin{equation}\label{eq:D-dual}
 |\langle yR_N f,g\rangle|
 =|\langle f,R_N^*(yg)\rangle|
 \lesssim (\epsilon h)^{-1/2}\|f\|_{H^{-1}_h}\|Dg\|_2 .
\end{equation}

\subsection{Clamping and recovery of velocity}\label{app:D5}

Let $\kappa=\epsilon^{-1/3}$. For $h\leq4\kappa$,
Appendices~B.6--B.8 give
\[
 q=R_N f-\sum_{j=\pm}c_j W_j^e,\qquad
 |c_j|\lesssim\epsilon^{-1/2}\|f\|_{H^{-1}_h},\qquad
 \|W_j^e\|_{H^{-1}_h}\lesssim\epsilon^{1/6}\lesssim h^{-1/2}.
\]
Multiplication by $y$ is bounded on $H^{-1}_h$, by duality from
$\|D(yg)\|_2\lesssim\|Dg\|_2$. Hence \eqref{eq:D-dual} gives
$\|yq\|_{H^{-1}_h}\lesssim(\epsilon h)^{-1/2}\|f\|_{H^{-1}_h}$.
Since $y\phi$ vanishes on the walls,
$\Delta(y\phi)=yq+2\phi'$ and $\|\phi'\|_{H^{-1}_h}\leq\|\phi\|_2$
yield
\begin{equation}\label{eq:D-recover}
 \|yD\phi\|_2\leq\|D(y\phi)\|_2+\|\phi\|_2
 \leq \|yq\|_{H^{-1}_h}+3h^{-1}\|D\phi\|_2 .
\end{equation}
Appendix~B.8 now proves \eqref{eq:D-normal}. For $h>4\kappa$
use Appendix~B.9 directly, since
$(\epsilon h^2)^{-1}\leq(\epsilon h)^{-1/2}$ in this range.

\subsection{Completion of R1 and R2}\label{app:D6}

Write $F_-=\|f\|_{H^{-1}_h}$, $F_+=\|Df\|_2$,
$J_\lambda=1+|\lambda|$ and
$q_\partial=(|q(1)|^2+|q(-1)|^2)^{1/2}$. For $h\leq4\kappa$,
the estimates for $V,Q$ in R1 follow from Appendix~B.8 and
the one for $Y$ from \eqref{eq:D-normal}. Since $R_Nf$ vanishes
on both walls, only the two columns $W_j^e$ contribute to the
trace. Their coefficients are bounded by
$C\epsilon^{-1/2}J_\lambda^{-1/2}F_-$ by the moment estimate of
Appendix~B.6, and their endpoint values by
$C\epsilon^{-1/2}J_\lambda^{1/2}$ by Appendices~B.7--B.8. This gives
$q_\partial\lesssim\epsilon^{-1}F_-$.

For R2 take $f\in H_0^1(I)$. Appendix~B.4 gives
$V_N+\epsilon^{1/4}Q_N\lesssim F_+$ for $q_N=R_N f$.
The harmonic interpolants $\gamma_i$ of Appendix~B.5 satisfy
\[
 \|R_N^*\gamma_i\|_{H^{-1}_h}\lesssim J_\lambda^{-1},\qquad
 |m_i(R_N f)|=|\langle f,R_N^*\gamma_i\rangle|
 \lesssim J_\lambda^{-1}F_+ .
\]
The first estimate uses Appendix~B.5 for $|\lambda|\leq4$
and Appendix~B.6 for $|\lambda|>4$. The second uses the zero
trace of $f$. By the bounded inverse of the moment matrix,
$|c_j|\lesssim J_\lambda^{-1}F_+$. The bounds for $V,Q$ and the trace
of each column are, respectively,
$C\epsilon^{1/6}$, $C\epsilon^{-1/4}J_\lambda^{1/4}$ and
$C\epsilon^{-1/2}J_\lambda^{1/2}$. These give the claimed bounds on
$V,Q,q_\partial$ in R2.

To bound $Y_N$, use \eqref{eq:D-slip} on the adjoint to get
\[
 |\langle yR_Nf,g\rangle|
 \leq F_+\|R_N^*(yg)\|_{H^{-1}_h}
 \lesssim h^{-1}F_+\|Dg\|_2 .
\]
By \eqref{eq:D-recover}, $Y_N\lesssim h^{-1}F_+$. The correction
contributes at most $C\epsilon^{1/6}F_+\lesssim h^{-1/2}F_+$,
as required.

Finally, for $h>4\kappa$, Appendix~B.9 and the independent
high frequency trace estimate \eqref{eq:M-hightrace} below give
\[
 Q\lesssim(\epsilon h)^{-1}F_-,\qquad
 Y\leq V\leq Q/h,\qquad
 q_\partial\lesssim\epsilon^{-1}h^{-1/2}F_- .
\]
These imply R1, and substituting $F_-\leq h^{-2}F_+$ gives R2
since $\epsilon h^3>64$. The proof of \eqref{eq:M-hightrace}
uses only the velocity and $Q$ bounds of Appendix~B.9.

% Source correspondence: blocks 645--690.
\setcounter{section}{12}
\section{Clamping, the weak wall functional and energy}\label{app:M}

\subsection{Domain of the principal operator}\label{app:M1}

Fix a horizontal mode and write $D=(\partial_y,h)$,
$\Delta=\partial_y^2-h^2$, $h\geq1$. Let
$H=H_0^1(I)$ with $(u,v)_H=\langle Du,Dv\rangle$ and let
$V_0=H_0^2(I)$, the space of functions whose value and first
derivative vanish at each end. The closed positive form
\[
 (A_4\phi,\psi)_H=\langle\Delta\phi,\Delta\psi\rangle,
 \qquad \phi\in D(A_4),\quad\psi\in V_0 ,
\]
defines a positive self-adjoint operator on $H$. Its square root has
domain $V_0$ with $\|A_4^{1/2}\phi\|_H=\|\Delta\phi\|_2$.
In particular,
\[
 \|\Delta\phi\|_2^2=\|\phi''\|_2^2+2h^2\|\phi'\|_2^2
 +h^4\|\phi\|_2^2 \geq h^2\|\phi\|_H^2 .
\]
Put $q=\Delta\phi$ and
\[
 \Gamma=\ker\Delta=\operatorname{span}\{\gamma_+,\gamma_-\},
 \qquad
 \gamma_\pm(y)=\frac{\sinh(h(1\pm y))}{\sinh(2h)} .
\]
Here the kernel is taken without boundary conditions. Let
$P_\Gamma$ be the $L^2$ orthogonal projection onto $\Gamma$.
For every $\phi\in V_0$, two integrations by parts give
$q\perp\Gamma$. Conversely, if $q\in L^2$ has these two vanishing
moments, the solution $\Delta_D^{-1}q$ belongs to $V_0$, since
$\langle q,\gamma_\pm\rangle=\pm\phi'(\pm1)$.

For $g=A_4\phi$, integration by parts using $g\in H$ gives
\[
 \langle q+g,\Delta\psi\rangle=0\quad(\psi\in V_0),\qquad
 q+g\in\Gamma,\qquad q=-(I-P_\Gamma)g .
\]
On $\Gamma$ one has $\|Dp\|_2\lesssim h\|p\|_2$. Indeed, the
even and odd basis functions $\cosh(hy),\sinh(hy)$ have squared
norms $\sinh(2h)/(2h)\pm1$ whose ratio is bounded for $h\geq1$.
The derivatives exchange these functions up to a factor of $h$.
It follows that
\[
 \|Dq\|_2\leq\|Dg\|_2+Ch\|P_\Gamma g\|_2\lesssim\|Dg\|_2 .
\]
For the converse define
\[
 \Pi u=u-u(1)\gamma_+-u(-1)\gamma_-,\qquad u\in H^1(I).
\]
This is the orthogonal projection onto $H$ in the $D$ inner
product on $H^1(I)$, since a harmonic function is $D$-orthogonal
to $H$. If $\phi\in V_0$ and $q\in H^1$, put $g=-\Pi q$.
Then $g\in H$ and $q+g$ is harmonic, so the form identity gives
$\phi\in D(A_4)$, $A_4\phi=g$, and $\|Dg\|_2\leq\|Dq\|_2$.
The projections $P_\Gamma$ and $I-\Pi$ use different inner products.

In particular,
\begin{equation}\label{eq:M-graph}
 D(A_4)=V_0\cap H^3(I),\qquad
 \|\phi\|_{D(A_4)}\asymp\|D\Delta\phi\|_2,\qquad
 \|D^3\phi\|_2\lesssim\|D\Delta\phi\|_2 .
\end{equation}
For the last estimate use $\phi'''=q'+h^2\phi'$ and the identity
for $\|\Delta\phi\|_2^2$ above, multiplied by $h^2$.
No wall value of $q$ is prescribed. All constants in
\eqref{eq:M-graph} are uniform in $h$. Squaring and summing in
$k_3$ yields the corresponding statements for fixed $k_1$ in the
periodic cross-section, with $D=(\partial_y,\partial_z,a)$.

\subsection{Regularity on finite time intervals}\label{app:M2}

For this appendix absorb the time weight into the unknowns and the
source. Write $b_\beta=\beta\sqrt{\nu a}$, $\beta\geq0$. Consider
\begin{equation}\label{eq:M-problem}
 \partial_t q-\nu\Delta q+i\sigma a(Uq+2\phi)-b_\beta q=f,\quad
 q=\Delta\phi,\quad \phi\in V_0,\quad U=1-y^2
\end{equation}
with $\phi(0)\in V_0$ and $f\in L^2(0,T;H^{-1}_h)$.
Testing against $-\psi$, $\psi\in V_0$, gives the equation in $H$
\[
 \partial_t\phi+\nu A_4\phi=\mathcal B(t)\phi+\widetilde f,
 \qquad
 (\widetilde f,\psi)_H=-\langle f,\psi\rangle ,
\]
where $\|\widetilde f\|_H=\|f\|_{H^{-1}_h}$ and
\[
 (\mathcal B(t)\phi,\psi)_H
   =i\sigma a\langle U\Delta\phi+2\phi,\psi\rangle
     +b_\beta(\phi,\psi)_H .
\]
One integration by parts in $\langle \Delta\phi,U\psi\rangle$
extends this form boundedly to $H\times H$. Adding
$i\sigma a Bq$ on the left of \eqref{eq:M-problem} has the same
property for real $B\in L^\infty(0,T;W^{1,\infty})$.
On the full cross-section this assertion follows from the multiplier
bound for $B$ on the space with norm
$\|(\partial_y,\partial_z,a)\,\cdot\,\|_2$. At this stage bounds
may depend on $\nu,a,T$.

The bounded perturbation is handled by iteration in $C([0,T];H)$
using the semigroup of $-\nu A_4$. Equivalently one may first
use the $H$ energy inequality and Gronwall's lemma on spectral
truncations. The full right hand side $G=\mathcal B(t)\phi+
\widetilde f$ belongs to $L^2(0,T;H)$. Testing the equation
projected to any finite spectral band $P$ against $A_4P\phi$ gives
\[
 \sup_{0\leq t\leq T}\|A_4^{1/2}P\phi(t)\|_H^2
 +\nu\int_0^T\|A_4P\phi\|_H^2\,dt
 \lesssim \|A_4^{1/2}P\phi(0)\|_H^2+
 \nu^{-1}\int_0^T\|PG\|_H^2\,dt .
\]
Applying this to differences of truncations also proves continuity
in $V_0$. Thus
\begin{equation}\label{eq:M-finite}
 \phi\in C([0,T];V_0)\cap W^{1,2}(0,T;H)
                  \cap L^2(0,T;D(A_4)).
\end{equation}
By \eqref{eq:M-graph},
\[
 q\in C_t L^2\cap L^2_t H^1,\qquad
 \partial_t q\in L^2_t H^{-1}_h,\qquad
 (L_B\phi)|_{\partial I}=-\nu q|_{\partial I}.
\]
The last equality holds in $L^2$ in time since $\partial_t\phi$
and $\phi$ have zero trace. It is unchanged by the time shift.
In the coupled system the additional term $\partial_y(B_z A)$
is in $L^2_t H^{-1}_a$ once the scalar component $A$ is in
$L^2_t L^2$ on a finite interval. It can be included in the
given source for this regularity argument.

\subsection{Extension of the weak derivative to the walls}\label{app:M3}

For $\ell\in H^{-1}_h$ put $\ell_0(\psi)=\ell(\Pi\psi)$ on
$H^1(I)$, using the anti-linear action on test functions.
This extension has the same dual norm for the $D$ inner product
and vanishes on $\Gamma$. Apply it to both $q_t$ and $f$.
For $q_t$ it is the actual distributional time derivative of $q$
in $(H^1)'$, since for each fixed $\psi\in H^1(I)$,
\[
 \langle q,\psi\rangle=\langle q,\Pi\psi\rangle,\qquad
 \frac{d}{dt}\langle q,\psi\rangle=(q_t)_0(\psi).
\]
Here the first identity uses both harmonic moments. The energy
identity for $H^1\subset L^2\subset(H^1)'$, or time convolution
and passage to the limit using \eqref{eq:M-finite}, gives
\[
 \frac12\frac{d}{dt}\|q\|_2^2=\operatorname{Re}(q_t)_0(q).
\]
The interior equation leaves the extension of $f$ to wall tests
undetermined. Our choice $f_0$ fixes its contribution and the
corresponding wall functional simultaneously.

Define, on $H^1(I)$,
\[
 \begin{aligned}
 \mathcal B_\partial(\psi)={}&
 (q_t)_0(\psi)+\nu\langle Dq,D\psi\rangle
 +i\sigma a\langle Uq+2\phi,\psi\rangle\\
 &-b_\beta\langle q,\psi\rangle-f_0(\psi).
 \end{aligned}
\]
By \eqref{eq:M-problem} this functional vanishes on $H_0^1$.
In particular
\[
 \mathcal B_\partial(\psi)=
 \overline{\psi(1)}\mathcal B_\partial(\gamma_+)
 +\overline{\psi(-1)}\mathcal B_\partial(\gamma_-).
\]
For either $\gamma=\gamma_\pm$ the terms with $q_t,f$ and
$b_\beta$ vanish. Harmonicity and the clamped conditions give
\[
 \langle Dq,D\gamma\rangle=[q\overline{\gamma'}]_{-1}^1,\qquad
 \langle Uq+2\phi,\gamma\rangle=2\langle\phi,U'\gamma'\rangle .
\]
Indeed $\Delta(U\gamma)=2U'\gamma'-2\gamma$.
Using $\|\gamma'\|_\infty\lesssim h$,
$\|\gamma'\|_2\lesssim\sqrt h$ and $\|\phi\|_2\leq h^{-1}\|D\phi\|_2$,
we obtain
\begin{equation}\label{eq:M-functional}
 \sum_{\pm}|\mathcal B_\partial(\gamma_\pm)|
 \lesssim \nu h\|q\|_{L^\infty_y}
       +a h^{-1/2}\|D\phi\|_2 .
\end{equation}
This calculation requires no representation of $f$ as a divergence
and assigns no trace to its normal component.

\subsection{Energy in time and a high frequency trace estimate}\label{app:M4}

Write $Q=\|q\|_2$, $V=\|D\phi\|_2$, $J_q=\|Dq\|_2$ and
$F=\|f\|_{H^{-1}_h}$ at a given time. The scalar
$\langle Uq+2\phi,q\rangle$ is real since
$\langle\phi,q\rangle=-V^2$. The one-dimensional inequality
$\|q\|_\infty^2\lesssim Q^2+Q\|q'\|_2\lesssim QJ_q$
holds without a trace restriction. Taking $\psi=q$ in the wall
functional and using \eqref{eq:M-functional} gives
\[
 \tfrac12(Q^2)'+\nu J_q^2
 \lesssim \beta\sqrt{\nu a}\, Q^2+FJ_q+
      \nu h QJ_q+a h^{-1/2} V(QJ_q)^{1/2}.
\]
Use Young's inequality with exponents $4$ and $4/3$ on the last
term. Absorb a fixed fraction of $\nu J_q^2$ and integrate,
using H\"older's inequality in time. On each interval starting
at zero we obtain
\begin{equation}\label{eq:M-energy}
 \begin{aligned}
 \sup_t Q^2+\nu\|J_q\|_{L^2_t}^2\lesssim{}&
 Q(0)^2+\nu^{-1}\|F\|_{L^2_t}^2\\
 &+(\beta\sqrt{\nu a}+\nu h^2)\|Q\|_{L^2_t}^2\\
 &+\nu^{-1/3}a^{4/3}h^{-2/3}
           \|V\|_{L^2_t}^{4/3}\|Q\|_{L^2_t}^{2/3}.
 \end{aligned}
\end{equation}
When applying this estimate to a perturbed equation, include the
$B$ term and the feedback in $f$ before taking the wall functional.

For \eqref{eq:osclamped} at one temporal frequency, replace
$\nu,a,\beta\sqrt{\nu a}$ by $\epsilon,1,d_0$ and the time
derivative by $-i\sigma\lambda$. This imaginary multiplier vanishes
against $\gamma_\pm$ and contributes zero real part against $q$.
At fixed parameters $q\in L^2$ and the equation gives
$q''\in H^{-1}_h$, hence $q\in H^1(I)$ before testing on the
boundary. For example, subtract the Dirichlet solution with the
same second derivative, leaving an affine function. For
$h>4\kappa$, Appendix~B.9 gives
$Q\lesssim F/(\epsilon h)$ and $V\lesssim F/(\epsilon h^2)$.
The preceding calculation now yields
\[
 \begin{aligned}
 \epsilon J_q^2
 &\lesssim \epsilon^{-1}F^2+(\sqrt\epsilon+\epsilon h^2)Q^2+
 \epsilon^{-1/3}h^{-2/3}V^{4/3}Q^{2/3}\\
 &\lesssim \epsilon^{-1}F^2 .
 \end{aligned}
\]
In fact the last term on the first line is at most
$C\epsilon^{-7/3}h^{-4}F^2$, and $\epsilon h^3>64$.
Since $\|q\|_\infty^2\lesssim QJ_q\leq h^{-1}J_q^2$, this proves
\begin{equation}\label{eq:M-hightrace}
 q_\partial\lesssim\epsilon^{-1}h^{-1/2}\|f\|_{H^{-1}_h},
 \qquad h>4\kappa .
\end{equation}

% Source correspondence: blocks 691--700.
\setcounter{section}{18}
\section{Continuation in the horizontal parameter and the causal transform}
\label{app:S}

Fix $\nu,a$ with $\epsilon=\nu/a\leq\epsilon_0$ and let
$0\leq\beta\leq c_0$. Allow every real $h\geq1$. Use the
Hilbert space $H$ of Appendix~M.1. Let $\mathcal A_h$ denote
the operator associated with the form on $V_0=H_0^2(I)$ given by
\[
 \begin{aligned}
 \mathfrak a_h(\phi,\psi)={}&
 \nu\langle\Delta\phi,\Delta\psi\rangle
 -i\sigma a\langle U\Delta\phi+2\phi,\psi\rangle\\
 &-\beta\sqrt{\nu a}\langle D\phi,D\psi\rangle .
 \end{aligned}
\]
The second term extends to a bounded form on $H$ after one
integration by parts. Thus $\mathcal A_h$ is a bounded perturbation
of $\nu A_4$ and has compact resolvent by compactness of
$V_0\hookrightarrow H$. Its negative generates an analytic
semigroup \cite{Pazy}.

\begin{lemma}\label{lem:S-gap}
For each such choice of parameters the spectrum of $\mathcal A_h$
is contained in $\{\operatorname{Re}z>0\}$, and
$e^{-t\mathcal A_h}$ decays exponentially on $H$. The constants
in this assertion may depend on the fixed mode and viscosity.
\end{lemma}

\begin{proof}
Using $|U'|\leq2$ and
$2\|\phi'\|_2\|\phi\|_2\leq V^2/h$, we have
\begin{equation}\label{eq:S-range}
 \begin{aligned}
 \operatorname{Re}\mathfrak a_h(\phi,\phi)
 &\geq(\nu h^2-a/h-\beta\sqrt{\nu a})V^2,\\
 |\operatorname{Im}\mathfrak a_h(\phi,\phi)|
 &\leq C a V^2 .
 \end{aligned}
\end{equation}
In particular the first bound is strictly positive for all
sufficiently large $h$ and $\phi\ne0$. If
$(i\tau+\mathcal A_h)\phi=0$ with $\tau\in\mathbb R$, then the
equation for $q=\Delta\phi$, divided by $a$, is the homogeneous
clamped problem \eqref{eq:osclamped} with
\[
 d=\beta\sqrt{\nu/a},\qquad \lambda=-\sigma\tau/a .
\]
Appendices~B.8--B.9 exclude its kernel for every real $h\geq1$.
Compact resolvent now places the entire imaginary axis in the
resolvent set.

For completeness, fix $H_*>1$ large enough that the real part in
\eqref{eq:S-range} is positive at $H_*$. On $[1,H_*]$ use common
underlying spaces $H_0^1$ and $H_0^2$ with a fixed choice of
norms. The inner products $(\cdot,\cdot)_H$ are uniformly
equivalent there and depend continuously on $h$ in form norm.
Adding $r(\cdot,\cdot)_H$ for a sufficiently large fixed $r>0$
makes $\mathfrak a_h$ uniformly coercive on $V_0$. Both sides
of the variational equation
\[
 \mathfrak a_h(u,\psi)+r(u,\psi)_H=(g,\psi)_H
\]
have coefficients continuous in $h$ in the respective operator
norms. Subtraction at two values of $h$ and coercivity give
norm continuity of $(\mathcal A_h+r)^{-1}$ from $H_0^1$ to
$H_0^2$. The resolvent identity extends norm continuity locally
to any common resolvent point. By \eqref{eq:S-range} a single
rectangle with right edge on the imaginary axis, left edge
strictly to the left of $-a-\beta\sqrt{\nu a}$ and horizontal
edges at imaginary parts $\pm(Ca+1)$ encloses the entire spectrum
with negative real part for each $h\in[1,H_*]$. Its boundary
is free of spectrum. The Riesz projections defined by this
contour vary continuously in norm and have constant rank.
At $H_*$ the rank is zero. It remains zero down to $h=1$.
Compact resolvent and the imaginary bound in \eqref{eq:S-range}
exclude any sequence of eigenvalues approaching the imaginary
axis for a fixed $h$. The spectral mapping theorem for analytic
semigroups \cite{Pazy} gives the asserted exponential decay.
\end{proof}

Let $R_C^d(\lambda)$ map a source to the clamped $q$ of
\eqref{eq:osclamped}. Set $\mathcal W(t)=\exp(\beta\sqrt{\nu a}\,t)$.
The choices $\beta=c/\sqrt a$ and $2c/\sqrt a$ give $W$ and
$W^2$ of the main text. Choose $2c\leq c_0$.
For \eqref{eq:ostime} with compactly time-supported $f$, take the
forward solution on $[0,\infty)$ and extend it by zero to $t<0$.
This includes the homogeneous initial-value problem. On each
finite interval the weighted solution has \eqref{eq:M-finite}.
After the source ends, Lemma~\ref{lem:S-gap} gives exponential
decay of $\mathcal W\phi$ in $H$. Testing the shifted equation
against $-\mathcal W\phi$ then gives $\mathcal Wq\in L^2_tL^2$,
since the lower order form is bounded on $H$. Equivalently the
spectral-band estimate in Appendix~M.2 applies on the entire
tail, as its right hand side is square integrable there. It gives
$\mathcal W Dq\in L^2_tL^2$. This argument only establishes
integrability for a fixed mode. Uniform estimates follow from the
resolvent and energy bounds.

In particular $\widehat{\mathcal W q}(\tau)\in H^1(I)$ almost
everywhere. The trace $H^1(I)\to\mathbb C^2$ is bounded, so the
two wall values commute with the time transform. This applies as
well to a noncausal clamped field with $L^2_t H^3$ regularity
after weighting.

The distributional time derivative of the zero extension has
the single jump term $q_i\delta_0$ in $H^{-1}_h$. Indeed
$\mathcal W(0)=1$ and $q$ is continuous up to the initial time
in $L^2$. Clamping applies on each time slice, with no additional
boundary source. With
$\widehat u(\tau)=\int_{\mathbb R}e^{-i\tau t}u(t)\,dt$
the Fourier transform gives, for almost every $\tau$,
\begin{equation}\label{eq:S-transform}
 \widehat{\mathcal Wq}(\tau)
 =R_C^d(\lambda)\frac{\widehat{\mathcal Wf}(\tau)+q_i}{a},
 \qquad
 \lambda=-\sigma\tau/a,\qquad d=\beta\sqrt{\epsilon}.
\end{equation}
Here the term $+i\tau/a$ in the transformed equation equals
$-i\sigma\lambda$. For general data $\mathcal Wf\in L^2_t H^{-1}_h$
one first truncates the source, applies the uniform estimates
to differences with zero initial data and passes to the limit.
Uniqueness on each finite interval identifies the limit with the
causal solution.

% Source correspondence: blocks 701--731.
\setcounter{section}{15}
\section{Time estimates at physical frequencies}\label{app:P}

\subsection{Forced solutions and uniform bounds for large horizontal frequencies}
\label{app:P1}

Take $h\geq a\geq1$, $\epsilon=\nu/a$, $\kappa=\epsilon^{-1/3}$,
$c'=c$ or $2c$, and $\mathcal W=\exp(c'\sqrt\nu\, t)$. Multiply
\eqref{eq:ostime} by $\mathcal W$. For this appendix use
\[
 \begin{aligned}
 V(t)&=\|\mathcal W D_h\phi(t)\|_{2,y},&
 Q(t)&=\|\mathcal W q(t)\|_{2,y},\\
 J_q(t)&=\|\mathcal W D_hq(t)\|_{2,y},&
 F(t)&=\|\mathcal W f(t)\|_{H^{-1}_h}.
 \end{aligned}
\]
A subscript $2$ or $\infty$ on one of these quantities indicates
the corresponding time norm on the interval under consideration.
Testing against $-\mathcal W\phi$ uses both clamped conditions
and gives
\begin{equation}\label{eq:P-evol}
 \tfrac12(V^2)' +\nu Q^2\leq
 (a/h+c'\sqrt\nu)V^2+FV .
\end{equation}
The factor $a/h$ comes from
$2a\|\mathcal W\phi'\|_2\|\mathcal W\phi\|_2\leq (a/h)V^2$.
In particular when $h\leq4\kappa$ we may retain the mixed term
until after integration and obtain
\[
 V_\infty^2+\nu Q_2^2\lesssim V(0)^2
 +(a/h+c'\sqrt\nu)V_2^2+\|F\|_{L^2_t}V_2 .
\]
This is the estimate used for zero initial data in
Section~\ref{sec:couple}.

If $h>4\kappa$ then $a/h<\nu h^2/64$ and
$c'\sqrt\nu\leq\nu h^2/4$ for $\nu$ sufficiently small, uniformly
in $a\geq1$. Use $V\leq Q/h$ and
$FV\leq\nu Q^2/4+CF^2/(\nu h^2)$.
Multiplication by $h^2$ and integration give, with
$L^2=Q(0)^2+\nu^{-1}\|F\|_{L^2_t}^2$,
\begin{equation}\label{eq:P-high}
 h^2(V_\infty^2+\nu Q_2^2)\lesssim L^2,\qquad V_2\leq Q_2/h .
\end{equation}
In \eqref{eq:M-energy} the shift $\beta\sqrt{\nu a}=c'\sqrt\nu$
is controlled by $\nu h^2$. Its last term satisfies
\[
 \nu^{-1/3}a^{4/3}h^{-2/3}V_2^{4/3}Q_2^{2/3}
 \lesssim \nu^{-4/3}a^{4/3}h^{-4}L^2\lesssim L^2 .
\]
Consequently
\begin{equation}\label{eq:P-high-q}
 Q_\infty^2+\nu J_{q,2}^2\lesssim L^2 .
\end{equation}
All bounds hold first on finite intervals and then on the whole
half-line by passage to the limit. In particular they control
the infinite tail of spanwise frequencies for fixed $k_1$.

\subsection{The homogeneous evolution of the initial velocity}
\label{app:P2}

\begin{proposition}\label{prop:P-initial}
Let $\phi^H$ solve the homogeneous fixed-profile problem
\eqref{eq:ostime} with initial value $\phi_i=P_{\ne}(u_i)_2$
as in the main theorem. Then, for $\delta=\|u_i\|_{H^4}$,
\begin{equation}\label{eq:P-output}
 X_{W^2}(\phi^H)+
 \|W^2 a\nabla\phi^H\|_{L^2_{t,x,y,z}}\lesssim\delta .
\end{equation}
Here $X_{W^2}$ uses the definition of $X$ in Section~3 with
the time weight doubled. The estimate holds even with the time
supremum taken separately at each horizontal frequency before
squaring and summing.
\end{proposition}

\begin{proof}
Fix $k=(k_1,k_3)$ with $k_1=\sigma a\ne0$ and
$h=(a^2+k_3^2)^{1/2}$. Set
\[
 W_2=W^2=e^{2c\sqrt\nu\, t},\quad d=2c\sqrt\nu/a,\quad
 q_{i,k}=\Delta_h\phi_{i,k},\quad
 F_k=\|D_h q_{i,k}\|_2,\quad I_k=\|q_{i,k}\|_2 .
\]
Use the weighted quantities of Appendix~P.1 with $\mathcal W=W_2$
for this solution, and suppress $k$ on its unknowns. No slip and
incompressibility imply $\phi_{i,k}=\partial_y\phi_{i,k}=0$ on
the walls. Thus $q_{i,k}\perp\ker\Delta_h$ but $q_{i,k}$ need
not vanish at either wall. By Parseval and the four derivatives
on $u_i$,
\begin{equation}\label{eq:P-four}
 \sum_{k_1\ne0,k_3}h^2F_k^2\lesssim\delta^2 .
\end{equation}
Indeed the left side is the square of the $L^2$ norm of
$\Lambda\nabla\Delta\phi_i$. Below $hI_k\leq F_k$ and
$hV(0)\leq I_k$.

\paragraph{The range $h\leq4\kappa$.}
The zero extension in Appendix~\ref{app:S} gives
\[
 \widehat{W_2q^H}(\tau)=a^{-1}R_C^d(\lambda)q_{i,k},
 \qquad \lambda=-\sigma\tau/a,\qquad |d\tau|=a\,|d\lambda| .
\]
Write $J_\lambda=1+|\lambda|$. The estimate \eqref{eq:os-general} in Appendix~B.8
for arbitrary $H^1$ input gives
\[
 \begin{aligned}
 \|D_h\Delta_{h,D}^{-1}R_C^d(\lambda)q_{i,k}\|_2
       &\lesssim J_\lambda^{-1}F_k,\\
 \|R_C^d(\lambda)q_{i,k}\|_2
       &\lesssim\epsilon^{-3/8}J_\lambda^{-3/4}F_k .
 \end{aligned}
\]
Both powers of $J_\lambda$ are square integrable on the real
line. Plancherel's identity gives
\begin{equation}\label{eq:P-integral}
 V_2\lesssim a^{-1/2}F_k,\qquad
 Q_2\lesssim a^{-1/2}\epsilon^{-3/8}F_k
       =\nu^{-3/8}a^{-1/8}F_k .
\end{equation}
Now $h^3\leq64a/\nu$ and $a\leq h$ imply $\sqrt\nu\,h\leq8$.
Multiply \eqref{eq:P-evol} by $h$ and integrate with zero source.
Then
\begin{equation}\label{eq:P-weighted}
 h(V_\infty^2+\nu Q_2^2)\lesssim
 h V(0)^2+(a+\sqrt\nu\,h)V_2^2\lesssim F_k^2 .
\end{equation}
Multiplying by $1+\sqrt\nu\,h$ and also using
\eqref{eq:P-integral} yields
\begin{equation}\label{eq:P-six}
 (1+\sqrt\nu\,h)
 \big[h(V_\infty^2+\nu Q_2^2)+aV_2^2\big]\lesssim F_k^2 .
\end{equation}
The left hand side is the sum of squares for the first six
components of $X$ at this frequency.

For the last two components apply \eqref{eq:M-energy} with the
actual shift $2c\sqrt\nu$. Its terms obey
\[
 \begin{aligned}
 I_k^2&\leq F_k^2,\\
 (\sqrt\nu+\nu h^2)Q_2^2
   &\lesssim (\nu^{-1/4}a^{-1/4}+h)F_k^2
   \lesssim \nu^{-1/2}F_k^2,\\
 \nu^{-1/3}a^{4/3}h^{-2/3}V_2^{4/3}Q_2^{2/3}
   &\lesssim \nu^{-7/12}a^{7/12}h^{-2/3}F_k^2
   \leq\nu^{-7/12}F_k^2 .
 \end{aligned}
\]
Specifically $\nu h^2 Q_2^2\lesssim hF_k^2$ follows from
\eqref{eq:P-weighted}, which retains the dissipation in the
velocity test. The estimate for $Q_2$ in \eqref{eq:P-integral}
alone would be insufficient here. In the last line we used
$a\leq h$ and $h\geq1$. We conclude that
\begin{equation}\label{eq:P-last}
 \nu^{7/12}(Q_\infty^2+\nu J_{q,2}^2)\lesssim F_k^2 .
\end{equation}
Taking square roots yields the exponent $7/24$.
Also $aV_2\lesssim\sqrt a\,F_k\leq h F_k$.

\paragraph{The range $h>4\kappa$.}
Now \eqref{eq:P-high} and \eqref{eq:P-high-q} give
\[
 h^2(V_\infty^2+\nu Q_2^2)\lesssim I_k^2,\qquad
 V_2\leq Q_2/h,\qquad
 Q_\infty^2+\nu J_{q,2}^2\lesssim I_k^2 .
\]
They imply \eqref{eq:P-six} and \eqref{eq:P-last} since
\[
 \frac{a(1+\sqrt\nu\,h)}{\nu h^4}
 =\frac{a}{\nu h^3}(h^{-1}+\sqrt\nu)
 \lesssim h^{-1}+\sqrt\nu .
\]
They also give
\[
 aV_2\lesssim\frac{a}{\sqrt\nu\,h^2}I_k
 =\left(\frac a{\nu h^3}\right)^{1/2}
   \left(\frac ah\right)^{1/2}I_k\lesssim I_k .
\]
Finally sum the squared modal estimates using \eqref{eq:P-four}.
The modewise supremum bounds dominate the supremum taken after
summing the squared spanwise norms, so this proves
\eqref{eq:P-output}. The calculation used the $H^1$ input bound
of Appendix~B.8 before integration in time frequency. The
zero-trace requirement of \eqref{eq:R2} is reserved for the
localized source in Section~\ref{sec:couple}.
\end{proof}
\section*{Verification files}
The directory \texttt{anc/} contains three Python programs, their recorded
outputs and instructions for reproducing the calculations.
The program \texttt{identities.py} checks ten formal identities, including
the wall traces for the initial field. The program \texttt{powers.py}
checks 106 comparisons of viscosity exponents using rational arithmetic.
The program \texttt{airy\_interval.py} implements the Airy calculation
with outward rounding and gives bounds for $w_0,\ldots,w_7$ at $x=2$
in millionths. These finite calculations supplement the analytic proofs.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the stability of plane Poiseuille flow and approved its inclusion in the Complex Geometry of Integers series.

OpenAI's ChatGPT and Codex assisted with the mathematical analysis, comparison with earlier results, proof checks, verification programs and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\medskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without the
rights holder's express written consent.
% ---- references.tex ----
\phantomsection

\end{document}